\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,left=25mm,right=25mm,top=27mm,bottom=27mm,includeheadfoot]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage{microtype,booktabs,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Attainable Link Rates for Robust Invariance in Networked Control},
 pdfauthor={Haibo Lu},pdfsubject={Networked control and computability}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{floorleftbig}{230A}
\pdfglyphtounicode{floorleftBig}{230A}
\pdfglyphtounicode{floorleftbigg}{230A}
\pdfglyphtounicode{floorleftBigg}{230A}
\pdfglyphtounicode{floorrightbig}{230B}
\pdfglyphtounicode{floorrightBig}{230B}
\pdfglyphtounicode{floorrightbigg}{230B}
\pdfglyphtounicode{floorrightBigg}{230B}
\pdfglyphtounicode{ceilingleftbig}{2308}
\pdfglyphtounicode{ceilingleftBig}{2308}
\pdfglyphtounicode{ceilingleftbigg}{2308}
\pdfglyphtounicode{ceilingleftBigg}{2308}
\pdfglyphtounicode{ceilingrightbig}{2309}
\pdfglyphtounicode{ceilingrightBig}{2309}
\pdfglyphtounicode{ceilingrightbigg}{2309}
\pdfglyphtounicode{ceilingrightBigg}{2309}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{radicalBig}{221A}
\pdfglyphtounicode{radicalbigg}{221A}
\pdfglyphtounicode{radicalBigg}{221A}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{uniontext}{22C3}
\pdfglyphtounicode{uniondisplay}{22C3}
\pdfglyphtounicode{intersectiontext}{22C2}
\pdfglyphtounicode{intersectiondisplay}{22C2}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{logicalandtext}{22C0}
\pdfglyphtounicode{logicalanddisplay}{22C0}
\pdfglyphtounicode{logicalortext}{22C1}
\pdfglyphtounicode{logicalordisplay}{22C1}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{parenrightbt}{23A0}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{hatwidest}{005E}
\pdfglyphtounicode{arrowvertex}{23D0}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{braceex}{23AA}
\fi

\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\one}{\mathbf 1}
\newcommand{\A}{\mathsf A}
\newcommand{\C}{\mathsf C}
\newcommand{\D}{\mathsf D}
\newcommand{\Sfin}{\mathsf S}
\newcommand{\X}{\mathsf X}
\newcommand{\Reg}{\mathcal R}
\newcommand{\LL}{\mathcal L}
\newcommand{\intt}{\operatorname{int}}
\newcommand{\co}{\operatorname{conv}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\av}{\operatorname{av}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\siga}{\Sigma^1_1}
\newcommand{\sig}[1]{\Sigma^0_{#1}}
\newcommand{\pio}[1]{\Pi^0_{#1}}
\newcommand{\halt}{\mathbf 0'}
\newcommand{\cyl}[1]{\mathord{\uparrow}#1}

\newcommand{\parthead}[1]{\par\noindent\textbf{#1.}\enspace}
\newcommand{\dref}[1]{Definition~\ref{#1}}
\newcommand{\lref}[1]{Lemma~\ref{#1}}
\newcommand{\tref}[1]{Theorem~\ref{#1}}
\newcommand{\pref}[1]{Proposition~\ref{#1}}
\newcommand{\crefsec}[1]{Section~\ref{#1}}
\setlist[enumerate]{label=\textup{(\arabic*)},leftmargin=*}

\begin{document}
\title[Attainable link rates for robust invariance]{Attainable Link Rates for Robust Invariance in Networked Control}
\author{Haibo Lu}
\address{Shanghai Institute of Technology, Shanghai, China}
\date{23 December 2026}
\begin{abstract}
Which link budgets let distributed controllers keep the state at a
prescribed depth inside a joint target after every update?
We study polynomial plants with finite readings and actions,
subject to independent bounded disturbances. We bound the worst
average alphabet costs over long intervals and require one protocol
to tolerate a larger disturbance radius. For rational data and
budgets, feasibility is $\siga$-, $\sig{4}$-, $\sig{3}$- and $\sig{1}$-complete
for arbitrary protocols, computable protocols, computable protocols
with computable window bounds and finite machines, respectively.
In the full budget space, the four regions have a common
closure, which is convex. For binary peaks we characterize their joint
restrictions to $[0,h]^d$ for rational $0<h<1$, with auxiliary links
at peak. One plant with an ellipsoidal target realizes these levels
on two-by-two budget matrices with fixed row and column sums.
For arbitrary protocols, a feasible interval can lack a Borel
selection of alphabet sizes for all ticks.
\end{abstract}

\maketitle
\section{Introduction}\label{sec:intro}

Kawan and Delvenne \cite[preprint, p.~1]{KD} ask which rates $R_{ij}$
from the output of each subsystem $i$ to the input of each subsystem
$j$ suffice for a given control objective. Their network entropy set
addresses a related question in which each input has a bound on the
total incoming rate. To see why the allocation among links matters,
suppose we move one bit of capacity from one incoming link to another.
The total stays the same, but the second encoder may never observe
the part of the state that the first encoder needs to report.

We study strong invariance of a joint set. Fix a compact target $Q$,
a positive depth $\eta$, and local discrete-time polynomial plants
with an independent additive disturbance of size at most one in
every coordinate. Starting from any state in $Q$, we require the
closed cube of radius $\eta$ about the state after each update to
lie in $Q$, for all disturbances and all admissible sensor readings.
Readings and actions take values in finite sets. Each sensor encodes
its own history of readings. Each controller acts on the messages it
has received, including those sent at the current tick. A sensor and
a controller at the same vertex have separate histories.

The calendar of an edge $e$ specifies in advance the alphabet size
$M_e(t)$ at every tick $t$, subject to a finite peak. We ask whether
a single protocol can meet the safety requirement and satisfy
\begin{equation}\label{eq:intro}
 \limsup_{n\to\infty}\ \sup_{a\ge0}
        \frac{1}{n}\sum_{t=a}^{a+n-1}\log_2 M_e(t)\ \le\ R_e
                       \qquad\text{on every edge }e .
\end{equation}
A finite startup cost has no effect on \eqref{eq:intro}. But the
supremum over starting times counts long intervals of high cost
however late they occur. We ask about attainment at the stated
rates, since even a small increase on every link can simplify the
problem considerably.

\subsection{Attainment and robustness}
We consider two safety requirements. In the first, the disturbance
radius is one. In the second, we require a \emph{reserve}, meaning
that the same protocol must work at some larger radius with the
same depth and rates.

We write $\A$ for arbitrary protocols and $\C$ for protocols given
by total algorithms on times and finite histories, without rate
oracles. A protocol of type $\D$ is computable and also supplies
a total algorithm for a window length $N(k)$ at each precision
$k\ge1$. On every interval of length at least $N(k)$, the average
cost on each edge $e$ must be at most $R_e+2^{-k}$. In type
$\Sfin$ both the devices and their clocks have finite state.

An instance specifies the graph, the integer peaks, the budgets,
the polynomials, the finite action values, the semialgebraic target
and reading relations, and the depth. The plant data are rational.
For decision problems the budgets are rational too. Varying the
budgets on a fixed plant leaves all other data fixed. Completeness
is under computable many-one reductions.
The symbols $\sig{k}$ and $\pio{k}$ count alternating blocks of number
quantifiers starting with an existential and a universal block,
respectively. Effective analytic complexity $\siga$ allows an initial
existential quantifier over infinite sequences of natural numbers
followed by an arithmetic test.

\begin{mainthm}\label{thm:levels}
For rational budgets the membership problems in \eqref{eq:intro}
are complete at the following levels.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Safety & $\A$ & $\C$ & $\D$ & $\Sfin$\\
\midrule
Prescribed radius & $\siga$ & $\sig{4}$ & $\sig{3}$ & $\sig{2}$\\
With a disturbance reserve & $\siga$ & $\sig{4}$ & $\sig{3}$ & $\sig{1}$\\
\bottomrule
\end{tabular}
\end{center}
One fixed plant on two sources and two sinks attains all the
lower bounds with a single ellipsoidal target, depth one and
binary peaks. Its entire budget matrix is
\begin{equation}\label{eq:featured}
     \frac12\begin{pmatrix}1+t&2-t\\2-t&1+t\end{pmatrix},
                  \qquad 1/4\le t\le3/4 .
\end{equation}
Every row and column sums to $3/2$. On this plant the sets of
feasible real $t$ for $\A$ can be non-Borel for both specifications.
There can even be a closed subinterval on which every budget
is feasible with a common reserve but no Borel function of $t$
chooses successful alphabet sizes at all ticks.

For equal actions and disturbances the updates can be strict
contractions in a common weighted maximum norm on enclosing
boxes. The reserve row alone admits a realization on the same
graph with one ellipsoid in which the plant forgets its initial
state in bounded time for any fixed inputs and disturbances.
\end{mainthm}

Why does the complexity change in the $\Sfin$ column? In the
construction for radius one, a finite machine sends a periodic word
while the plant tests the sign of a product whose magnitude tends to
zero. An extreme disturbance sequence can reveal a failure arbitrarily
late. With a reserve, by contrast, safety of a given finite machine
has a finite certificate. We can realize the reserve row without the
product test. Even then, a protocol may need unbounded memory although
the plant forgets its initial state in bounded time.

\subsection{The shape of the regions}
Our main result, \tref{thm:range}, describes which four regions can
occur together when we require a reserve. Suppose the peaks are
binary and the auxiliary links have budget one. As the remaining
$d$ budgets vary freely in $\R_+^d$, the four regions have the same
closure $\overline{\Reg}$, a convex upper set. We take this closure
before restricting budgets to $I=[0,h]^d$ with rational $0<h<1$.
Every region contains
$I\cap\intt\overline{\Reg}$, so within $I$ the types can differ
only on $I\cap\partial\overline{\Reg}$. Taking closures after
restriction can lose points where $\overline{\Reg}$ just meets
a face of the box.

For a given admissible closed set, the region for arbitrary
protocols may be any effective analytic upper set between these
interior and closed bounds, subject to nesting. Each of the other
regions is a countable union of upper orthants restricted to $I$.
The effective description of their bases depends on which
algorithms must exist. For rational polyhedral envelopes the
theorem also describes joint prescription at both radii.
Even along a segment of minimal budgets the section for arbitrary
protocols can be non-Borel.

Suppose every budget in an interval is feasible. Can we choose a
successful calendar as a Borel function of the budget? On one fixed
plant we can encode the first argument $z$ of any closed relation
between binary sequences and sequences of natural numbers in the
parameter $t$. Given $z$ and any successful calendar at radius one,
a Borel map recovers a compatible second argument
(\pref{prop:nonselection}). A Borel choice of calendars can thus
fail to exist even on a feasible interval. Yet after any fixed
positive increase on every link, a finite list of periodic protocols
suffices throughout that interval.

Convergence to the boundary can be slow even when the closed
region is computable. We construct such a region in two dimensions. In each
realization there is an exposed rational point such that any
protocol attaining it needs window bounds that eventually exceed
every primitive recursive function of the precision. Nevertheless,
one realization admits computable bounds at every rational point
of the region (\tref{thm:slow}).

To realize a prescribed region, we let a controller with no inputs
run a program that selects rates. While the program computes the
next rate, the plant continues to require the last one verified.
Two terminals receive independent queries about columns in
successive rows of the computation. We check each step by comparing
the answers in the joint target, even if the program stops and
restarts. Once a rational rate is approved, the controller generates
the corresponding demands by rotating a finite word.

When the prescribed closed set is nonempty, we round up so that
the average cost vector on each finite prefix dominates some point
of the set, coordinate by coordinate. At a boundary point we use a
separating linear functional to bound the frequency of restarts.
We can then extract from arbitrarily long runs an infinite computation
that inherits \emph{all} subinterval bounds. The difficulty is to
recover bounds on its choices even if the computation obtained in
the limit is no longer computable.

The graph determines whether this range of complexity is possible.
Fix a directed graph with at most one edge per ordered pair. We vary
the plant, assume binary peaks and rational budgets, and require a
reserve. For disjoint communication pairs we obtain a finite graph
test at each grid resolution, and the four classes agree. If two
edges share an endpoint, even as consecutive edges of a directed
walk, all four levels in the reserve row of \tref{thm:levels} occur
(\tref{thm:graph}). Extra links of rate zero may still transmit
infinitely often. We find long intervals free of such transmissions
and allow the sensors to start a fresh test anywhere in them.

A different threshold appears if we bound the cumulative excess on
each interval by a fixed $B$. For a common peak $P$, the threshold
is the smallest positive gap between the costs $\log_2 m$ for
$1\le m\le P$. Below it, every fixed plant has only finitely many
minimal rate vectors. At or above it, membership can again be
undecidable on a single fixed plant (\tref{thm:burst}).

\subsection{Relation to previous work}
The network entropy set of Kawan and Delvenne is closed and convex
\cite[Proposition~V.3]{KD}. Matveev and Savkin
\cite[Theorem~2]{MS} already gave a capacity-domain equivalence
for linear exponential stabilization under their Assumptions~1--4.
The vector of logarithms of unstable eigenvalue moduli must lie in
the interior of an almost additive capacity domain of a control-based
network extension. Here the objective, the sensor histories and
the question at equality are different. Partial observation in
topological feedback entropy was studied by Hagihara and Nair
\cite{HN}. For uncertain systems Tomar, Rungger and Zamani
\cite[Theorem~6 in the preprint]{TRZ} identify invariance feedback
entropy with an infimum of coder--controller rates. Yao \cite[abstract]{Yao} separates strict
and ordinary invariance entropy using a Cantor coordinate that
stores an infinite instruction. Here every coordinate is disturbed
independently, and the reserve construction can even forget the
initial state in bounded time.

Pnueli and Rosner \cite{PR} prove undecidability of realizing
a temporal specification by finite-state processes on a given
distributed architecture. Finkbeiner and Schewe \cite{FS}
characterize undecidable architectures by information forks in
their synthesis model. Janin
\cite[abstract]{Janin} gives $\pio{1}$-completeness for two-process
safety games and $\siga$-completeness for general $\omega$-regular
conditions. More recently, Bollig et al.\ \cite{Bollig} study
distributed synthesis when an adversary controls message delivery.
For arbitrary protocols at a fixed radius and a fixed burst bound,
finite branching gives a $\pio{1}$ upper bound on rational membership
(\tref{thm:burst}). With the long-window condition \eqref{eq:intro}
we must also choose a function $k\mapsto N(k)$ as in
\eqref{eq:tables}. This function bounds the lengths of windows on
which the average exceeds the budget by more than $2^{-k}$.
We determine which \emph{sets of budgets} can result from this
additional quantifier, simultaneously for the four protocol classes.

Related computability questions concern estimation and stabilization
over noisy channels \cite{BBD} and the capacity functions of classical
multiuser channels \cite[Theorem~1.1]{Peng}. The links here transmit
their chosen letters exactly. In \crefsec{sec:allocation} the envelope $K$ used for the
five reductions is a rational polyhedron. The quantifier over one
protocol for all initial states also distinguishes this problem
from global polynomial controllability \cite[Theorem~1.3]{Lu},
where a steering input can be chosen for each pair of states.

\parthead{Organization}
The finite tables in \crefsec{sec:model} give the window criterion
\eqref{eq:tables} and the common closure. Section~\ref{sec:range}
proves necessity in \tref{thm:range}. For sufficiency we check
computations locally in \crefsec{sec:impl}, use them to select
rates in \crefsec{sec:realization} and combine the two safety
specifications in \crefsec{sec:joint}. Section~\ref{sec:slow}
tests the limits of the finite-state description at radius one.
The reductions and selection results for \tref{thm:levels}
start with auxiliary edges in \crefsec{sec:allocation}.
Section~\ref{sec:allpriced} implements them on the four edges
of \eqref{eq:featured}, and \tref{thm:convex}\textup{(4)}
in \crefsec{sec:infinite} supplies the ellipsoid.
The circulation test in \tref{thm:arch}\textup{(1)} gives one
side of the graph dichotomy in \crefsec{sec:dichotomy}.
Section~\ref{sec:burst} replaces long-window rates by hard bounds
on cumulative excess. Section~\ref{sec:convex} treats joint convex
targets and compares them with product targets.

\parthead{Conventions and notation}
Time and indices start at zero unless otherwise indicated, and
$\N=\{0,1,\ldots\}$. All vector inequalities, maxima and minima
are componentwise. We write $\one$ for an all-ones vector and use
the maximum norm on states. Logarithms in rates are to base two.
A finite interval $[a,b)$ of ticks consists of the integers
$a,\ldots,b-1$.

\section{Information, disturbances and capacity}\label{sec:model}

Each link has its own clock and a finite alphabet at each tick.
To specify what can be sent over a link, we must distinguish the
histories available at its two ends, even when both ends belong
to the same subsystem.

\subsection{Local histories and joint safety}\label{sec:histories}
Let $G=(V,E)$ be a finite directed graph. At vertex $i$ the state
$x_i(t)\in\R^{n_i}$ evolves by
\begin{equation}\label{eq:plant}
 x_i(t+1)=F_i(x_i(t),u_i(t))+w_i(t),\qquad
 \|w_i(t)\|_\infty\le r .
\end{equation}
The maps are rational polynomials. Each action alphabet $U_i$ is a
nonempty finite set of rational vectors. Every coordinate of the
disturbance is free to vary throughout its interval at every tick.
The target $Q\subset\prod_i\R^{n_i}$ is a nonempty compact rational
semialgebraic set. It need not be a product. Write
\[
 Q_\eta=\{x:x+[-\eta,\eta]^{\sum_i n_i}\subset Q\},
 \qquad \eta\in\Q,\quad \eta>0 .
\]
The number $\eta$ is part of the specification.

A sensor at $i$ receives a letter $y_i(t)$ in a nonempty finite set.
The permitted pairs $(x_i,y_i)$ form a total rational semialgebraic
relation. This includes finite quantization after a bounded additive
measurement error. All permitted choices are possible. The following
order of events fixes the information pattern at $t=0,1,\ldots$.
\begin{enumerate}
\item Each sensor knows $y_i(0),\ldots,y_i(t)$ and sends a letter on
each outgoing edge. The sends are simultaneous.
\item Each controller knows the histories of all its incoming letters,
including those just sent. It chooses $u_i(t)$.
\item The disturbance in \eqref{eq:plant} acts.
\end{enumerate}
The maps in the first two steps are deterministic and may depend on
time. A device can reconstruct its own earlier decisions. Co-location
confers no access to the other device's observations or memory. A loop
is a paid edge.

\begin{definition}\label{def:safety}
A protocol is safe at radius $r$ if, for every $x(0)\in Q$ and all
admissible readings and disturbances,
\begin{equation}\label{eq:depth}
                    x(t)\in Q_\eta\qquad(t\ge1).
\end{equation}
We use subscript $0$ for safety at the prescribed radius $r=1$, and
subscript $+$ for safety of one protocol at \emph{some} $r>1$.
In the latter case we say that the protocol has a \emph{disturbance
reserve}.
\end{definition}

We normalize the prescribed radius to one for convenience. By
monotonicity, if a protocol has a reserve we can take the larger
radius to be rational. The depth in \eqref{eq:depth} measures the
distance to the complement of the target. In particular,
$\dist_\infty(x(t),Q^c)\ge\eta$ for $t\ge1$. A reserve enlarges
the set of disturbances allowed at every tick.

\subsection{Long windows and algorithms}\label{sec:protocols}
For each edge $e$ fix an integer peak $P_e\ge2$. The protocol prescribes
integers $1\le M_e(t)\le P_e$ in advance, independently of all trials.
Its letters at $t$ are $1,\ldots,M_e(t)$, at cost
$c_e(t)=\log_2 M_e(t)$. In particular a singleton carries no information.
For a bounded sequence $c$ and a nonempty finite integer interval $J$,
put $\av_J c=|J|^{-1}\sum_{t\in J}c(t)$. We use the rates
\begin{equation}\label{eq:window}
 \LL(c)=\lim_{n\to\infty}\sup_{a\ge0}\av_{[a,a+n)}c
       =\inf_{n\ge1}\sup_{a\ge0}\av_{[a,a+n)}c .
\end{equation}
Indeed, for any fixed block length we can partition a long interval
into whole blocks and a remainder of bounded length. The limsup is
therefore at most the supremum of the block averages for each block
length, and hence at most the infimum in \eqref{eq:window}. The
liminf is at least that infimum.

A link of rate zero can still be used infinitely often. For binary
costs the rate is the upper Banach density of the ones. The choice
of starting time matters. Runs of $j$ ones starting at $2^{2^j}$,
with zeros elsewhere, have upper asymptotic density zero but rate one.

\begin{definition}\label{def:types}
Let $R\in\R_+^E$. The region $\Reg_\tau^\X$, for
$\tau\in\{0,+\}$, consists of the $R$ for which one safe protocol of
type $\X$ satisfies $\LL(c_e)\le R_e$ on every edge.
\begin{description}[style=multiline,leftmargin=2.4em,font=\normalfont]
\item[$\A$] Arbitrary maps on the discrete histories and arbitrary calendars
$M_e$ are allowed.
\item[$\C$] Total algorithms give the calendars and all the local maps,
including their values on unreachable formal histories.
\item[$\D$] A protocol of type $\C$ comes with a total algorithm
for $N\colon\N_{>0}\to\N_{>0}$ such that
\begin{equation}\label{eq:mod}
 |J|\ge N(k)\quad\Longrightarrow\quad
      \av_J c_e\le R_e+2^{-k}\qquad(e\in E,\ k\ge1).
\end{equation}
\item[$\Sfin$] The devices are finite transducers with fixed initial
states. Autonomous finite machines generate the calendars. There is
no additional time input.
\end{description}
\end{definition}

All maps of type $\A$ are Borel on their discrete domains. We allow
different programs at different budgets, but no algorithm has the
real rate vector as an oracle. Since finite clocks are ultimately
periodic, bounds on the transient and the period give a computable
$N$ whenever the period means meet $R$. Thus
\begin{equation}\label{eq:nest}
 \Reg_\tau^{\Sfin}\subseteq\Reg_\tau^\D
 \subseteq\Reg_\tau^\C\subseteq\Reg_\tau^\A,\qquad
 \Reg_+^\X\subseteq\Reg_0^\X .
\end{equation}

\subsection{A finite test for a disturbance reserve}\label{sec:mesh}
A finite history table lists the calendars and all choices through a
given number of ticks. For rational $r$ its safety is decidable by
quantifier elimination over the reals \cite[Chapter~2]{BPR}. For each
discrete trial one tests for initial states, disturbances and readings
consistent with a failure of \eqref{eq:depth}. Grid approximation
provides a further test valid for infinite protocols. Liu
\cite[Theorem~2 in the preprint]{Liu} constructs a finite abstraction
between two levels of perturbation and label strengthening. Here
we keep the same depth, discrete observations, and local history
maps on both sides of the approximation.

\begin{proposition}\label{prop:mesh}
There is an effective sequence of finite nondeterministic plants for
the same sensors and controllers such that a given protocol has a
disturbance reserve if and only if it is safe on at least one plant
in the sequence. This holds for arbitrary protocols, with unchanged
calendars and initial memories. In particular, safety with a reserve is
computably enumerable for a given finite-state protocol.
\end{proposition}

\begin{proof}
We enumerate rational pairs $(s,h)$ with $s>1$ and $h>0$. For each
pair we can effectively find a box containing $Q$ and all its
one-step images at radius $s$. We cover the box by closed rational
cubes of diameter at most $h$ in the maximum norm. The initial
abstract state represents exactly $Q$. Each subsequent state
represents an entire cube and is unsafe unless the cube lies in $Q_\eta$.

From a safe state denoting $B$ (initially $B=Q$), the possible joint
readings $y$ are all those permitted at some $x\in B$. Given $y$ and
the chosen joint action $u$, a cube $B'$ is a possible successor when
\begin{equation}\label{eq:mesh}
 \exists x\in B\quad
 y\text{ is permitted at }x,\qquad
 B'\cap(F(x,u)+[-s,s]^{\sum_i n_i})\ne\varnothing .
\end{equation}
These tests are semialgebraic. Each sensor sees only its component
of $y$. We can follow any concrete run at radius $s$ in the finite
plant up to the first unsafe cube. Hence safety on the finite plant
implies safety at $s$.

Conversely, suppose the protocol is safe at $r'>1$ and choose a pair
with $s+h\le r'$. We prove by induction along each abstract history
that every point of the current set is reachable at radius $r'$ with
the \emph{same} past readings and actions. This holds initially since
the initial set is $Q$. For a transition in \eqref{eq:mesh}, we can
therefore reach the witnessing $x$ and take the indicated readings.
The protocol then chooses $u$. One disturbance of size at most $s$
reaches a point of $B'$. Every other point of $B'$ is within $h$ of
that point, so we can reach it by changing just this last disturbance
within the bound $r'$. This proves the induction and gives
$B'\subset Q_\eta$.

The induction requires no regularity of the reading relation.
For finite machines we can test safety on each finite plant by
reachability in a finite product graph.
\end{proof}

The two radii in the proof permit the whole successor cube to be used
at the next step. At a prescribed radius the same induction would
need extra information about the reachable part of the cube.

\subsection{Reusing finite tables}\label{sec:tables}
A table that succeeds from all of $Q$ may be used after any successful
prefix. At a boundary between tables every device starts a new history.
This observation gives both a test at equality and a description of
the closure.

\begin{proposition}\label{prop:tables}
Fix rational $R$ and a rational radius. For $N\colon\N_{>0}\to\N_{>0}$ and
$m\ge1$, let $T_m(N)$ mean that a safe $m$-tick table exists satisfying
\eqref{eq:mod} for every $k\le m$ and every subinterval of the table.
For $\A,\C,\D$, respectively, feasibility is equivalent to
\begin{equation}\label{eq:tables}
                \exists N\quad \forall m\quad T_m(N),
\end{equation}
where $N$ is arbitrary, the pointwise eventually constant limit of a
computable array, or computable, respectively. With a reserve, one
first chooses a single rational radius greater than one.
\end{proposition}

\begin{proof}
\emph{Necessity.} For an arbitrary feasible protocol a modulus exists
by \eqref{eq:window}. In type $\C$ we can enumerate, for each $k$,
the intervals on which the cost bound in \eqref{eq:mod} fails on
some edge, ignoring the length restriction. We can compare a finite
sum of logarithms with a rational by clearing denominators and
comparing integer powers. We start with a bound of one. Each time
we find a violation we set the bound to one more than the largest
length seen so far. Since
the lengths of violations are bounded, this approximation stabilizes
at a valid bound. In type $\D$ the bound is part of the protocol.

\emph{Sufficiency.} We concatenate tables of lengths $1,2,\ldots$.
In type $\C$, when choosing the table of length $m$ we try successive
approximations to $N(1),\ldots,N(m)$ starting at stage $m$. We stop
as soon as a table passes. The search terminates because these
finitely many approximations stabilize and a table exists for their
final values. For each fixed $k$, all sufficiently late tables are
therefore tested with the final value of $N(k)$. In the other two
cases we use $N$ directly.

To estimate the average over a window of length $n$, put
$p=\max(\{0\}\cup\{\ceil{\log_2 P_e}:e\in E\})$.
Beyond a fixed initial segment of length $H$, every table has length
at least $N(k+1)$ and tests precision $k+1$ correctly. After we
discard the part of the window in that initial segment, only the
two end pieces can be too short for the test. Discarding each such
piece of length less than $N(k+1)$, we bound the average cost
on edge $e$ by
\[
 R_e+2^{-k-1}+p\big(H+2N(k+1)\big)/n .
\]
For $\D$ we can take
$H=\sum_{m<\max(k+1,N(k+1))}m$, which gives a computable bound
at precision $k$. In both algorithmic cases each device can
reconstruct the required table from the time.
\end{proof}

Let $W_\tau$ consist of the mean cost vectors of nonempty successful
finite tables at the prescribed radius or at some larger rational
radius, as appropriate. We use the ambient topology of $\R^E$.
\begin{corollary}\label{cor:closed}
For all four types,
\begin{equation}\label{eq:closure}
 \cl\Reg_\tau^\X=\cl(\co W_\tau+\R_+^E).
\end{equation}
A budget can be met with strict inequality on every edge exactly
when it strictly dominates one member of $W_\tau$.
\end{corollary}

\begin{proof}
Given an attainable vector, the mean of a sufficiently long prefix
lies below any prescribed strict enlargement of that vector.
Conversely, we can repeat any successful finite table periodically.
This proves the strict inequality criterion. It also gives both
inclusions in \eqref{eq:closure} once we allow time sharing.
Indeed, we can approximate any convex combination of two table
means by concatenating suitable numbers of copies of the tables
and repeating the result. Both tables work at the smaller of their
two radii.
\end{proof}

\section{Which rate regions can occur?}\label{sec:range}

By \eqref{eq:nest}, each plant, target and collection of sensors
gives eight upper sets. Which of these sets can we prescribe
simultaneously? We first characterize the four regions with a
disturbance reserve. Comparing them with the regions at the
prescribed radius on the same plant will show where storage in
the physical state matters.

For comparison, every compact convex set in finite dimensions
is a rotation set for some continuous potential on a one-sided
full shift \cite[Theorem~A in the preprint]{KW}. In that problem
the vectors are integrals against invariant probability measures.
Here a point must be realized by one protocol with a uniform bound
on all sufficiently long intervals. Even after the convex set has
been fixed, that requirement leaves a choice of boundary sets.

\subsection{Descriptions of upper sets}\label{sec:descriptions}
Throughout this section every peak is two. We vary the budgets of
$d\ge1$ distinguished edges independently. The remaining edges have
budget one, which they meet automatically. We also write
$\Reg_\tau^\X$ for the resulting region in $\R_+^d$. Fix rationals
\[
                 0<h<\beta<1,\qquad I=[0,h]^d .
\]
The room between the box and the peak allows a trial to start at a
strictly higher price than any point being tested. Put
$U_\tau^\X=I\cap\Reg_\tau^\X$ and
\begin{equation}\label{eq:envelope}
\begin{split}
 B_\tau&=\{b\in\Q^d\cap(0,\beta)^d:
     \text{a safe finite table has mean strictly below } b\},\\
 K_\tau&=\cl(\co B_\tau+\R_+^d).
\end{split}
\end{equation}
Here strict inequality is required in every priced coordinate.
The hull of the empty set is empty. By \eqref{eq:closure},
$\cl\Reg_\tau^\X$ and $K_\tau$ agree on $[0,\beta)^d$.
In particular
\[
 I\cap\cl\Reg_\tau^\X=I\cap K_\tau .
\]
This need not be $\cl(I\cap\Reg_\tau^\X)$.

We recall the effective descriptions used below. A predicate is
$\sig{k}$ or $\pio{k}$ if it has $k$ alternating blocks of number
quantifiers, starting with an existential or universal block,
respectively, over a decidable predicate. A computably enumerable
(c.e.) set has a $\sig{1}$ description. We use computable many-one
reductions for completeness on discrete inputs.

An \emph{effective analytic} set has a $\siga$ definition. Given
a name for the real argument, we quantify existentially over
$\N^\N$ and then apply an arithmetic predicate. Equivalently, we
can represent a point of $I$ in binary, allowing either expansion
when there are two. At level $t$ a decidable tree test reads the
first $t$ digits of each coordinate and the first $t$ entries of a
witness in $\N^\N$. Membership means that some such pair of sequences
passes at every level.

To obtain the tree test, we put the arithmetic predicate in prenex
form. For each existential number quantifier we include in the
witness a function of the preceding universal variables. At level
$t$ we dovetail the tests for $t$ steps, postponing a test whenever
it needs more data. We also require all shorter checks to pass.
Thus every finite rejection is eventually detected. Conversely,
digit evaluation and equality of names are arithmetic.

For $a\in\R^d$ write $\cyl a=\{x:x\ge a\}$. The next definition
separates the geometry of the closed region from the selection of
points on its boundary.

\begin{definition}\label{def:admissible}
A closed upper set $K$ and four subsets $U^\X$ of $I$ satisfy the
\emph{range conditions} if the following requirements hold.
\begin{enumerate}
\item $K=\cl(\co B+\R_+^d)$ for a c.e.\ set
$B\subset\Q^d\cap(0,\beta)^d$, and
\begin{equation}\label{eq:chain}
 I\cap\intt K\subseteq U^{\Sfin}\subseteq U^\D\subseteq U^\C
       \subseteq U^\A\subseteq I\cap K .
\end{equation}
Here $\intt$ is ambient interior.
\item $U^\A$ is an effective analytic upper set relative to $I$.
\item There are $\pio{2}$ index sets $G_C,G_D$ and uniformly computable
arrays of dyadic vectors $b_{jrs},a_{js}\in[0,\beta]^d$ such that
\begin{align}
 U^\C&=I\cap\bigcup_{j\in G_C}\cyl{v_j},&
 v_j&=\inf_{r\ge1}\sup_{s\ge1} b_{jrs},\label{eq:C}\\
 U^\D&=I\cap\bigcup_{j\in G_D}\cyl{u_j},&
 u_j&=\sup_{s\ge1}a_{js}.\label{eq:D}
\end{align}
All extrema are coordinatewise. The arrays are total even on
ineligible indices.
\item $U^{\Sfin}=I\cap\bigcup_{s\in L}\cyl s$ for a c.e.\ set
$L\subset I\cap\Q^d$.
\end{enumerate}
\end{definition}

For example, in one dimension take $B=\{h\}$, so $K=[h,\infty)$.
Since $I\cap\intt K=\varnothing$, we can take $U^\A=\{h\}$
and $G_C=G_D=L=\varnothing$, with zero arrays. In a realization
of these data the finite-state section has empty closure, whereas
$I\cap\cl\Reg^{\Sfin}=\{h\}$.

For the prescribed radius we also use a weaker requirement in
item~(4). A c.e.\ list gives pairs $(s,M)$ of a rational $s\in I$
and a machine $M$ with no input, and
\begin{equation}\label{eq:S}
 U^{\Sfin}= I\cap\bigcup_{\substack{(s,M)\ \mathrm{listed}\\
                    M\ \mathrm{never\ halts}}}\cyl s .
\end{equation}
We call the list \emph{internal to $K$} if every listed $s$ belongs
to $K$, including those with a halting machine. If rational membership
in $I\cap K$ is c.e., the list can be restricted to such points by
dovetailing, without changing the union.

\subsection{The joint range theorem}\label{sec:statement}
In the necessity proof we obtain $v_j$ in \eqref{eq:C} by
truncating the rate of a program at $\beta$ in each coordinate.
For $u_j$ in \eqref{eq:D} we truncate the least vector certified
by a specified window bound in the same way. For any $y\ge0$ and $R\in I$,
\[
       \min(y,\beta\one)\le R\quad\Longleftrightarrow\quad y\le R ,
\]
since $h<\beta$. Thus truncation preserves exactly the comparisons
needed in the box.

\begin{mainthm}\label{thm:range}
For binary peaks, the following statements hold for every $d,h,\beta$
with $d\ge1$ and rational $0<h<\beta<1$.
\begin{enumerate}
\item With a disturbance reserve the possible tuples
$(K_+,(U_+^\X)_\X)$ are exactly those in
\dref{def:admissible}. Each can be realized with the same tuple
at the prescribed radius. The plant can forget its initial state
after a bounded number of ticks for every fixed sequence of actions
and disturbances.
\item At the prescribed radius, items \textup{(1)--(3)} of
\dref{def:admissible} and \eqref{eq:S} are necessary. They suffice
when \eqref{eq:S} has a list internal to $K_0$. In particular the
description is exact for rational polyhedral $K_0$.
\item The two realizations may be prescribed jointly, subject to
the hypotheses for sufficiency in \textup{(1)} and \textup{(2)} and
\begin{equation}\label{eq:vertical}
          K_+\subseteq K_0,\qquad U_+^\X\subseteq U_0^\X
                    \quad(\X=\A,\C,\D,\Sfin).
\end{equation}
If only $\A,\C,\D$ are specified, items \textup{(1)--(3)} of
\dref{def:admissible} for each specification and \eqref{eq:vertical}
are necessary and sufficient, with $\Sfin$ omitted throughout.
In particular the first inclusion in \eqref{eq:chain} becomes
$I\cap\intt K_\tau\subseteq U_\tau^\D$.
\end{enumerate}
In each realization the priced graph can be any prescribed simple
bipartite graph with $d$ edges directed from sources to sinks.
Four auxiliary edges form a tree attached at one source. In all three parts the updates can be contractions in a common
weighted maximum norm on enclosing boxes for equal local actions
and disturbances.
The plants have rational polynomial dynamics, finite actions, finitely
many readings obtained after bounded measurement errors, and a target
which is a finite union of rational boxes. One may take $\eta=1$.
\end{mainthm}

Section~\ref{sec:slow} gives another sufficient hypothesis on
$K_0$ and shows why \eqref{eq:S} alone fails in general.

\subsection{What a protocol determines}\label{sec:necessary}
The necessity argument applies to graphs with feedback and correlated
initial states. We give it for the two radii together.

\begin{proof}[Proof of the necessary conditions in \tref{thm:range}]
\textup{(1)} By the finite tests in \crefsec{sec:mesh}, the set
$B_\tau$ in \eqref{eq:envelope} is c.e. We first verify the two
outer inclusions in \eqref{eq:chain}. For $x\in I\cap\intt K_\tau$
some convex combination of generators lies strictly below $x$.
The strict inequalities persist when we approximate the combination
by periodically reusing finite tables. Thus $x\in U_\tau^{\Sfin}$.

Conversely, suppose a protocol achieves $R\in I$. For each sufficiently
small $\epsilon>0$ we can choose a rational vector
$R<b<R+\epsilon\one<\beta\one$. By \eqref{eq:window} some long
prefix has mean strictly below $b$, so $b\in B_\tau$. Letting
$\epsilon$ tend to zero gives $R\in K_\tau$ by \eqref{eq:envelope},
in agreement with \eqref{eq:closure}. The remaining inclusions in
\eqref{eq:chain} follow from \eqref{eq:nest}.

\emph{Arbitrary protocols.} One sequence of integers codes the local
tables and calendars, and a second codes a window bound. Given a name
for the budget, we can express consistency, safety on every finite
prefix and \eqref{eq:mod} by arithmetic tests. We may include a
larger rational radius in the code. This proves effective analyticity.
The upper-set condition follows from monotonicity.

\emph{Computable protocols.} We enumerate candidate programs for
$\C$, including a rational radius $\rho>1$ in the index in the
reserve case. Totality, legality and safety together form a
$\pio{2}$ test. For each horizon there must be a step bound by
which the program has computed all formal table entries for that
horizon and they have passed the finite test.

For an eligible program $j$ we obtain \eqref{eq:C} from
\eqref{eq:window} as follows. For window length $r$, we simulate
the program for $s$ steps on all starts up to $s$. We take the
coordinatewise maximum of zero and the completed length-$r$
averages, truncate at $\beta$ and round down to multiples of
$2^{-s}$. Each fixed start eventually contributes, so the supremum
over $s$ is the truncated worst average. Truncation commutes
with both extrema in \eqref{eq:C} and preserves all comparisons
in $I$.

\emph{Computable window bounds.} For $\D$ we include a program
for $N$ and test its totality as well. For this pair of programs
the least vector certified by $N$ is
\begin{equation}\label{eq:cert}
 \max\left(0,\ \sup_{\substack{k\ge1,\,J\\|J|\ge N(k)}}
       \big(\av_J c-2^{-k}\one\big)\right).
\end{equation}
Indeed, each inequality in \eqref{eq:mod} contributes one lower
bound on $R$ in \eqref{eq:cert}. By simulating the finite computations
we obtain dyadic lower approximations to \eqref{eq:cert} truncated
at $\beta$, as required in \eqref{eq:D}.

\emph{Finite machines.} A finite clock has rational period means.
By \pref{prop:mesh} we can enumerate the successful finite machines
with a reserve and retain the means in $I$.

\par\noindent\textup{(2)} The same reasoning applies at radius one
through \eqref{eq:cert}. For fixed finite machines a failure is
detectable on a finite prefix. A machine searching for such a prefix
gives exactly the test in \eqref{eq:S}, with $s$ the vector of
period means.

\par\noindent\textup{(3)} Monotonicity in the radius gives
\eqref{eq:vertical} by \eqref{eq:envelope} and \eqref{eq:nest}.
\end{proof}

\section{How a plant with short memory checks a computation}\label{sec:impl}

The construction for \tref{thm:range} begins with a controller
that receives no inputs. At each tick it prescribes a minimum
alphabet size for each priced edge. We need to enforce both these
minima and the rules for choosing them, even if the computation
stops partway through. We do so with a continuous-state plant that,
for fixed actions and disturbances, forgets its initial state after
two ticks. We allow arbitrary finite peaks here because we will
use this construction again in \crefsec{sec:burst}.

\subsection{Private queries for a common array}\label{sec:array}
Fix a simple bipartite graph of priced edges, directed from sources to
sinks. At one source $v$ attach the four edges
\[
                 v\to L,\quad v\to H,\quad
                 v'\to L',\quad v'\to H ,
\]
where $v',L,L',H$ are new vertices. In our protocol each of these
edges carries a binary letter at every tick. Since the controller
at $v$ receives no inputs, its actions form a fixed word over a
finite alphabet. We call its letters commands. The first command
must be a reset $\#$. Another reset may interrupt the computation
at any tick. On each priced edge $e$, a command $\kappa$ specifies
a number $m_e(\kappa)\in\{1,\ldots,P_e\}$ of cases to distinguish.

\begin{figure}
\centering
\begin{tikzpicture}[>=Stealth,thick,
 dot/.style={circle,draw,minimum size=7.6mm,inner sep=1.2pt},
 query/.style={->,draw=blue!72!black}]
 \node[dot] (v) at (0,1.55) {$v$};
 \node[dot] (s) at (0,0) {$s$};
 \node[dot] (d) at (-2.5,1.55) {$D_1$};
 \node[dot] (e) at (-2.5,0) {$D_2$};
 \node[dot] (h) at (2.25,0) {$H$};
 \node[dot] (a) at (2.25,2.35) {$L$};
 \node[dot] (u) at (4.5,1.55) {$v'$};
 \node[dot] (b) at (6.35,2.35) {$L'$};
 \draw[->] (v)--(d); \draw[->] (v)--(e);
 \draw[->] (s)--(d); \draw[->] (s)--(e);
 \draw[query] (v)--node[above,sloped] {$p$} (a);
 \draw[query] (v)--node[above,sloped] {$p$} (h);
 \draw[query] (u)--node[above,sloped] {$p'$} (b);
 \draw[query] (u)--node[above,sloped] {$p'$} (h);
\end{tikzpicture}
\caption{Four priced edges on the left and the four query edges on the right.}
\label{fig:tree}
\end{figure}

In Figure~\ref{fig:tree} each leaf sees only one query stream.
The joint target compares answers at the two leaves with a finite
record at $H$. For a finite tiling problem,
Bernstein et al.\ \cite[authors' manuscript, p.~8, Query and
Test phases]{BZIG} compare two agents' answers at equal or
neighboring positions. The simulation
of effective subshifts by local rules in an extra dimension is
also well established \cite[Theorem~3.1]{AS}. Here the rows
start at a fixed boundary, and every prefix has a cost even if
the computation is later interrupted.

Between two successive resets let $\kappa_0,\kappa_1,\ldots$ be the nonreset
commands, indexed locally. Row $n$ of an array has cells $0,\ldots,n$
over a finite alphabet. A cell has a triple consisting of its left
neighbor, itself and its right neighbor, with distinct boundary
symbols at the two ends. We allow the following rules.
\begin{itemize}
\item Row zero has a specified initial cell. Admissibility of $\kappa_n$
is checked at the origin from its triple and finite command fields.
\item A cell already present in row $n$ is updated in row $n+1$
from its old triple and $\kappa_n$. The new cell $n+1$ is blank.
A missing right neighbor is treated as blank in a tape update.
\end{itemize}
All tests are finite. We may put finite alternatives for a machine
instruction in the command. For example, a choice to append a
unary stroke or to end the current number is visible in the
command word. We use deterministic row updates once
the command is specified.

The two queries $p,p'$ are independent fresh bits at every tick.
Each leaf and $H$ must report their respective current bits. Starting
just after a reset, a history
\begin{equation}\label{eq:marker}
                       0^i1\,0^{n-i}
\end{equation}
asks its leaf for the triple at $(n,i)$. A history with no marker
or more than one marker asks for no triple. The action of $H$ also
reports the state of a fixed automaton on the pair of bit streams.
From its old state and the current bits the new state is checked in
the target. This automaton recognizes valid histories, origin and
last positions, equality of marked positions, and adjacency in either
order. It suffices to retain the marker counts capped at two, whether
each first marker occurred initially or just now, and whether the
two first markers were simultaneous or one tick apart in either order.

The target requires equality of triples at equal positions and
agreement on the two shared cells at adjacent positions. It checks
the boundary symbols, the initial and new cells, and admissibility
at position zero. At each old position the center is checked against
the previous answer of the same leaf and the previous command.
Indeed, removing the last zero of \eqref{eq:marker} gives the query
for that position in row $n-1$. A reset ignores earlier answers and
initializes the automaton.

\begin{lemma}\label{lem:array}
Suppose all pairs of query streams are possible, and fixing other
inputs and the past leaves each leaf's answer dependent only on its
own stream. Then the tests on a finite or infinite interval after
reset imply a valid array through every row of that interval.
Conversely an array for a prescribed word supplies the answers.
For a computable word with computable rows the answers can be
generated by total algorithms.
\end{lemma}

\begin{proof}
Fix the past at the reset and all other inputs. For each $n,i$ we
take the answer of $L$ to \eqref{eq:marker}. When $L'$ receives
the same query, its answer must agree. If we change only the query
at $L'$ to ask about the next position, the answer at $L$ stays
fixed. Thus consecutive triples agree on their overlap and describe
a single row. Along a single history the center tests now give the
vertical updates, starting with the initialization of each new cell.
The origin test applies in every row. To verify a row we have used
only histories up to that row.

Conversely, each leaf knows the time and its own marker history.
For a prescribed word it can therefore report the corresponding
triple, while $H$ updates its automaton on the two bits. If the
word and rows are computable, each tick requires only a finite
row computation. We can use fixed defaults for invalid queries.
\end{proof}

\subsection{Commands and the timing of their costs}\label{sec:rotation}
While the array verifies a new calculation, it must continue to
demand the rate already approved, however long the calculation takes.
For a rational vector $p\in[0,1]^d$ we use the periodic binary vector
word
\begin{equation}\label{eq:ceilword}
             W_p(k)=\ceil{(k+1)p}-\ceil{kp},\qquad k\ge0.
\end{equation}
Every prefix of length $l$ has sum $\ceil{lp}$. On any interval of
length $l$, each coordinate differs from $lp$ by less than one.
The same interval bound holds with floors in place of ceilings, and
that version has prefix sum at most $lp$. For example the first
three letters in a coordinate of value $1/3$ are $1,0,0$ for ceilings
and $0,0,1$ for floors. We will use the two prefix inequalities in
opposite directions.

\begin{construction}\label{con:program}
A finite program has a one-sided work tape, a single head, and a
finite control. Its choices are made at the origin. The program
can compute a finite word, start repeating it at a designated tick,
and prepare a replacement during repetition. It may also insert a
previously computed finite word, suspending the repetition until the
insertion ends. Each tick has a command field giving the current
output vector, including during calculation. The program determines
the permissible fields. Rejection permits only a reset.

We implement the program by the row rules. Each cell carries a work
symbol, and the cell under the head also carries the control state.
The head starts at the origin in row zero and can move only on a
transition from an odd row to an even row. Its position in row $n$
is thus at most $\floor{n/2}$, so it never needs to move onto a
newly created cell. The old head determines the symbol to write and
the move. For each old cell, its triple and the command therefore determine
its new symbol and whether the head will be there.
We record the row parity in the commands and check it on consecutive
ticks. A finite product alphabet suffices for any finite number of
tracks.

Two more tracks hold words beginning at column zero. A word of length
$l\ge1$ has marked cells $0,\ldots,l-1$ and a final flag at $l-1$.
The head can clear and write the inactive track, including its flags,
while the other track is read. It returns to zero before a command
changes tracks. Such a command is allowed only at the corresponding
instruction at zero. At all other ticks the origin test forbids a
change. The new track is used from the next row. The current output
is required to equal the symbol at zero of the active track. During
rotation each marked cell except the last copies its right neighbor's
symbol, and the last copies the output field of the current command.
Positions and flags stay fixed. Thus the next output is the next
letter of the stored word, with wrap at its end. A length-one track
works by the same rule. Before the first activation a fixed default
output is used.

For a finite insertion the head prepares a separate track with the
final flag attached to its last \emph{symbol}. On insertion ticks the
origin outputs the first symbol of this track. Symbols and flags shift
left with a blank supplied on the right. The final flag at zero
requires a return to ordinary output on the next tick. The head and
periodic track are held during these ticks. All mode fields in the
command are checked at zero by retaining a finite mode there. In
particular the field supplied at a distant last cell is already
constrained by the test at zero. Clearing a track can be done by a
single command checked at zero and applied at all cells of that
track. New cells remain blank.
\end{construction}

Consider any prefix of the execution. Between consecutive replacements,
deleting the insertion ticks leaves a prefix of the periodic word.
Each insertion contributes either its entire word or a prefix of
that word. We can thus apply the prefix inequalities from
\eqref{eq:ceilword} even when a calculation is interrupted. The local
rules specify what to output at each tick without imposing a bound
on the time needed to finish the calculation.

A useful special case occurs when the program completes a finite
calculation, then leaves its head and work tape fixed and rotates
a fixed finite word forever. After a fixed time all nonblank cells
are in a fixed finite interval and their contents are periodic.
A leaf can keep the marker position truncated just beyond this
interval, the validity and endpoint flags, and time modulo the
period. This suffices even for the right boundary of a triple.
The finite initial segment can be tabulated. All the required
answers then have finite-state implementations.

\subsection{Realization by local polynomial plants}\label{sec:plant}
We next implement the finite tests in a state constraint. The inputs
to the queries and the data to be sent must be available independently
even on a trajectory close to the safety boundary.

\begin{lemma}\label{lem:plant}
For any finite program as in Construction~\ref{con:program} and any
maps $m_e$ from commands to required alphabet sizes, there is a
plant on the graph in \crefsec{sec:array} with the following properties.
\begin{enumerate}
\item Safety at radius one gives a fixed command word beginning with
$\#$. Every segment between resets passes the array tests up to its
last nonreset row. At each tick,
\begin{equation}\label{eq:lower}
                 M_e(t)\ge m_e(\kappa_t)
\end{equation}
on the priced edges, and all four query edges require two letters.
Here $\kappa_t$ is indexed by global time.
\item Conversely, any such word with valid arrays can be implemented
at equality in \eqref{eq:lower}, with radius $3/2$ and depth one.
Computable executions give computable protocols. A finite initial
calculation followed by frozen work and a periodic output gives
a finite-state protocol.
\end{enumerate}
The updates forget their initial values within two ticks for fixed
actions and disturbances.
\end{lemma}

\begin{proof}
We first describe the coordinates and the joint target used in both
directions. All disturbances act independently. At the source of each
priced edge we introduce $\ceil{\log_2 P_e}$ fresh coordinates $a$.
At each of $v,v'$ we add one more for its query. Each $a$ has a
delayed coordinate $b$ governed by
\begin{equation}\label{eq:raw}
 a^+=w_a,\qquad b^+=20a+a^2/64+w_b,\qquad
              |a|\le4,\quad |b|\le90 .
\end{equation}
Only the signs of $a+\xi$, with $|\xi|\le1/10$, are read.
Fix either sign at zero. The allowed reports for a delayed value
$b^+$ form the set
\[
 \mathcal S(b^+)=\{+\mid b^+\ge-8\}\cup\{-\mid b^+\le8\}.
\]
For each required size $m$ on a priced edge choose a surjection
$\pi_m$ from its sign strings onto $\{1,\ldots,m\}$. The allowed
class reports are exactly the image under $\pi_m$ of the product
of the sets $\mathcal S(b^+)$ for that edge. At a binary peak
we identify the two classes with the two signs when $m=2$.
For $m=1$ the sole report is always allowed. Each query sign
must be reported at both destinations, with equal copies in
$\mathcal S(b^+)$.

Each vertex records its action label $j$ in two local coordinates,
\begin{equation}\label{eq:labels}
   \ell^+=100j+w_\ell,\qquad
   \widehat\ell^+=\ell+w_{\widehat\ell}.
\end{equation}
Labels have distinct integer numbers at each vertex. The boxes
around the corresponding centers have radii $6$ for $\ell$ and $12$
for $\widehat\ell$. Thus the state after a tick records the new and
the preceding label. The label at $v$ gives the command. The
labels at the sinks give the class reports, those at $L,L'$ give
the bit and triple reports, and the label at $H$ gives the pair
of bits and the automaton state. Trivial labels suffice elsewhere.

The set $Q$ consists of the coordinate boxes subject to the class,
copy and array tests just described. At a reset, query and class
reports are still required but no old record is tested. At $v$
include a dummy label in the boxes for both current and delayed
labels, with no corresponding action. A current dummy imposes
only the box bounds. A previous dummy requires a reset for any
nondummy current command. All tests are finite unions of products
of closed intervals. In particular each finite label condition
selects whole boxes. For each finite action alphabet the formulas
can be written as one rational polynomial by using unit vectors
for the actions and summing the formulas multiplied by the
corresponding input coordinates.

\par\noindent\textup{(1)} The controller at $v$ produces a fixed
word. Its first command must be $\#$ because the initial state
may carry the dummy label. Starting with that label, we can realize
\emph{arbitrary} strings of fresh values $a=\pm1$ at every source,
including at the initial tick. We take zero measurement errors and
zero disturbances in the delayed and label coordinates. Safety keeps
all these trials in $Q$, and each $b^+$ admits just the corresponding
sign.

Now fix the past and all other current coordinates and vary only the
string for one edge $e$. Since the priced graph is simple, every
other edge entering its sink comes from a different source. The
letters on those edges stay fixed. As the string varies, the sink
must distinguish all $m_e(\kappa_t)$ classes, proving \eqref{eq:lower}.
The same argument applies to both copies of each query. Once we fix
the nonquery inputs, each private leaf can depend only on the query
stream at its own source. Thus \lref{lem:array} applies even if the
devices retain information across a reset.

\par\noindent\textup{(2)} We design all devices using the prescribed
word. Each source sends the required class of its readings and uses
the same query bit on both copies. The sinks report the classes and
the three additional terminals answer as in \lref{lem:array}.
No recipient needs to observe the command through the plant.
When a finite calculation precedes a fixed periodic output, we
use the finite memory described after Construction~\ref{con:program}.

At radius $3/2$, $|b^+|\le80+1/4+3/2$. A positive reading implies
$b^+\ge-2-3/2$, and a negative reading implies
$b^+\le2+1/4+3/2$. All required interval tests have slack greater
than one. Current labels are within $3/2$ of their centers and
delayed labels within $6+3/2$, including the first tick from
arbitrary initial boxes. Consequently the whole closed unit cube
about the updated state satisfies the same tests. This proves
\eqref{eq:depth}. The two-step memory claim follows from
\eqref{eq:raw} and \eqref{eq:labels}.
\end{proof}

The joint target compares the record at $H$ with the answers at
the leaves. The leaves receive no feedback from $H$. It is equally important that
$v$ has no incoming edges. We can prescribe a word at design time
precisely because the controller at $v$ cannot adapt its commands
to the queries.

\section{Selecting the attainable points of a closed region}\label{sec:realization}

We use \lref{lem:plant} with binary demands. An output bit $d_e$
means $m_e=2^{d_e}$. The main difficulty is that the program may
be interrupted after any prefix, even before a proposed point has
been verified. For $K\ne\varnothing$ we arrange that the vector
of average costs on each prefix dominates a point of $K$.
For $K=\varnothing$ the program always demands one bit per edge.
At a boundary point of a nonempty $K$, a supporting linear
functional will bound the frequency of resets.

\subsection{Periods that may be started safely}\label{sec:charge}
Fix one set of range data and suppress its radius index. Write
$B'$ for the c.e.\ set of all rational convex combinations of the
generators $B$. For every $y\in K$ and $\epsilon>0$ there is
$b\in B'$ with $b<y+\epsilon\one$. This follows by approximation
in the convex hull and then by rational approximation of the
coefficients.

At reset and until a first period is started, the output is $\one$.
A reset takes one full tick. On a nonreset run the program chooses
one of the alternatives specified below. For each ordinary rate
$p$ it uses the period $W_p$ of \eqref{eq:ceilword}, starting at
its first letter. A finite insertion at rate $q$ uses an initial
part of $W_q$, also starting at its first letter. The program can
take as long as necessary to compute a new word on a spare track.
In the meantime it continues the last approved period.

Fix $q_0\ge1$ so large that $\beta+4\epsilon_1<1$, where
\begin{equation}\label{eq:eps}
             \epsilon_t=2^{-q_0-t},\qquad \delta_t=\epsilon_t/2
             \quad(t\ge1).
\end{equation}
Three of the alternatives proceed in stages. We call the installation
of an ordinary period a \emph{commit}. A single binary field marks
each commit and is zero at all other times. We say that an execution
makes infinite progress if it has infinitely many commits.

The program counts stages on its work tape. Between the commit at
stage $t$ and the next commit it must produce at least $t$ ordinary
outputs. If the stage includes insertions, it must produce at least
$t$ ordinary outputs before the first insertion, between successive
insertions and after the last one before the next commit. The program
can enforce these delays by counting to $t$ on the tape. It chooses
the alternative and any integer index $j$ before the first commit.
To choose a natural number, it appends one stroke at a time and then
stops, taking at least as many ticks as the value chosen. All
searches below run on the machines themselves, without an oracle.

For \eqref{eq:C} and \eqref{eq:D}, write eligibility as
$\forall l\ \exists m\ P(j,l,m)$ with $P$ decidable. At stage $t$
the program first finds witnesses for all $l\le t$. Given a computable
nondecreasing sequence $d_s$ of candidate vectors for that stage,
it then searches for
\begin{equation}\label{eq:license}
       s\ge t,\quad b\in B',\quad b<d_s+\epsilon_t\one .
\end{equation}
The program dovetails the searches over all pairs. Only when it has
found such a pair does it commit to $p_t=d_s+2\epsilon_t\one$.
Since $p_t-\delta_t\one$ dominates $b$ and $K$ is an upper set,
\begin{equation}\label{eq:buffer}
                       p_t-\delta_t\one\in K .
\end{equation}
If $d_s$ converges to $y\in K$, the approximation property of $B'$
ensures that the search terminates. The program repeats all checks
at the next stage. If a search never finishes, the old period
continues.

\subsection{Four ways of specifying the output}\label{sec:modes}
We start with finite periods and then consider the three ways
to keep changing the period. The distinction matters at a budget
$R\in I\cap\partial K$. For a nonnegative supporting vector
$\lambda$ with $\lambda\cdot\one=1$ and
$\lambda\cdot(p-R)\ge0$ on $K$, call $\lambda\cdot(p-R)$ the
excess of $p$ at this support. By \eqref{eq:buffer} the ordinary
rate at any fixed stage has excess at least $\delta_t$.
Only a final period can have zero excess without further commits.

\parthead{Finite periods}
The program can choose a rational $p\in[0,1)^d$ strictly above
some enumerated $b\in B'$ and repeat $W_p$ forever. These choices
approximate the closed region. It can also choose a listed generator
$s$ from item~(4) of \dref{def:admissible} and repeat $W_s$.
It obtains a finite certificate by specifying an enumeration step
and an entry and running the enumeration through that step.
The finite calculation, including the preparation of the word,
precedes all uses of the period. The work tape is then frozen.

For \eqref{eq:S} we use the same rule, together with a test that
an indicated machine $M$ never halts. In this case the list is
internal to $K$. The test, constructed in \crefsec{sec:storage},
has two properties. A nonhalting entry can run forever with
finite-state devices. A halting entry requires a reset in finite
time. Until that time the assigned $s$ is already in $K$. The
construction for item~(4) needs no such test.

\parthead{A computable window bound}
For an index $j$ in \eqref{eq:D} we take
$d_s=\max_{1\le l\le s}a_{jl}$ in \eqref{eq:license}. If $j\in G_D$
and $u_j\in I$, then $u_j\in K$ by \eqref{eq:chain}. Since the
candidate vectors converge to $u_j$, each stage finishes.
Conversely, on any run with infinitely many commits, $j\in G_D$ and
\begin{equation}\label{eq:Dlimit}
       p_t\longrightarrow u_j,\qquad p_t\le u_j+2\epsilon_t\one .
\end{equation}
There are no insertions in this alternative.

We can compute a bound as in \eqref{eq:mod} at $u_j$ itself. Given
$k$, we choose $t$ with $2\epsilon_t+1/t\le2^{-k-1}$ and simulate
the program until the first output of stage $t$, at global time
$T$. A window of length $n$ in the tail meets at most $n/t+2$
pieces, counting each installation once. Each piece contributes at
most one unit of rounding error per coordinate. Allowing also for
the first $T$ ticks, we obtain from \eqref{eq:ceilword} and
\eqref{eq:Dlimit} the following bound on any length-$n$ average,
\[
                 u_j+\left(2\epsilon_t+\frac1t+
                           \frac{T+2}{n}\right)\one .
\]
One may take $N(k)=2^{k+1}(T+2)$. The computation has no need of an
upper approximation to $u_j$.

\parthead{A computable protocol without a required bound}
For \eqref{eq:C} put
\begin{equation}\label{eq:d}
 d(i,s)=\min_{1\le r\le i}\max_{1\le l\le s} b_{jrl},
 \qquad y_i=\lim_s d(i,s)=\min_{1\le r\le i}\sup_{l\ge1} b_{jrl}.
\end{equation}
Thus $y_i\downarrow v_j$ coordinatewise. At stage $t$ use
$d_s=d(t,s)$ in \eqref{eq:license}. If $j\in G_C$ and $v_j\in I$,
then $y_t\ge v_j\in K$, so each stage finishes. On any run with infinitely many
commits,
\[
                         p_t\le y_t+2\epsilon_t\one .
\]
At a commit the approximation in \eqref{eq:d} may still be too small.
To obtain a matching lower bound, the program makes one insertion
for each $1\le i\le t$ at stage $t$. This insertion lasts exactly
$i$ ticks at rate
\begin{equation}\label{eq:pulse}
                         \max\{p_t,d(i,t)\}.
\end{equation}
There is a second family of insertions. Fix an enumeration of programs
on their own indices $i=1,2,\ldots$, counting time from one.
If program $i$ first halts after $s$ steps, insert $s$ ticks at rate
\begin{equation}\label{eq:haltpulse}
                            p_t+\epsilon_i\one
                   \quad\text{at stage } t=\max(i,s).
\end{equation}
Only simulations of $t$ programs for $t$ steps are needed at stage $t$.
Both families respect \eqref{eq:buffer}, and all coordinates are below
one by \eqref{eq:eps}.

The two kinds of insertions serve different purposes. Formula
\eqref{eq:pulse} determines the exact rate, while \eqref{eq:haltpulse}
will rule out a computable window bound on the boundary.

\begin{lemma}\label{lem:Cmean}
On a run of the \eqref{eq:C} program with infinitely many
commits, $j\in G_C$ and the long-window rates of the required
bits form the vector $v_j$. If $j\in G_C$
and $v_j\in I$, a single computable run attains it.
\end{lemma}

\begin{proof}
\emph{Lower bound.} Infinitely many commits imply that the
eligibility tests pass at every level. For each fixed $i$ we can
choose $t\ge i$ so large that $d(i,t)\ge y_i-i^{-1}\one$.
By the prefix inequality in \eqref{eq:ceilword}, the length-$i$
insertion \eqref{eq:pulse} then has average at least
$v_j-i^{-1}\one$. Letting $i\to\infty$ gives the lower bound.

\emph{Upper bound.} Fix $\zeta>0$ and choose $i_0$ so large that
$y_i\le v_j+\zeta\one$ and $2\epsilon_i\le\zeta$ for $i\ge i_0$.
Each index $i<i_0$ contributes at most one insertion of the form
\eqref{eq:haltpulse}. We can therefore start at any sufficiently
late stage $T\ge i_0$ beyond all these insertions. In this tail the
ordinary and inserted rates are at most $v_j+3\zeta\one$, except
possibly for insertions \eqref{eq:pulse} with $i<i_0$. Each exception
lasts less than $i_0$ ticks.

In an interval of length $n$ in the tail, each intervening complete
ordinary piece lasts at least $T$ ticks. The interval thus meets
at most $n/T+2$ ordinary pieces and at most $n/T+3$ insertions.
Allowing one unit of rounding error for each nonexceptional piece
and the full cost of each exception, we bound the average by
\[
              v_j+\left(3\zeta+
               (i_0+2)\frac{n/T+3}{n}\right)\one .
\]
For fixed $T$ the initial segment we omitted has fixed length.
We first let $n$ tend to infinity, then $T$ tend to infinity and
finally $\zeta$ decrease to zero. This proves the upper bound.
If the index is eligible and $v_j\in I$, all searches terminate
and the run is computable once we have chosen $j$.
\end{proof}

\parthead{Arbitrary protocols}
We need a witness that survives the analytic test but cannot arise by
taking limits of runs of a computable protocol at a boundary point.
Write $\halt$ for the halting problem. A sequence $f$ is bounded
by $g$ if $f(i)\le g(i)$ for every $i$.

\begin{lemma}\label{lem:jump}
There exists a decidable tree $T_*$ on natural numbers with an infinite
path but no infinite path bounded by a function computable in $\halt$.
\end{lemma}

\begin{proof}
We start both lists of programs, the coordinates and the computation
steps at one. Coordinate $i$ encodes a pair $(a_i,b_i)$ by an
integer at least as large as either entry. We use $a_i$ for the
first halting time of ordinary program $i$ on input $i$, with zero
for nonhalting. On a prefix of length $l$ we check positive times
exactly and zero entries through step $l$.

We can now answer queries to $\halt$ of index at most $l$ using the
signs of the $a_i$. We simulate each of the first $l$ oracle programs
on its own index for $l$ steps, suspending a simulation if it asks a
query outside this range. If program $i$ halts during the simulation,
its halting time must be at most $b_i$. We impose these checks on
every shorter prefix as well.

The true records give a path if for the second entries we use the
actual relative halting times, or zero in the nonhalting case.
Conversely, on any infinite path the answers to all ordinary halting
queries are correct. Every relative halt uses only finitely many
queries and is eventually seen. A bound on the path computable in
$\halt$ would therefore let us decide the halting problem relative
to $\halt$ using that same oracle. This contradicts diagonalization
by the program that loops if the decision predicts its own halt and
halts otherwise.
\end{proof}

The analytic alternative chooses digits and witness entries for
$U^\A$ as in \crefsec{sec:descriptions}, together with a path through
$T_*$. At stage $t$ it extends the analytic prefix to length $t+q_0$
and the auxiliary prefix to length $t$. It checks both prefixes.
It writes the auxiliary coordinate in unary, with a separate command
field for its append decisions. Let $r_t$ denote the vector of binary
partial sums. Require $r_t\le h\one$ and search for
\[
                b\in B',\qquad b<r_t+\tfrac32\epsilon_t\one .
\]
Only then commit $p_t=r_t+2\epsilon_t\one$. This satisfies
\eqref{eq:buffer}. For a true witness of $x\in U^\A$ one has
$r_t\le x\le r_t+\epsilon_t\one$, so all searches finish. Conversely,
infinitely many commits give $p_t\to x\in U^\A$. The average required
cost converges uniformly over long windows to $x$. Indeed, after
stage $T$ the error from cutting periods is at most $n/T+2$ on
$n$ ticks, and the ordinary rates converge. There are no insertions.

\subsection{What can survive repeated resets?}\label{sec:reset}
The preceding constructions give the proposed points from single
runs. We must still control limits of different trials. At global tick $k$ let
$\kappa_k$ be the command. On the priced edges the actual costs
$c(k)$ and the minimum demands $d(k)$ satisfy
\[
  c_e(k)=\log_2 M_e(k)\ \ge\ d_e(k)=\log_2 m_e(\kappa_k).
\]
For the proof we assign a third vector $p(k)$, equal to $\one$ on a
reset or during initial preparation and to the ordinary or inserted
rate otherwise. The essential prefix inequality is
\begin{equation}\label{eq:prefix}
       \sum_{k<n} c(k)\ \ge\ \sum_{k<n}d(k)\
                   \ge\ \sum_{k<n}p(k)\qquad(n\ge1).
\end{equation}
The first inequality is \eqref{eq:lower}. For the second, we separate
the insertion ticks from the ordinary ticks. Even if a reset
interrupts a word, the ordinary ticks for each installation form a
prefix of its repetition. Each insertion is itself a prefix of
another repetition. Summing the prefix inequalities in
\eqref{eq:ceilword} gives the result. After a reset each new word
starts at its first letter, so $\sum d(k)\ge\sum p(k)$ also holds on
every prefix beginning immediately after a reset.

Suppose $K$ is nonempty. All $p(k)$ belong to $K$, since $\one\in K$
and we checked every other assigned vector before use. By convexity
their average belongs to $K$. By upward closure the same holds for
the actual average on every prefix, including the mean of any safe
finite table starting from $Q$. Hence every achieved $R\in I$ belongs
to $K$ by closedness and the window bounds. If $K$ is empty, the
program always demands $\one$, giving the empty envelope in
\eqref{eq:envelope}.

Let $R\in I\cap\partial K$ be achieved. By separation for closed
convex sets and upward closure, there is a supporting vector
$\lambda$ with
\begin{equation}\label{eq:normal}
   \lambda\ge0,\qquad \lambda\cdot\one=1,\qquad
   \lambda\cdot(p-R)\ge0\quad(p\in K).
\end{equation}
For example one can take a limit of unit inward normals obtained by
projecting exterior points tending to $R$ onto $K$, then normalize
by the coordinate sum. The rays $R+\R_+^d$ give nonnegativity.
Each reset contributes at least $1-h$ to this excess. Thus
\begin{equation}\label{eq:resets}
 (1-h)\#\{k<n:\kappa_k=\#\}
              \le \lambda\cdot\sum_{k<n}(c(k)-R)=o(n).
\end{equation}
For the last equality, the left inequality gives nonnegativity
and the componentwise window bounds give upper limit zero after
division by $n$.

\emph{Extraction after a reset.} If there is a last reset we use
the run following it. Otherwise, since the resets have density zero,
we can find arbitrarily long runs beginning just after a reset.
Over the finite command alphabet we take a diagonal subsequence
from the beginnings of these runs. Every finite prefix of the limit
occurs immediately after a reset. By \lref{lem:plant} and the
initialized row rules, we obtain a legal infinite run with no further
reset. Each finite interval of its \emph{required} costs occurs in
an original run and is bounded there by the calendar costs on an
interval of the same length. Thus every bound \eqref{eq:mod} passes
to this run, whether or not the bound is computable.

\emph{Possible runs.} Initial preparation cannot last forever, since
it costs one on each edge. Suppose a staged alternative stops making
progress after $t$ commits. That stage has only finitely many
insertions, each finite. The remaining ordinary tail would have
excess at least $\delta_t$ by \eqref{eq:buffer} and \eqref{eq:normal},
contrary to the inherited bounds.

There are two possibilities left. For a final period the mean is at
most $R$. If it strictly exceeded a generator from $B'$, then $R$
would be interior to $K$. A listed generator gives membership in
$U^{\Sfin}$ provided the nonhalting test, when used, passes.
For infinitely many commits we obtain
\[
\begin{array}{lll}
 \eqref{eq:D}: &j\in G_D,\quad u_j\le R &\Longrightarrow R\in U^\D,\\
 \eqref{eq:C}: &j\in G_C,\quad v_j\le R &\Longrightarrow R\in U^\C,\\
 \text{analytic test}: &x\in U^\A,\quad x\le R &\Longrightarrow R\in U^\A .
\end{array}
\]
Indeed all eligibility or prefix tests pass. In the first case
the rates converge to $u_j$ by \eqref{eq:Dlimit} and the interval
rounding estimate in \eqref{eq:ceilword}. The other two cases
use \lref{lem:Cmean} and the analytic construction following
\lref{lem:jump}.

\subsection{Separating the strategy classes}\label{sec:separation}
Extraction of a limiting word may discard computability. The next
three arguments use properties of the \emph{original} protocol to
exclude the undesired alternatives. None requires computing a
supporting vector.

\parthead{A computable protocol}
Suppose we obtained the analytic alternative from a computable
protocol. We can compute the original command sequence because $v$
has no incoming edge. For fixed $i$ we enumerate the lengths observed
in all unary choices of the $i$th coordinate of $T_*$, including
partial choices. We can identify the stage and the choice by
simulating the tape calculation from each reset. During a choice
the ordinary rate stays fixed. Its excess is at least $\delta_i$
by \eqref{eq:buffer}, and before the first commit the excess is
at least $1-h>\delta_i$. Thus on any $n$ ticks forming an interval
within the choice the total supporting excess of the required cost
is at least
\[
                               n\delta_i-1
\]
by the interval bound in \eqref{eq:ceilword}. The original window
constraint thus bounds these lengths for fixed $i$, uniformly over
all resets. Their running maximum, initialized at zero, stabilizes.
Its limit is computable in $\halt$, since the oracle can decide
whether a larger value will ever appear. Each completed choice in the
limiting word appears in the original sequence. This would give a
path excluded by \lref{lem:jump}.

\parthead{A computable window bound}
Suppose a protocol of type $\D$ yielded the alternative of
\eqref{eq:C}. If program $i$ halts at step $s$, the entire insertion
\eqref{eq:haltpulse} occurs in the limiting word. By the prefix
inequality its mean supporting excess is at least $\epsilon_i$.
At precision $q_0+i+1$ the tolerance in \eqref{eq:mod} is only
$\epsilon_i/2$. Since the limiting word inherits this bound, we have
\[
                         s<N(q_0+i+1).
\]
With a computable $N$ we could therefore decide halting. This is
why the insertions \eqref{eq:haltpulse} exclude the branch
\eqref{eq:C} for type $\D$.

\parthead{A finite-state protocol}
The original command word is ultimately periodic. By
\eqref{eq:resets} it has a last reset. The resulting run cannot
have infinitely many marked commits with gaps tending to infinity.
Thus it must use a final period.

Together with the inclusions in \eqref{eq:chain}, these exclusions
give the required upper set for each type on $I\cap\partial K$.

\section{What can persist at the prescribed radius?}\label{sec:storage}

For a c.e.\ list the finite-state devices of the preceding section
can begin repeating a period once they have found it on the list.
In \eqref{eq:S} they may have to repeat it while the plant checks a
computation of unbounded duration. We use the fact that equality is
allowed in the depth condition. At radius one we can then test the
sign of a quantity whose magnitude may decrease geometrically,
without giving any information back to the controller.

\subsection{A finite product that checks a computation}\label{sec:machine}
We recall the correspondence method behind the undecidability of
strict cutpoint problems for probabilistic automata. Even fixed
transition matrices are possible in that theory
\cite[Theorem~1(b),(d)]{Rote}. We give the version needed here,
with a fixed initialization, a loadable input word, a strict sign
on every finite word, and nonnegative contracting update matrices.
The order of these operations will let the disturbance choose the
certificate.

\begin{lemma}\label{lem:score}
There are a fixed finite alphabet, a computable sequence of prefix
words $p_j$, a rational column $v_0$, nonnegative rational matrices
$A_b$ and a nonnegative rational row $h$ with the following properties.
For $w=b_1\cdots b_m$ write $A_w=A_{b_m}\cdots A_{b_1}$, with
$A_\varnothing$ the identity. Then
\begin{equation}\label{eq:score}
      h A_{p_j w}v_0>0\text{ for some finite }w
            \quad\Longleftrightarrow\quad
           \text{machine }j\text{ halts}.
\end{equation}
The score is never zero. There is also a nonnegative row giving
the opposite score. The maximum absolute row sums of the matrices
can be made smaller than any given positive rational, with
$\|v_0\|_\infty\le1$ and both row functionals of norm at most one
on the unit cube.
\end{lemma}

\begin{proof}
We first encode computation histories by pairs of strings, then
test equality of the strings by an integer score and finally
realize the score by nonnegative matrices.

\parthead{Step 1. Encoding a history}
Fix a universal deterministic machine with a one-sided tape and
unary input $j$. A configuration is a finite word in which the
state marks the scanned symbol. We start with the input and a fixed
padding and extend the represented tape by one blank at each step.
Read side by side, with the shorter word padded on the right, a
configuration $C$ and its successor $D$ satisfy a regular relation.
Indeed, a finite automaton can check the length difference and the
presence of exactly one head on each side. To check each new symbol
against the three old symbols centered there, it need only delay the
check by one column, using the left boundary and blanks on the right.

We use a regular language $L$ of candidate histories with two output
strings $T,U$. Each input letter contributes a fixed, possibly empty,
string to each output. Tags and delimiters distinguish three parts.
\begin{itemize}
\item A prefix $p_j$ prints the initial configuration $C_0(j)$ and
a separator on $T$ only. These prefixes form a regular language
and have an end marker.
\item Each of zero or more successive blocks is a valid side-by-side
pair $(C,D)$. It prints $D$ and a separator on $T$, and $C$ and
a separator on $U$.
\item A final block prints a halting configuration and a separator
on $U$ only.
\end{itemize}
The regular check is local to the blocks. Equality $T=U$ on a
word in $L$ identifies the input of each transition with the
previous output and the final configuration with the last one
produced. It therefore certifies precisely a halting computation,
including the case of zero transitions.

\parthead{Step 2. An integer score}
We encode each word as a base-$b_0$ integer using distinct nonzero
digits less than $b_0$. With zero for the empty word, the encoding
$\nu$ is injective. The integer
\begin{equation}\label{eq:integer}
        2\mathbf 1_L-1-2\big(\nu(T)-\nu(U)\big)^2
\end{equation}
is positive exactly on valid certificates and is otherwise negative.
Appending a fixed output string $s$ acts by
$x\mapsto b_0^{|s|}x+\nu(s)$. Hence the six monomials of degree
at most two in the two encoded integers update linearly over the
integers. If we adjoin the unit vector representing the current
state of an automaton for $L$, then \eqref{eq:integer} is a linear
form on the resulting vector.

\parthead{Step 3. Nonnegative matrices}
For each integer update $M=M^+-M^-$ we use the identity
\[
      \begin{pmatrix}M^+&M^-\\M^-&M^+\end{pmatrix}
              \binom{x}{-x}=\binom{Mx}{-Mx}.
\]
A signed final row $c$ is represented by $(c^+,c^-)$, and its
negative by the row with the two parts interchanged. We now scale
the initial vector, the matrices and the two rows by suitable positive
rational factors, using the same factor for both rows. This preserves
every sign and gives the stated bounds.
\end{proof}

\subsection{Universal choice by bounded disturbances}\label{sec:universal}
A finite program at the origin of the array can write $p_j$ as
successive command fields before beginning a final period. It
uses finite tape calculations to produce the letters, with a
separate waiting field for intervening ticks. Thereafter the same
test field is repeated on every tick. We implement the test at
the input-free source $v$.

\begin{lemma}\label{lem:machine}
At radius one the program can impose \eqref{eq:S} with no new
edge, reading, or feedback to $v$. After the loading word $p_j$,
an infinite test without reset is safe exactly when machine $j$
never halts. An inactive test allows radius $3/2$. The additional
maps are polynomial and strictly contractive in a common weighted
maximum norm on the enclosing boxes for fixed actions and equal
disturbances.
\end{lemma}

\begin{proof}
We describe how the disturbances select a suffix, verify the sign
test and then prove contraction.

\emph{Choice of suffix.} We introduce fresh coordinates $a_i^+=w_i$,
$|a_i|\le4$, $1\le i\le k$, taking $2^k$ at least as large as the
alphabet. Fix a surjection $\pi$ from $\{-1,1\}^k$ onto the alphabet.
On a test tick we use the matrix
\begin{equation}\label{eq:mix}
  A(a)=\sum_{\sigma\in\{-1,1\}^k}
       \left(\prod_{i=1}^k\frac{1+\sigma_i a_i}{2}\right)A_{\pi(\sigma)} .
\end{equation}
On $[-1,1]^k$ it is a convex combination, and every matrix can
be chosen at a vertex. On $[-4,4]^k$ the sum of absolute weights
is at most $4^k$. Choose the scaling in \lref{lem:score} so that
the induced maximum norm of \eqref{eq:mix} is at most $1/4$
even on this larger box.

\emph{Timing.} We store the product in a vector $y\in[-8,8]^m$
and the score in $z\in[-16,1]$. The initialization command writes
$y^+=v_0+w_y-\one$. We take $A=A_b$ when loading a letter $b$,
$A=\frac14 I$ when waiting and $A=A(a)$ when testing. The updates
on these ticks are
\begin{equation}\label{eq:discount}
 y^+=Ay+w_y-\one,\qquad
 z^+=
 \begin{cases}
      h y+w_z-1,&\text{during testing},\\
      -4+w_z,&\text{otherwise}.
 \end{cases}
\end{equation}
The first test tick checks the value after loading. Initialization
also uses $z^+=-4+w_z$. On reset or when unused, write zero plus
noise for $y$ and $-4+w_z$ for $z$. The command rules require
initialization before loading. At radius one the first block
of \eqref{eq:discount} has norm at most four from the entire box.
The lower bound on $z$ has ample slack since $\|h\|_1\le1$.
At a test tick the depth requirement on its upper endpoint is
$z^+\le0$.

\emph{Sign of the score.} With $w_y=\one$ throughout, the value of
$y$ after loading is a positive multiple of $A_{p_j}v_0$. At radius
one the weights in \eqref{eq:mix} are nonnegative and sum to one.
After $l$ test updates we therefore have the same positive multiple
of a convex combination of the products for suffixes of length $l$.
The next test scores this value of $y$. For fixed choices of $a$,
no other sequence of $w_y$ can increase any coordinate, since the
matrices are nonnegative.

If $j$ never halts, the first row functional in \lref{lem:score}
thus gives $z^+\le0$ for all disturbance sequences. If $j$ halts,
we choose a witnessing word in \eqref{eq:score} and realize its
letters at vertices in \eqref{eq:mix}, taking $w_y=\one,w_z=1$.
These choices are independent of all other trials, including the
fresh queries. We obtain $z^+>0$ in finite time, violating the depth
requirement. When the test is inactive the updates satisfy depth
one at radius $3/2$.

\emph{Contraction.} For fixed commands and equal disturbances, the
differences in the updated blocks $a,y,z$ are bounded respectively by
\[
       0,\qquad \tfrac14\|\Delta y\|_\infty+
                    C\|\Delta a\|_\infty,\qquad
                    \|\Delta y\|_\infty ,
\]
where $C$ is finite by polynomiality on the boxes. Give $a$ weight
$4(C+1)$, $y$ weight one and $z$ weight $1/2$ in a weighted
maximum norm. Each bound contracts by a factor at most $1/2$.
The two-level shifts of \eqref{eq:raw} and \eqref{eq:labels}
admit the same estimate by giving the first coordinates
sufficiently large weights. The weights are used only to describe
contraction. The safety and disturbance cubes retain the original
maximum norm.
\end{proof}

A violation may be arbitrarily small. For a nonhalting machine
the strict negative scores approach zero along long tests, so
a uniform enlargement of the disturbance cube cannot be inferred
from their signs. This explains how a finite-state protocol can
encounter an unbounded verification problem even under contraction.

\subsection{Two specifications on the same plant}\label{sec:joint}
We now assemble the construction and distinguish the uses of extra
disturbance room. The test in \lref{lem:machine} is needed only for the
more general list in \eqref{eq:S}.

\begin{proof}[Proof of sufficiency in \tref{thm:range}]
\textup{(1)} We use the program of \crefsec{sec:realization} with
the c.e.\ alternative for finite periods. By \lref{lem:plant} we can
implement all the prescribed periods at radius $3/2$. Each listed
period and each strictly enlarged rational generator admits a
finite-state implementation.

For \eqref{eq:C} the computable run of \lref{lem:Cmean} has rate
$v_j$. For \eqref{eq:D} the construction following \eqref{eq:Dlimit}
gives the computable bound $N(k)=2^{k+1}(T+2)$ at $u_j$, where $T$
is the simulated start time of the chosen period. Both algorithms
simulate only finitely many rows on any formal history, even an
unreachable one. For $\A$ the digit and path choices following
\lref{lem:jump} give rate $x$ for every $x\in U^\A$. In each case
we take equality in \eqref{eq:lower}, so the calendar rates agree
with the demand rates.

To identify the envelope, suppose first that $K\ne\varnothing$.
At radius one every successful table mean belongs to $K$ by
\eqref{eq:prefix}, so the set in \eqref{eq:envelope} is contained
in $K$. Conversely, strict rational periods approximate each
generator in $B$ from above even at radius $3/2$. Thus
\eqref{eq:envelope} gives $K$ under both specifications. For the empty case the argument
after \eqref{eq:prefix} applies. At interior points in $I$ all
four types are already present by \eqref{eq:chain}.
Sections~\ref{sec:reset} and \ref{sec:separation} exclude extra
boundary points even at radius one. The memory property follows
from \lref{lem:plant}.

\par\noindent\textup{(2)} At radius one we use the internal list in
\eqref{eq:S} together with \lref{lem:machine}. Even a halting entry
has assigned rate in $K_0$, so a finite trial using it still satisfies
\eqref{eq:prefix}. But an extracted infinite run cannot have loaded
that entry. Some finite prefix would already reach the step at which
the disturbances in \lref{lem:machine} require a reset. The other
alternatives disable the test, so the rest of the argument in
\textup{(1)} applies at radius one. If $K_0$ is rational polyhedral,
we can filter the list by rational inequalities before preparing
any period.

\par\noindent\textup{(3)} Let the program choose one of the two
sets of rules immediately after each reset. All nonreset commands
carry that choice, checked for consistency between resets.
At $v$ add a radius selector $s_{\rm rad}\in[-1,9]$ independent
of the action records $\ell,\widehat\ell$ in \eqref{eq:labels}
and the score $z$ in \eqref{eq:discount}. Its update is
\[
 s_{\rm rad}^+=
 \begin{cases}
  1+w_{\rm rad},&\text{on a nonreset command of the radius-one program},\\
  4+w_{\rm rad},&\text{on a reset or a command of the reserve program}.
 \end{cases}
\]
Depth one requires $0\le s_{\rm rad}^+\le8$. Both branches satisfy
this at radius one. At radius $r>1$ the first branch fails for
$w_{\rm rad}=-r$. Only the second branch is then available.
It allows radius $3/2$, and the reserve program keeps the
product test of \lref{lem:machine} inactive.

At radius one, if $K_0$ is nonempty, both programs satisfy
\eqref{eq:prefix} with assigned rates in $K_0$ by \eqref{eq:vertical}.
The same support \eqref{eq:normal} for $K_0$ applies to both
programs, even after we subtract $\delta_t\one$ in
\eqref{eq:buffer}. Since the choice cannot change between resets,
an extracted infinite run stays in one program. In the reserve
program the resulting membership implies the required radius-one
membership by \eqref{eq:vertical}. This proves the joint assertion.

Finally, if finite-state regions are unspecified, choose as their
generators all rational points of $I$ strictly above a rational
convex combination from the respective list $B$. These are c.e.\
and generate exactly $I\cap\intt K$ in each case. The two choices
are nested, so \textup{(1)} and the joint construction apply.
\end{proof}

The distinction in \eqref{eq:S} matters if rational membership in
$K_0$ is difficult. A proposed period outside $K_0$ could run for
a long time before rejection, and a finite trial ending there could
then be repeated. Our general sufficient condition excludes precisely
this use of an unverified base.

\section{How slowly can a boundary rate be approached?}\label{sec:slow}

A finite-state calendar with rational period mean has a window bound
of order $2^k$ at precision $2^{-k}$. We now construct a computable
closed region that precludes such bounds at some of its rational
points on \emph{every} realization. This explains why the mere
description \eqref{eq:S} is insufficient in \tref{thm:range}.
The obstruction applies even to protocols with unrestricted memory.
Comparing rates of convergence over all realizations has a precedent
in symbolic dynamics. Sablik and Schraudner \cite[p.~110:2]{SS}
study the strip width needed to recover words of prescribed length
in a projective subaction. Here we control the minimum time
needed for a mean cost to approach a boundary point.

\subsection{Using an approximation algorithm before a period}\label{sec:fast}
An entry in \eqref{eq:S} may propose a period with mean outside
the closed region. How much can that period cost us before we
reject it? A sufficiently fast algorithm for approximating distance
gives a second sufficient condition at the prescribed radius in
\tref{thm:range}.

For a nonempty $K$ as in \dref{def:admissible} and $s\in I$, put
\[
    d(s)=\dist_\infty(s,K)=\min\{v\ge0:s+v\one\in K\}.
\]
The equality follows from upward closure, and $d(s)\le\beta$
by the existence of a generator. Use binary numerators and
positive binary denominators for rational arguments.

\begin{proposition}\label{prop:fast}
In \tref{thm:range}\textup{(2), (3)}, suppose $K_0$ is nonempty
and its distance $d(s)$ at rational $s\in I$ can be approximated
with error at most $2^{-m}$ in time polynomial in $m$ and the
encoding length of $s$. Then \eqref{eq:S} suffices in place
of an internal list.
\end{proposition}

\begin{proof}
We first bound how many ticks of an incorrect period can be used,
and then charge the possible deficit to earlier transmissions.

\parthead{Step 1. Bounding the duration}
For each listed pair $(s,M)$ we run a modified machine. In parallel
with $M$ it computes approximations to $d(s)$ at successive
precisions $m=1,2,\ldots$. It halts if $M$ halts or if the
approximation at step $m$ exceeds $2^{-m}$. Thus it runs forever
exactly when $M$ runs forever and $d(s)=0$. By \eqref{eq:chain}
this additional check removes no point of the desired region.

We use this machine in \lref{lem:machine}. If $d=d(s)>0$, it halts
no later than the check at $m=\ceil{\log_2(4/d)}$. We have an
effective upper bound
\begin{equation}\label{eq:reject}
                   C(s,M)(m+1)^a
\end{equation}
on the number of product tests up to and including a test
witnessing a violation.
To see this, fix a polynomial bound for the distance algorithm
as part of the construction. The machine can be chosen to
interleave one step of $M$ with one step of the approximation
calculation on a separate tape. The universal machine in
\lref{lem:score} may have a fixed routine for these inputs.
Reading the unary code and decoding the fixed arguments takes
computably bounded time depending on $(s,M)$. Through precision
$m$ the sum of the calculation times is polynomial in $m$ with
computable coefficients for these arguments. A single tape can
simulate a step by scanning all used squares, which adds at most
a quadratic overhead in the initial length plus elapsed time.
Finally, if the machine halts in $t$ steps from a configuration
of length $l$, the sum of the padded lengths gives a tagged
certificate of length $O((l+t+1)^2)$ in \lref{lem:score}. We can
bound the constants by counting symbols per column and scans per
instruction in the fixed machines. We enlarge $C(s,M)$ to include
the test of the final row and one extra tick.

Here one logical output takes one tick. We test at the start of
the proposed period and once per output thereafter.
Sections~\ref{sec:merge} and \ref{sec:allpriced} will change the
number of physical ticks per output. Since $d\le 8\,2^{-m}$,
we can compute an integer $B(s,M)$ bounding $d$ times the number
of ticks of this period in any successful finite trial. Indeed,
by \eqref{eq:reject} it suffices to bound
$8C(s,M)\sup_m (m+1)^a2^{-m}$ from above by an integer. The ratio
of consecutive terms is less than one once $m+1>2a+1$. If $d=0$,
the product is zero regardless of the duration.

\parthead{Step 2. Covering the deficit}
Before using the proposed period, the program waits for the
enumeration of a generator $b$ of $K_0$. It then spends at least
$D$ additional nonreset ticks at full cost, where
\[
                          D(1-\beta)\ge B(s,M).
\]
The program can compute and count this delay.

For the proof of \eqref{eq:prefix} we assign $b$ to these $D$ ticks
and $s+d(s)\one$ to each tick of the period. Both vectors belong to
$K_0$. In each coordinate the preparation leaves a surplus of at
least $D(1-\beta)$. On every prefix of the period, rounding ensures
an average payment of at least $s$, so the deficit per coordinate
is at most the prefix length times $d(s)$. By Step~1 that product
is at most $B(s,M)$. If the computation is interrupted before the
period starts there is no deficit to cover.

The reset itself still pays the full unit in \eqref{eq:resets}.
In an infinite extracted period the modified machine cannot halt.
The arguments of \crefsec{sec:joint} therefore apply even when
both specifications are required on the same plant.
\end{proof}

\subsection{A closed region that forces slow convergence}\label{sec:diagonal}
The polynomial hypothesis can hold even when rational membership
is undecidable. Mere computability of the distance, however, does
not suffice. We give the negative result first and then compare
two closed regions with the same complexity of rational membership.

Take $d=2$, $h=3/4$ and $\beta=7/8$. A computable description
of a closed upper set $K$ here is a total algorithm returning a
finite rational polytope $P_m$ on input $m$ such that
\[
              d_H^\infty(P_m+\R_+^2,K)\le2^{-m},
\]
where $d_H^\infty$ is Hausdorff distance for the maximum norm.
We call a point exposed if some
linear functional takes its minimum there and nowhere else.

\begin{mainthm}\label{thm:slow}
Let $(N_i(k))_{i,k\ge0}$ be any uniformly computable array of
positive integers. There is a closed upper set $K$ with a computable
description and c.e.\ generators as in \dref{def:admissible}, with
the following properties for binary peaks.
\begin{enumerate}
\item On every realization of $I\cap K$ as
$I\cap\cl\Reg_\tau^\A$, for either specification, some exposed
dyadic point $z\in I\cap K$ has the following property.
For every protocol attaining $z$ and every bound $N$ satisfying
\eqref{eq:mod} there,
\begin{equation}\label{eq:domination}
          \forall i\ \exists k_i\ \forall k\ge k_i
                           \quad N(k)>N_i(k).
\end{equation}
\item One such realization attains every rational point of
$I\cap K$ in type $\D$, simultaneously for both specifications.
It has bounded plant memory.
\item If the array includes all positive primitive recursive
functions, no realization at the prescribed radius can attain
every rational point of $I\cap K$ in type $\Sfin$. Yet taking
$U^{\Sfin}$ to be the upper set generated in $I$ by all those
rational points meets \eqref{eq:S} and is compatible with all
the other necessary conditions in \tref{thm:range}\textup{(2)}.
\end{enumerate}
\end{mainthm}

\begin{proof}
\textup{(1)} We assign a site to each candidate realization. At
that site we test finite tables of increasing lengths. A successful
test will rule out the candidate, while failure of every test will
give the desired lower bound on window lengths.

\emph{Sites.} We enumerate the data of \crefsec{sec:model} with
binary peaks, two distinguished edges, all other budgets one and
a choice of $\tau$. We assign these data to the even sites $j$,
reserving odd sites for ordinary halting. Real quantifier elimination
lets us check the rational finite descriptions. In particular,
we can decide uniformly whether there exists a successful table
of specified length with mean at most a prescribed rational vector. For $\tau=+$
we quantify existentially over $r>1$ in the finite safety test.

To index $j$ we assign the point
\[
    u_j=\tfrac14+2^{-j-4},\quad z_j=\big(u_j,(1-u_j)^2\big),
    \qquad z_\infty=\big(\tfrac14,\tfrac9{16}\big).
\]
The functional $\lambda_j=(2(1-u_j),1)$ separates that point
from all other sites. With $u_\infty=1/4$, for $i\ne j$,
\begin{equation}\label{eq:gapsite}
     \lambda_j\cdot(z_i-z_j)=(u_i-u_j)^2\ge 2^{-2j-10}.
\end{equation}

\emph{Stopping rule.} We include $z_\infty$ among the generators.
At site $j$ we start with $s=0$ and generate
\begin{equation}\label{eq:trial}
 z_j+d_{js}\one,\qquad d_{js}=2^{-2j-13-s}.
\end{equation}
Immediately after this step put
\[
     k=2j+14+s,\qquad n=\max\{s+1,N_0(k),\ldots,N_s(k)\}.
\]
At an even site $j$ we ask whether instance $j$ has a successful
$n$-tick table with mean at most
\begin{equation}\label{eq:half}
             z_j+2^{-k}\one=z_j+\tfrac12d_{js}\one .
\end{equation}
At an odd site $j=2l+1$ we ask whether program $l$ has halted on
$l$ within $s$ steps. A positive answer ends the enumeration at
that site. Otherwise we increase $s$ by one and repeat. We dovetail
over the sites, since each individual test terminates. Let $K$ be
the closed convex upper hull of all the generators, which lie in
$(0,h)^2$.

\emph{Computable approximation.} To construct $P_m$ we run each
site $j\le m$ through $s=m$ or until it stops, whichever comes
first. We take the convex hull of the last point at each of these
sites together with $z_\infty$. At omitted sites,
$\|z_j-z_\infty\|_\infty\le2\cdot2^{-j-4}$. At sites still running,
the possible decrease is at most $d_{jm}$. Together with
\eqref{eq:trial} these estimates give error below $2^{-m}$ even
before we take convex combinations and add the orthant. Both
operations preserve this error bound.

\emph{Lower bound.} If a site $j$ stops, the point in
\eqref{eq:half} lies outside $K$. Indeed, $\lambda_j\cdot\one<3$
and $3d_{js}<2^{-2j-10}$. By \eqref{eq:gapsite} the last point
generated at this site minimizes $\lambda_j$ over $K$, and the
point in \eqref{eq:half} has strictly smaller value. At an even
site, repeating the table that stopped the enumeration attains
the latter budget, which belongs to $I$. Thus instance $j$ cannot
realize the required closure.

For any realizing index $j$ the site must therefore run forever.
Then $z_j\in K$, and \eqref{eq:gapsite} exposes it because
$\lambda_j$ is strictly positive and all other sites are uniformly
separated. If a protocol attaining $z_j$ had $N(k)\le n$ at the
chosen precision, its first $n$ ticks would pass the test. Hence
$N(2j+14+s)>n$ for every $s$. For each fixed $i$ we have
$n\ge N_i(k)$ once $s\ge i$, and these stages cover every
sufficiently large integer precision. This gives \eqref{eq:domination}.

\par\noindent\textup{(2)} Rational membership in $K$ is $\pio{1}$.
Indeed nonmembership is witnessed by distance greater than $2^{-m}$
from $P_m+\R_+^2$ for some $m$. Take $U^\A=I\cap K$ and
\[
      U^\C=U^\D=I\cap\bigcup_{q\in I\cap K\cap\Q^2}\cyl q,
      \qquad U^{\Sfin}=I\cap\intt K .
\]
The rational indices have $\pio{2}$ eligibility. For each rational
base we use its computable increasing dyadic approximations in
\eqref{eq:D} and, independently of $r$, in \eqref{eq:C}. The
rational points strictly above rational convex combinations of
enumerated generators generate the interior. By
\tref{thm:range}\textup{(1)} we thus obtain protocols with
computable bounds even at the points of part~\textup{(1)}.

\par\noindent\textup{(3)} An array as stated exists by enumerating
primitive recursion expressions and evaluating them on each input,
taking the maximum with one. Every finite clock at an attainable
vector admits a bound $N(k)=C2^k$ for some positive integer $C$,
by the finite transient and period. This contradicts
\eqref{eq:domination} at the exposed point of any realizing
index. On the other hand, assign $U^{\Sfin}=U^\D$ in the data
of part~\textup{(2)}. List each rational point of $I$ with the
machine searching for the nonmembership witness just described.
This gives \eqref{eq:S}, with all inclusions intact.
\end{proof}

In particular a fast bound on all rational points cannot be inferred
from the existence of a computable approximation to the closed
region. The construction makes no claim about the speed at which
the polytopes $P_m$ themselves can be computed.

\subsection{Two envelopes with the same rational membership complexity}
The odd sites in \tref{thm:slow} have a separate purpose. At
$j=2l+1$, $z_j\in K$ exactly when program $l$ never halts on
$l$. Together with part~\textup{(2)} of the proof this gives
$\pio{1}$-complete rational membership.

For another set $\widehat K$, use the same generators
\eqref{eq:trial} and $z_\infty$, with the same halting test at
odd sites, but let every even site run forever. The same
separation and approximation estimates give $\pio{1}$-complete
rational membership. In this case the polytopes $P_m$ can be
computed in polynomial time in $m+1$, using a standard binary
program numbering and bounded universal simulation for $m$ steps
on each of the first $m$ programs. The $O(m+1)$ retained points
have $O(m+1)$ bits per coordinate.

At $s$ the distance to $P_m+\R_+^2$ is the minimum of
$\max(0,p_1-s_1,p_2-s_2)$ over $p\in P_m$. Decreasing both
coordinates until we reach the boundary of the polygon cannot
increase this maximum. It therefore suffices to examine the segments
joining pairs of retained points, including singleton segments.
On each segment the maximum of the three affine functions is
minimized at an endpoint or a crossing of two nonidentical functions.
This takes polynomial time with rational numbers of polynomial bit
length. The Hausdorff bound gives the same error bound for distance,
so \pref{prop:fast} applies to $\widehat K$.

In particular all rational points of $I\cap\widehat K$ can be
attained by finite machines at the prescribed radius. Use
\eqref{eq:S} as in \tref{thm:slow}\textup{(3)}. For $K$ that
choice was impossible. The complexity of the rational membership
predicate alone does not distinguish these two situations.

\section{One allocation line with fixed row and column sums}\label{sec:allocation}

To realize both rows of \tref{thm:levels} on a single allocation
line, we first apply \tref{thm:range}\textup{(3)} with four auxiliary
edges. We remove those edges in \crefsec{sec:allpriced} to obtain
\eqref{eq:featured}. For now the two sources and two sinks in
Figure~\ref{fig:tree} have the priced budget matrix
\begin{equation}\label{eq:line}
 x(t)=\begin{pmatrix} t&1-t\\1-t&t\end{pmatrix},
               \qquad 1/4\le t\le3/4 .
\end{equation}
Take $h=3/4$, any rational $\beta\in(h,1)$ and, in both specifications,
\[
 K=\co\{x(1/4),x(3/4)\}+\R_+^4.
\]
The sum of the four coordinates is minimal everywhere on the segment.
Consequently a point of $K$ below $x(t)$ must equal $x(t)$.

\subsection{Exact complexity at equality}\label{sec:hardness}
First, the upper bounds in \tref{thm:levels} hold for arbitrary
finite graphs. For rational budgets, arithmetic tests on names in
\crefsec{sec:necessary} give the $\siga$ upper bound. For one
computable protocol the window condition is
\begin{equation}\label{eq:arith}
     \forall k\ \exists n\ \forall a\quad
           \av_{[a,a+n)}c\le R+2^{-k}\one .
\end{equation}
By \eqref{eq:window} we can use the same sufficiently large $n$
for all finitely many edges. For a given program index and starting
time we test for the absence of a finite computation witnessing a
violation. We check totality and legality separately. Including the
initial existential quantifier over the program gives $\sig{4}$.
For $\D$, once we have chosen the two total programs, failure of
\eqref{eq:mod} has a finite witness, giving $\sig{3}$.

For $\Sfin$ we compare period means. With a reserve we can verify
safety by a finite certificate, while at radius one we require
the absence of a failed prefix. This yields $\sig{1}$ and
$\sig{2}$, respectively. Comparisons of integer powers give the
same argument for general finite peaks.

We next realize all the lower bounds by varying one parameter.

\begin{proof}[Proof of the lower bounds with four auxiliary edges]
We first assign parameters to the five tests. We then verify the
range conditions, treating the $\sig{4}$ entry separately.

\parthead{Step 1. Parameters}
We use the distinct rational parameters
\[
              t_j=1/2+2^{-j-4},\qquad j\in\N .
\]
We partition the indices into five infinite computable progressions.
Within a progression let $n$ be the rank of $j$, starting at zero.
The table gives membership of $x(t_j)$. In each row $E$ denotes a
fixed complete set for the indicated class, and the entry $E$ means
$n\in E$.
\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
Test & $\A$ & $\C$ & $\D$ & $\Sfin$ at radius one &
                $\Sfin$ with reserve\\
\midrule
$\siga$   & $E$ & no & no & no & no\\
$\sig{4}$ & yes & $E$ & no & no & no\\
$\sig{3}$ & yes & yes & $E$ & no & no\\
$\sig{2}$ & yes & yes & yes & $E$ & no\\
$\sig{1}$ & yes & yes & yes & yes & $E$\\
\bottomrule
\end{tabular}
\end{center}
The first three columns are identical for both specifications.
Complete sets here can be obtained by a universal bounded simulation
of the final tests in the defining formulas. More explicitly, for
an arithmetic class use an enumeration of primitive recursive final
predicates and pair the index with the input. A decidable final test
can be replaced by a bounded computation, putting a time witness or
a universal time bound in the last block according to its sign.
For $\siga$ use the indices of trees on natural numbers having a
path, testing finite rejections by bounded simulation as in
\crefsec{sec:descriptions}.

\parthead{Step 2. The five columns}
In each column we take the upper closure in $I$ of the union of
$I\cap\intt K$, the two endpoints and the points specified in the
table. A c.e.\ set of rational points generates the interior. The
first column is effective analytic. Since a $\sig{2}$ predicate
asserts the existence of a nonhalting witness, the last two columns
have the descriptions in \eqref{eq:S} and item~(4), respectively.
Both lists are internal to $K$. For $\D$ we take one rational base
for each possible first witness of a $\sig{3}$ predicate and use
the remaining $\pio{2}$ test for eligibility. The points $x(t_j)$
are dyadic.

\parthead{Step 3. The offset for computable protocols}
For $\C$ it remains to implement the $\sig{4}$ entry. We write
its predicate as
$\exists i\ \forall l\ \exists m\ \forall k\ P(n,i,l,m,k)$
with positive inner indices and a decidable $P$. Choose a positive
dyadic $\alpha<\beta-h$. For each $(n,i)$ put
\begin{equation}\label{eq:offset}
 \theta_{rs}=\max\big(\{0\}\cup
 \{\alpha 2^{-l}:l\le s,\ \forall m\le r\
                         \exists k\le s\ \neg P(n,i,l,m,k)\}\big).
\end{equation}
Then $\inf_r\sup_s\theta_{rs}=0$ precisely when the three inner
blocks hold. If they hold, we can cover any finite initial set of
$l$'s by choosing $r$ large enough. Only the remaining, arbitrarily
small offsets can then contribute. If some $l$ fails, for every $r$
we eventually see a counterexample for each $m\le r$, so the
supremum is at least $\alpha 2^{-l}$ for every $r$.

We use $x(t_j)+\theta_{rs}\one$ as the array in \eqref{eq:C}.
A positive limiting offset contributes only interior points, already
included. For any nondyadic rational interior generator we can use
a dyadic point below it that is still interior. These constructions
are uniform, so we can apply \tref{thm:range}\textup{(3)}. Since
the segment is an antichain of minimal points, upward closure adds
no other test point. On each progression we obtain the required
reduction by varying only $t$.
\end{proof}

More generally, any effective analytic subset $E$ of $[1/4,3/4]$
can be the exact $\A$ section. Use the upper closure of $x(E)$
together with $I\cap\intt K$, and take the three smaller regions
to be just that interior. This follows from \tref{thm:range}\textup{(1)}.

For a non-Borel section we use a universal relation $V$ on two
copies of Cantor space. The first argument $a$ codes a tree on
pairs of equal-length binary and natural strings. In a computable
enumeration of such pairs, a node belongs to the tree if its bit
and those of all its prefixes are one. We write $V(a,z)$ if some
sequence of natural numbers forms a path with $z$ in this tree.
By the closed-set projection representation
\cite[Section~14]{Kechris}, the sections $V(a,\cdot)$ range over
all analytic sets. Indeed, the infinite branches of a tree form
a closed set, and every closed set is recovered from its extendible
prefixes. The code $a$ need not be computable.

These projections contain all Borel sets. They
contain clopen sets and are closed under countable unions by adding
a witness index, and under countable intersections by coding all
witnesses in one sequence. Thus the sets which, along with their
complements, are projections form a sigma-algebra containing the
basic clopen sets.
If $V$ were Borel, the Borel set
$\{z:\neg V(z,z)\}$ would be one of its sections, a contradiction.

It is the joint relation $V$ that has an effective tree test.
With $a$ and $z$ both supplied as inputs, the test reads the bits
of $a$ for the successive prefixes of the proposed branch and $z$.
Each check waits until its bit is available. Interleaving the
digits of $a,z$ and then using ternary digits $0,2$ embeds the
pair space in the interval by a computable homeomorphism onto
a closed subset.

To retain all five reductions on the very same line, scale the
embedding into $[1/3,3/8]$. Add the image of $V$ in the parameter
space to the $\A$ column for both radii, taking upper closures
in budget space as before. This changes neither endpoint nor any
$t_j$, since $t_j>1/2$ and the segment consists of incomparable
points. The restriction to $[1/3,3/8]$ recovers exactly the
non-Borel set. In fact every analytic subset of Cantor space
is a continuous preimage of the resulting section, by fixing
the first argument of $V$. All hypotheses of \tref{thm:range}\textup{(3)}
are preserved.

\subsection{Choosing a calendar as the budget varies}\label{sec:selector}
Measurability of a device on finite histories says little about
choosing a design as a function of its budget. In fact the difficulty
persists even on an interval on which \emph{every} parameter is
feasible.

For a fixed plant, code a protocol by its calendar and all entries
of its local tables, using alphabets up to peak and padding the
tables on unused histories. Give this space and the space of
calendars their product topologies, with discrete factors. Both
are compact, by diagonal subsequences. We use Borel maps on a
set of budgets with its relative Borel sets. A selection is a map
assigning to each budget an object that occurs in some successful
protocol at that budget.

\begin{proposition}\label{prop:choose}
Fix either specification and a subset of the feasible budgets for
$\A$. The following are equivalent.
\begin{enumerate}
\item There is a Borel selection of protocols.
\item There is a Borel selection of calendars.
\item There is a Borel selection of bounds $N$ in \eqref{eq:mod},
with the product topology on the space of bounds.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1) $\Rightarrow$ (2).} Projection onto the calendar
coordinates is continuous.

\par\noindent\textup{(2) $\Rightarrow$ (3).}
For each $k$ we take the least length beyond which all the
inequalities in \eqref{eq:mod} hold. Each candidate length can be
tested by a countable intersection of Borel conditions.

\par\noindent\textup{(3) $\Rightarrow$ (1).}
For a fixed radius, the triples $(R,N,\text{protocol})$ satisfying
legality, safety and \eqref{eq:mod} form a closed set. A safety
failure involves only finitely many table entries. A strict excess
is witnessed by one interval, one value of $N$ and a strict
inequality on $R$.

For each finite prefix of a protocol code, the pairs $(R,N)$
admitting a completion form a closed set by compactness of the code
space. With a reserve we first choose the earliest rational radius
greater than one in a fixed enumeration for which the empty prefix
admits a completion. We then choose the entries in a fixed order,
always taking the least value that still allows a completion.
Each choice is Borel. By closedness, the limiting protocol succeeds.
\end{proof}

The distinction between Borel and universal measurability matters
here. A universally measurable selection of protocols of type $\A$
always exists on the feasible region. Indeed the successful pairs
$(R,\text{protocol})$ form a Borel set. Safety is closed for a fixed
radius and a countable union of closed conditions for a reserve.
The rate test uses only countably many comparisons by
\eqref{eq:arith}, also for real $R$. Both ambient spaces are
Polish. By the Jankov--von Neumann theorem
\cite[Section~2.1(c), p.~5]{Yu}, an analytic relation on such
spaces has a selection on its projection measurable for the
sigma-algebra generated by analytic sets. This gives measurability
in the completion of every Borel probability measure, using
a constant default code off the projection.

For $\C,\D,\Sfin$ a Borel selection always exists on the entire
feasible region. The protocols, with the algorithm for $N$ in
type $\D$, form countable families. Each safe member works on
a closed upper orthant, by \eqref{eq:window} or \eqref{eq:cert}.
Thus the region is a countable union of closed sets and one can
use the first successful member of a fixed list. This is a Borel
argument without an effective enumeration of the safe members.

A fixed positive relaxation also simplifies selection. Given
$\epsilon>0$, we partition any bounded set of feasible budgets for
$\A$ by a finite grid of mesh less than $\epsilon/2$. For one
feasible budget in each occupied cell, \eqref{eq:closure} gives a
safe table with mean below that budget plus $(\epsilon/2)\one$.
Repeating this table works at $R+\epsilon\one$ for every budget
$R$ in the cell. Thus finitely many periodic protocols suffice.

At the exact rates, choosing a calendar can be as hard as selecting
from any closed relation $\mathcal F\subseteq 2^\N\times\N^\N$.
Here $2^\N$ is Cantor space and both spaces carry the product topology.
For each $z$ in the projection we seek a $y$ with
$(z,y)\in\mathcal F$. One fixed plant can represent all these
problems. Only the embedding of the parameter depends on $\mathcal F$.

\begin{proposition}\label{prop:nonselection}
In \tref{thm:levels} one can choose a single plant and a single
$r_*>1$ with both properties below. They also hold in the
realization with bounded plant memory.
\begin{enumerate}
\item For every closed $\mathcal F\subseteq2^\N\times\N^\N$
there is a continuous injection $\rho\colon2^\N\to[1/3,3/8]$
such that at $t=\rho(z)$ the following conversions are Borel.
From $(z,y)\in\mathcal F$ one obtains a successful protocol at
radius $r_*$. From $z$ and any successful calendar at radius one
one obtains a $y$ with $(z,y)\in\mathcal F$.
\item For every $t\in J=[7/16,15/32]$ there exists a protocol of
type $\A$ at radius $r_*$. There is no Borel selection of calendars
on $J$, even at radius one.
\end{enumerate}
\end{proposition}

\begin{proof}
We first prove both parts for \eqref{eq:line} with four
auxiliary edges. Section~\ref{sec:allpriced} transfers the
conversions to \eqref{eq:featured}. Step~3 in
\crefsec{sec:infinite} verifies them for the ellipsoid.

In \crefsec{sec:joint} the radius-one and reserve programs each
offer the following analytic tests. The realization with bounded
plant memory offers them in its single program.
\begin{itemize}
\item Keep the test for the $\A$ column of the five reductions,
including the endpoints and interior points.
\item On $[1/3,3/8]$ use the test for $V$ in part~\textup{(1)}.
\item On $J$ offer the two tests indexed by $b$ in part~\textup{(2)}.
\end{itemize}
The choice, including $b$ when applicable, is declared before
the first commit and remains fixed until reset. Each test uses
the additional path through $T_*$ in \crefsec{sec:modes}.
In the last two families the program specifies the exact $x(t)$.
Larger budgets follow by monotonicity. We leave $\C,\D,\Sfin$
unchanged. For $t$ in either of the two intervals, no endpoint,
point of the five reductions or interior point is $\le x(t)$,
by minimality on the segment and disjointness of the parameter
sets. Moreover, if a test in either family produces a point
$x(s)\le x(t)$, then $s=t$ by the constant sum in \eqref{eq:line}.
Thus the tests on the two disjoint intervals cannot supply
witnesses for each other.

\emph{Recovering a run from a calendar.} Given a successful calendar,
we first complete it to a protocol at radius one by the compactness
argument of \pref{prop:choose}. We hold the calendar fixed and impose
only safety and legality, since the calendar already determines the
rates. This completion is Borel. The command word at the input-free
source depends continuously on the resulting protocol code.

Call a finite nonreset word $p$ persistent if it occurs immediately
after a reset at the start of arbitrarily long segments containing
no further reset. The reset may depend on the length requested.
For a command word $\kappa$ the test is
\[
 \bigcap_{n\ge |p|}\ \bigcup_{t\ge0}
 \{\kappa:\kappa_t=\#,\quad
   \kappa_{t+1}\cdots\kappa_{t+|p|}=p,\quad
   \kappa_{t+i}\ne\#\ (1\le i\le n)\}.
\]
Each set inside the union depends on finitely many commands, so
the test is Borel. At a feasible point of the allocation line the
empty word is persistent by \eqref{eq:resets}. Every persistent
word has a persistent one-letter extension, since there are only
finitely many possible next letters. Taking the least such extension
at each step gives a Borel map to an infinite run. By
\crefsec{sec:reset} this run inherits every window bound and must
reach a final period or progress indefinitely.

For $t\in[1/3,3/8]$ only the test for $V$ can succeed. For $t\in J$
the run must use one of the two tests for $J$, and either bit may
be allowed. We recover the unary append and stop decisions for the
witness entries by finite searches along the run. This recovery is
Borel even if the run is not computable.

\par\noindent\textup{(1)} Let $\iota$ denote the embedding of
pairs $(a,z)$ in $[1/3,3/8]$ from \crefsec{sec:hardness}.
A witness for the universal test supplies $a,z$ in bits and a
sequence $y\in\N^\N$. We check that every pair of corresponding
prefixes of $(z,y)$ belongs to the tree coded by $a$ and that
the proposed point equals $x(\iota(a,z))$. Both tests are effective
on prefixes. We wait for each requested tree bit to become available.
For equality of real names we check that the successive closed
bounds given by the two names intersect, since their diameters tend
to zero.

For a given $\mathcal F$ fix a code $a$ for its prefix tree and
put $\rho(z)=\iota(a,z)$. Only the parameter depends on this code.
By injectivity the recovery procedure must return precisely $a,z$
and hence a compatible $y$.

Conversely, we fix one path through $T_*$ for all inputs. Given
$(z,y)\in\mathcal F$, we use the reserve alternative with this
path, the bits of $a,z$, the entries of $y$ and the binary names
of $x(\rho(z))$, taking terminating names at dyadics. These digits
are Borel functions. Each finite part of the execution, including
each completed search and every answer on a formal history, uses
only finitely many supplied entries. All searches needed for progress
terminate by \crefsec{sec:modes}. Thus \lref{lem:plant} gives a Borel
conversion to protocols at a common radius.

\par\noindent\textup{(2)} We need an effective analytic choice
problem with just two possible answers. We use the classical
obstruction to Borel uniformization by two disjoint coanalytic
sets \cite[Proposition~5.26 and Definitions~7.1--7.2]{Marker}.
We specify the coding to ensure that the tests have no real
parameters.

A sequence $c\in2^\N$ can code a Borel subset of $2^\N$ by a
labelled tree. Use a computable partition of its bits into
infinite columns indexed by finite strings of natural numbers.
Require a bit equal to one in every column. The position of
the first such bit, starting at zero, encodes a natural number.
From the root, label zero denotes complement and uses child zero,
label one denotes union over all children, and higher labels
denote basic cylinders in a fixed enumeration and have no children.
The code is valid if the column condition holds and the resulting
tree has no infinite branch. Well-founded recursion defines its
set $B_c$. Every Borel set has such a code, since the coded sets
contain the cylinders and are closed under complement and
countable union.

We allow a bit $b\in\{0,1\}$ at $c$ if $c$ is invalid or
$\mathbf 1_{B_c}(c)\ne b$. Write $E_b$ for the set of codes at
which $b$ is allowed. There are two ways to witness $c\in E_b$.
One can exhibit an all-zero column or an infinite branch of the
labelled tree. Alternatively, one can supply the column labels and
a truth assignment at argument $c$ satisfying the local Boolean
rules with root value $1-b$. Both tests are arithmetic in the data
supplied. For an invalid code the first witness suffices for either
bit. For a valid code only the second is possible, and well-founded
recursion determines the truth value at each node.

Thus the two effective analytic sets $E_b$ cover Cantor space.
Suppose a Borel function $f$ always chose an allowed bit. Taking
a code $c$ for the Borel set $\{x:f(x)=1\}$ gives
$\mathbf 1_{B_c}(c)=f(c)$, a contradiction.

Embed $2^\N$ into $J$ by the ternary map and affine rescaling,
writing $\nu$ for the embedding. On $J$ use two tests indexed
by $b=0,1$, allowed respectively on
\[
     \nu(E_0)\cup(J\setminus\nu(2^\N)),\qquad \nu(E_1).
\]
These sets are effective analytic since the image of the whole
space is effectively closed. This completes the specification of
the analytic tests and preserves the range conditions. Every
parameter in $J$ has a witness in the reserve program. At
$t=\nu(c)$, recovery must give a test index $b$ with $c\in E_b$.
A Borel selection of calendars would therefore give the forbidden
function $f$.

Thus on the enlarged graph the same plant realizes both parts
with $r_*=3/2$. The two transfers must preserve recovery from the
input-free command, the Borel construction from a witness and a
common reserve.
\end{proof}

One consequence of \pref{prop:nonselection}\textup{(2)} is that no prescribed
countable family of bounds $N$ can suffice throughout $J$.
Otherwise, for each $N$ the budgets at radius one admitting that
bound form a closed set by the proof of \pref{prop:choose}.
Taking the first available $N$ would give a Borel selection.

\subsection{What is lost on passing to scalar costs}\label{sec:scalar}
When we know the sum of the coordinates in \eqref{eq:line}, we
can recover two-sided approximations to a single base vector from
one-sided ones. Testing one scalar price at a time is different,
since the witnessing protocol can depend on the price.

In \crefsec{sec:necessary} the bases in \eqref{eq:C} and
\eqref{eq:D} are obtained by truncating \eqref{eq:window} and
\eqref{eq:cert}, respectively. If
$x(t)\in U^\D$, then some eligible $u_j\le x(t)$ belongs to $I$
and hence to $K$. Thus $u_j=x(t)$ by minimality. Its coordinates
can be approximated from below, and their known sum two gives
upper approximations as well. Thus $t$ is computable. Similarly,
$x(t)\in U^\C$ implies $x(t)=v_j$ for some eligible $j$.
Each $\sup_s b_{jrs}$ is computable in $\halt$, by asking whether
an entry exceeds a rational threshold. Taking the infimum gives
upper approximations relative to $\halt$, and the sum gives lower
ones. Thus $t$ is computable in $\halt$. The $\C$ and $\D$
sections are countable. The same argument works with any strictly
positive computable supporting vector and computable support value.

Now use the five reductions of \crefsec{sec:hardness}, where both
endpoints are attained by finite machines. For every $\lambda\ge0$
and every $1/4\le t\le3/4$,
\[
 \min_{s\in\{1/4,3/4\}}\lambda\cdot x(s)\le\lambda\cdot x(t).
\]
By convexity of the segment, a minimizing endpoint works for this
price throughout the segment. Its cost satisfies
$\LL(\lambda\cdot c)\le\lambda\cdot x(t)$, with bounded
excess on every interval. Yet deciding whether one protocol of
type $\A$ meets the four separate bounds is $\siga$-complete for
rational $t$.

For a finite policy graph with reachable vertex set $V$ and arc
excess $w(a)=\lambda\cdot(c(a)-R)$, the optimal bound on all
finite subwalks, allowing $+\infty$, is
\begin{equation}\label{eq:potential}
 \inf\{B\ge0:\exists b\in[0,B]^V,\quad
              b(v)\ge b(u)+w(a)\quad(a:u\to v,\ u\in V)\}.
\end{equation}
Summing the inequalities along any subwalk bounds its excess by
$B$. A reachable positive cycle precludes a finite bound. Otherwise
we can delete cycles without decreasing the excess, so the maximum
excess of a walk ending at $v$ is attained on a simple path, allowing
the empty path. Taking these maxima for $b(v)$ attains
\eqref{eq:potential}. The cycle test is related to that for a fixed
positional policy in mean-payoff games \cite[Proposition~2.2]{OAIdet}.
The potential bounds internal subwalks as well as prefixes.

\section{Independent pairs and shared endpoints}\label{sec:arch}

The four auxiliary edges in \crefsec{sec:allocation} let the
target compare answers about one calculation without either
respondent seeing the other question. We ask when the original
links can perform this comparison. For disjoint communication
pairs we can compress the histories to a finite graph of feasible
one-step decisions, even if the target correlates the initial
states. At a shared endpoint the difficulty is to separate the
answers when one device can see both inputs.

\begin{mainthm}\label{thm:arch}
Assume binary peaks.
\begin{enumerate}
\item For rational budgets with a disturbance reserve, suppose each
weak component of the directed graph
is an isolated vertex, a single directed edge, or one vertex with
one loop. The four feasibility problems coincide. They admit a
test by enumeration of finite graphs and rational circulation
problems. If the graph has an edge, with the plant as input they are $\sig{1}$-complete,
already for one directed edge between two distinct vertices or
for one loop.
\item In any simple bipartite graph directed from sources to sinks,
give two edges having a common endpoint budget one. On the
remaining $d\ge1$ edges all the tuples allowed by the sufficiency
conditions of \tref{thm:range} or \pref{prop:fast} can be realized
without adding edges. The assertion here concerns the regions and envelopes.
\item In a simple bipartite graph directed from sources to sinks,
if two edges have a common receiver, we may price all $d$ edges,
now including that pair. For $\Phi(x)=(\one+x)/2$ and
any range data allowed by the sufficiency conditions of
\tref{thm:range} or \pref{prop:fast}, there is a realization on this graph with
\[
 \Reg_\tau^\X\cap\Phi(I)=\Phi(U_\tau^\X),\qquad
 (\cl\Reg_\tau^\X)\cap\Phi(I)=\Phi(I\cap K_\tau).
\]
For the reserve row alone the plant can have bounded memory.
In particular the lower bounds of \tref{thm:levels} hold on
the four-edge graph itself with budgets $\Phi(x(t))$.
\end{enumerate}
\end{mainthm}

For bipartite graphs part~\textup{(2)} needs at least one
priced edge besides the two used for queries. Two edges alone
can already share a sender. Section~\ref{sec:dichotomy} deals
with this case and with directed cycles.

\subsection{The circulation test}\label{sec:circulation}
A bound on every long window contains more information than an
average from one starting time. Cycle criteria for several
mean-payoff objectives and for finite memory have a long history
\cite{Velner}. The point here is to obtain a reachable, strongly
connected support from an arbitrary walk satisfying \eqref{eq:window}.
Consider a finite directed multigraph with specified starting vertices
and real vector costs $g(a)$ on its arcs.

\begin{lemma}\label{lem:flow}
There is an infinite walk from a starting vertex with
$\LL(g)\le R$ coordinatewise if and only if there is a nonnegative
flow $f$ satisfying
\begin{equation}\label{eq:flow}
 \sum_a f_a=1,\qquad
 \sum_{a:\,a\text{ leaves }v} f_a
      =\sum_{a:\,a\text{ enters }v} f_a\quad(\text{all }v),\qquad
 \sum_a f_a g(a)\le R ,
\end{equation}
whose positive arcs form a reachable strongly connected graph on
their endpoints. For rational costs and budgets an ultimately periodic walk suffices.
\end{lemma}

\begin{proof}
\emph{Necessity.} Fix a feasible walk and choose a minimal set $S$
of arcs in which the walk has arbitrarily long consecutive segments.
For each $a\in S$, segments in $S$ that avoid $a$ have bounded
length by minimality. Since $S$ is finite, some $L$ works for all
arcs, so every length-$L$ segment in $S$ uses all its arcs.
In a segment of length $2L$ we can thus find any prescribed arc
in the first half and any other in the second. Hence the support
is strongly connected, and it is reachable along the original walk.

We take a limit of arc frequencies along segments in $S$ of lengths
tending to infinity. Each arc of $S$ has limiting frequency at least
$1/L$. The normalized imbalance at the endpoints tends to zero, and
the cost bound is uniform in the starting time. The limiting flow
therefore satisfies \eqref{eq:flow}.

\emph{Sufficiency for rational data.} On the given support we
maximize a common lower bound on the positive entries by rational
linear programming. Since a real solution with that support exists,
the optimum is positive and there is a rational solution with
the same support. After clearing denominators we obtain an Euler
tour, which we repeat after a finite path to the support.

\emph{Sufficiency for a real flow.} Again we reach the support by
a finite path. It suffices to control intervals in the subsequent
walk, since this path contributes bounded error. On the support
put $f_v=\sum_{a\text{ out of }v}f_a$ and $p_a=f_a/f_v$.
After $k$ departures from $v$, let $N_a(k)$ count those along $a$.
We choose any outgoing arc with $N_a(k)<(k+1)p_a$. Such an arc
exists since the counts sum to $k$ and the thresholds to $k+1$.
Induction gives $N_a(k)\le kp_a+1$. Summing the bounds for the
other arcs gives the reverse bound within the outdegree. Thus on
every length-$n$ interval the departure counts satisfy
\[
        n_a=p_a n_v+O(1),\qquad
        n_v=\sum_{a:u\to v}p_a n_u+O(1).
\]
Indeed, the departures from each vertex form a consecutive segment
of its local list, so we can subtract two prefix estimates with
uniformly bounded errors. Let $P_{uv}=\sum_{a:u\to v}p_a$.
Since $P^\top(f_v)_v=(f_v)_v$ on the support, the deviations satisfy
\[
 d=(n_v-nf_v)_v,\qquad (I-P^\top)d=r_n,\qquad
 r_n=\Big(n_v-\sum_u P_{uv}n_u\Big)_v=O(1).
\]
Both $d$ and $r_n$ have sum zero. On this subspace $I-P^\top$
maps into the same subspace and has trivial kernel. Indeed, if
$P^\top z=z$, each ratio $z_v/f_v$ is a weighted average of the
predecessor ratios. At a maximum every predecessor must attain the
same maximum. By strong connectivity all ratios coincide, and a
zero-sum $z$ must vanish. We may therefore apply the inverse on
this subspace to $r_n$, obtaining $d=O(1)$ and $n_a=nf_a+O(1)$.
Hence $\av_J g=\sum_a f_ag(a)+O(1/n)$ uniformly for $|J|=n$,
so $\LL(g)\le R$ by \eqref{eq:flow}.
\end{proof}

The connectivity requirement can already be seen on two vertices.
Give their loops costs $(1,0)$ and $(0,1)$ and put an arc of
cost $(1,1)$ in each direction between them. At $(1/2,1/2)$ the
only normalized feasible flow gives mass $1/2$ to each loop,
since the sum of the two costs is strictly larger on a connecting
arc. Its support is disconnected. On the other hand, taking
$n-1$ turns at each loop and using each connecting arc once
gives a period with both means $(n+1)/(2n)$. Thus even in a
finite graph the closure can gain a point.

For rational data we first restrict the graph to vertices reachable
from the specified starts. A path to the support may use arcs that
will carry zero flow. In each feasible subproblem we delete the
arcs whose maximum flow in \eqref{eq:flow} is zero. Averaging the
individual maximizers gives a flow positive on every surviving arc.
If these arcs form a strongly connected graph on their endpoints,
we accept. Otherwise we repeat the test within each strongly
connected component containing arcs, since any possible strongly
connected support lies in one such component. We discard infeasible
subproblems. This requires polynomially many rational linear programs
in the size of the explicit graph.

One strictly complementary pair suffices per feasible subproblem.
Write the constraints as $Af\le b$, including $-f_a\le0$
and both inequalities for each equality, and maximize zero. If $y\ge0$, $A^\top y=0$, $b^\top y=0$ and
$b-Af+y>0$ for a feasible $f$, each zero $f_a$ has positive
multiplier. Since $y^\top(b-A\widehat f)=0$ for every feasible
$\widehat f$, these are exactly the forced zeros. Conditional
on the algorithm claimed in \cite[Theorem~1, pp.~1 and 12]{OAILP},
the operation count is strongly polynomial in the explicit graph
size in that exact arithmetic model. The rational algorithm above
suffices for \tref{thm:arch}.

\subsection{Compression of the private histories}\label{sec:compression}
For a fixed abstraction in \pref{prop:mesh}, take a product grid
over components. A component with one edge has one effective sensor
and one controller receiving messages. Its source controller has
an open-loop action. A loop has one sensor and one receiving
controller. An isolated vertex may be treated as having a
singleton message. Other readings do not affect any outgoing
messages and can be ignored. The sensor in a component can
reconstruct the messages it sent and the corresponding actions,
given the protocol.

\begin{proof}[Proof of \tref{thm:arch}\textup{(1)}, upper bound]
We first treat initialization, then construct the graph and verify
that it preserves feasibility.

\parthead{Step 1. The initial relation}
We enumerate the first-tick tables separately, rejecting any table
for which some successor cell fails the joint safety test. For each
retained table we use the exact initial step in \eqref{eq:mesh}
to form the finite relation $\Theta$ of possible label tuples.
Here $\ell_i=(o_i^0,q_i^1)$ records the first reading $o_i^0$ and
the local successor cell $q_i^1$ in component $i$.

Conditional on a tuple of these labels, subsequent local transitions
and observation choices form a product, since \eqref{eq:plant}
is local and we use the whole product cell. We still test safety
jointly on the resulting tuple of cells and may mark any escape
from the covering box as unsafe.

\parthead{Step 2. Finite vertices and arcs}
At a fixed time let $h$ range over possible private reading
histories of component $i$ and write $s_i(h)$ for the word sent
so far. There are three levels of information,
\[
 \begin{aligned}
 B_i(h)&=\{(\ell_i,q_i):\text{initial label and current local cell
                                  possible given }h\},\\
 \mathcal B_i(s)&=\{B_i(h):s_i(h)=s\},\\
 \mathfrak B_i&=\{\mathcal B_i(s):s\text{ is a possible sent word}\}.
 \end{aligned}
\]
We compute local possibilities using projected initial labels and
local transitions before testing joint safety. Each level takes
values in a finite set. The tuple $(\mathfrak B_i)_i$ is a vertex.
Initially $B_i(o_i^0)$ contains the pairs $(\ell_i,q_i^1)$ with
that reading in the projection of $\Theta$. We group these sets by
first message, retaining each distinct family once.

An arc specifies the alphabet sizes and open-loop actions at the
current tick. Within each component and each family $\mathcal B$
we choose a message for every pair $(B,o)$ with $B\in\mathcal B$
and $o$ a possible current reading at $B$. We choose one receiver
action per message. To compute $B'$, we restrict $B$ to the cells
allowing $o$ and take all successors under the chosen actions,
keeping $\ell_i$ fixed.

We check every combination of successor pairs across components
whose labels form a tuple in $\Theta$. Each resulting product cell
must be safe. Within each old family we then group the nonempty
sets $B'$ by message. If $m(B,o)$ is the chosen message, the
successor family at message $a$ is
\[
       \mathcal B_a=\{B'(B,o):B\in\mathcal B,\,
              o\text{ possible at }B,\ m(B,o)=a\}.
\]
Collect the nonempty families over all old families and messages,
removing duplicates, to get the next vertex. The arc cost
is the vector of logarithms of the alphabet sizes.

\parthead{Step 3. Both directions}
Given a path of tables, both ends of a link know its current family
from the messages. The sensor also tracks $B$. At every tick
the actual tuple is among those checked, so the path gives a safe
protocol. An ultimately periodic path needs only finite memory.

Conversely, suppose we have a successful protocol. We maintain the
following invariant. For each constructed family there is a single
sent word of the same length in the original protocol whose family
contains it. Each $B$ in the constructed family is the full set of
possibilities for some original private history with that word.

The invariant holds at initialization. For each family we choose
one representative word and, for each $B$, one representative private
history with that word. We use the original messages on extensions
of these histories by $o$ and the original actions on extensions of
the representative word by each message. Every combination tested
jointly can occur in the original protocol. Indeed, whenever the
labels belong to $\Theta$, the chosen histories can be combined
because the subsequent local transitions are independent. The
joint test therefore passes. Each $B'$ is the full local set for
the corresponding extended private history, and all sets grouped
together share the extended representative word. This proves the
invariant without enlarging any alphabet.

For each mesh and retained first table we now have precisely the
walk problem of \lref{lem:flow}. Omitting the first cost does not
change \eqref{eq:window}. By \pref{prop:mesh}, enumeration of these
finite tests is exact with a reserve. On rational budgets the
ultimately periodic path gives a finite-state protocol at some
radius greater than one.
\end{proof}

\subsection{A single edge at zero rate}\label{sec:loop}
The mesh is an existential choice. Even in the simplest feedback
graph, a uniform decision procedure for this choice is impossible.

\begin{proof}[Proof of \tref{thm:arch}\textup{(1)}, lower bound]
We modify the updates of \lref{lem:machine} at the transmitting
vertex in two ways. First, the command chooses each letter directly,
without mixing. Second, a finish command tests \eqref{eq:discount}
once with the opposite row of \lref{lem:score}, then starts a
permanent idle phase. Only a reset can interrupt a trial before
finish. An initial dummy label requires a reset. After each reset
a finite control in the labels checks that the command word begins
by loading $p_j$ for the given instance $j$. It then allows any
suffix.

We use one fresh sign as in \eqref{eq:raw}. At every tick before
idle, including resets and the finish tick, the receiving action
must report the sign. When sender and receiver occupy the same
vertex, its action includes the report.

If $j$ never halts, take the dummy initial state and the choices
$w_y=\one,w_z=1$ on every active test and loading step, including
initialization. Any attempt to finish violates the depth
condition. On these trials an independent sign is required at
every tick, so fixing the past and varying this sign requires
at least two letters. The budget zero cannot be met.

If $j$ halts, prescribe a finite accepting word, then finish
and idle. Its opposite score is strictly negative. By the
componentwise comparison in \lref{lem:machine}, the largest
possible tested value is strictly below zero at radius one.
All other tests have strictly more than the required depth,
using the sign rule of \lref{lem:plant}. A sufficiently small
increase of the radius preserves the sign test by continuity
on this fixed finite word. The sign estimates themselves hold
through radius $3/2$, as do the idle updates. The idle mode
ignores any old score and sign reports. A binary alphabet
up to finish and singleton alphabets thereafter give a finite
protocol of rate zero. This proves the reduction from halting.
\end{proof}

\subsection{The cost of a ternary alphabet}\label{sec:peak4}
The use of rational circulation weights deserves care. A Turing
machine cannot in general be given exact real comparisons as
primitive operations. The next extension covers the first
nonintegral cost without such a comparison oracle.

\begin{corollary}\label{cor:ternary}
For the components in \tref{thm:arch}\textup{(1)}, the conclusions
of that part hold also for peaks at most four.
\end{corollary}

\begin{proof}
Compression uses only finiteness of the alphabets. The arc costs
now belong to $\{0,1,\theta,2\}$, where $\theta=\log_2 3$.
We fix the support of an actual flow in \eqref{eq:flow} and replace
$\theta$ throughout by a variable $z$. By real quantifier elimination
the set of $z$ admitting a flow positive on this support is
semialgebraic over $\Q$. Its finite boundary points are algebraic.

Unique factorization rules out rational $\theta$. If $\theta$ were
algebraic irrational, $2^\theta$ would be transcendental by the
Gelfond--Schneider theorem \cite[p.~1]{GS}. Thus $\theta$ is an
interior point of the parameter set, and we may choose a rational
$z>\theta$ in that set. A rational flow for $z$ still works at
$\theta$, since lowering an arc cost preserves the inequalities.
An Euler period therefore suffices. We can enumerate finite-state
protocols and use \pref{prop:mesh} without finding $z$ from the
original flow.
The zero-rate reduction only needs the implication that a
zero rate gives arbitrarily long runs of singleton alphabets.
\end{proof}

\subsection{How two saturated links separate the answers}\label{sec:fanout}
The four auxiliary edges in \crefsec{sec:array} separated the queries
by using two sources. With binary peaks the alphabet constraint
itself can separate them. The pair automaton will now be implemented
locally by a recurrent polynomial system.

\begin{proof}[Proof of \tref{thm:arch}\textup{(2)}, common source]
We first show that each answer depends on only one stream. We then
implement the comparison of the two marker positions at the source.

\parthead{Step 1. Separating the answers}
Let $v$ have two outgoing edges to $L,L'$ with budget one. Other
edges carry the separate data requirements as before. The controller
at $v$ supplies the word of \crefsec{sec:realization}. We use two
independent fresh signs $p,p'$ at $v$ as in \eqref{eq:raw}.
At every tick, including resets, $L$ must report $p$ and $L'$ must
report $p'$.

On the forced trials $a,a'\in\{-1,1\}$, fix the data at all other
sources. By simplicity and the bipartite orientation, all other
letters entering either leaf are then fixed. At $L$ we must be able
to recover the first $n$ bits from the word of length $n$ received
from $v$. There are $2^n$ possible bit strings and at most $2^n$
words. The sets of words giving the different bit strings are
nonempty and pairwise disjoint, so each is a singleton. Thus the
answer at $L$ cannot depend on the other stream. The same argument
applies at $L'$.

\parthead{Step 2. Comparing the markers}
We must still check the relative positions of the two markers.
Let $S$ be the state set of the finite automaton used at $H$ in
\crefsec{sec:array}, with transition $\delta$. At $v$ give each
$s\in S$ a coordinate $z_s\in[-1,2]$, normalized by dividing
physical coordinates by $100$. A reset sets the vector to the
initial unit vector before noise. The normalized disturbances
have size at most $0.015$ at radius $3/2$.

Let $\phi$ be zero on $(-\infty,1/4]$, one on $[3/4,\infty)$,
and linear in between. Define $g_+$ in the same way with thresholds
$1/5,4/5$ and put $g_-(a)=g_+(-a)$. For the nonreset updates use
rational polynomials approximating, within $1/50$ uniformly on the
boxes, the functions
\begin{equation}\label{eq:soft}
   \max_{\delta(s,b,b')=t}
        \min\{\phi(z_s),g_b(a),g_{b'}(a')\}
                  \qquad(t\in S),
\end{equation}
where the empty maximum is zero. Such polynomials can be computed.
After rescaling to a unit cube of dimension $k$, the functions have
a computable Lipschitz bound $L$ and rational values at rational
points. Their tensor Bernstein polynomials of degree $N$ per
variable have error at most $L\sqrt{k/(4N)}$. This follows by
taking expectations at independent binomial fractions with the
given means and bounding their mean squared Euclidean distance.

At each tick the target checks the finite array conditions for state
$t$ if the updated $z_t$ exceeds $1/2$. This is a union of closed
boxes, using the alternative $z_t\le1/2$ or valid labels for $t$.
The previous triples and commands are still stored as in
\eqref{eq:labels}. Under the intended sign reports every false
state has updated value at most $0.035$. Indeed, in
\eqref{eq:soft} each predecessor is false or one input sign differs
from the measured sign. The corresponding entry in the minimum is
zero, since the measurement error is at most $1/10$. Induction
starts at reset. The true state need not be large on ambiguous
readings, but all its tests are satisfied. All numerical tests
therefore have unit physical depth, including the state boxes.

On the forced trials the true state is always at least $0.965$
by the same induction, since the true predecessor and both input
tests give one. Its checks are mandatory. The transcript counting
argument now gives \lref{lem:array} on those trials. The extra input coordinates
for the test of \lref{lem:machine} can be fixed independently,
and the controller at $v$ remains input-free. Both the nominal
and the reserve constructions therefore apply.
\end{proof}

Both query edges in this construction are saturated even during
initialization. Allowing a larger peak at the same long-window rate
would invalidate the transcript count. The separate-source
construction of \crefsec{sec:array} does not rely on that count.

\subsection{Two encoders and one receiver}\label{sec:merge}
With a common receiver in \tref{thm:arch}\textup{(2)}, the two
answers could in principle be chosen jointly. We use two compulsory outputs and one
free input to force the receiver to reproduce the private choice
of an encoder. Section~\ref{sec:allpriced} will interleave
this test with data on the same two links.

\begin{lemma}\label{lem:anchors}
Two binary edges from distinct sources to one sink can perform the
query and comparison tests of \crefsec{sec:array} in a fixed number
$L$ of ticks per row. They must use both letters on each of those
ticks. The source of one of these edges may issue the commands.
All other edges in a simple directed bipartite graph may carry
simultaneous data requirements as in \lref{lem:plant}.
\end{lemma}

\begin{proof}
We describe the binary test, then its physical implementation.

\parthead{Step 1. Two forced inputs and a wildcard}
Choose a fixed $q$-bit code for a triple of array symbols, with
arbitrary defaults for invalid questions, and let $L=1+q$.
The first tick of a row carries a fresh query bit on each of the
two edges. The sink reports both and updates the pair automaton
of \crefsec{sec:array}. Each of the next $q$ ticks uses a fresh
input from $\{-,*,+\}$ at each source. At input $-$ its reported
bit must be zero. At input $+$ it must be one. The wildcard $*$
has no individual bit constraint.

Fix the past at such a tick and all other current inputs at the
transmitting source. The two forced inputs must produce different
letters, since we can hold all other messages entering the sink
fixed. These letters exhaust the binary alphabet. The wildcard must
therefore produce the same letter as one particular forced input.

For that forced input the sink must report the same prescribed bit
\emph{for every history of the other source} compatible with the
fixed local history. Replacing the input by the wildcard changes
nothing at the sink, so the encoder determines the wildcard bit.
This argument uses only the product trials with independent fresh
inputs and a common dummy initialization. Extra messages entering
the sink come from distinct sources whose data we can fix
independently, whatever the sink has learned in the past.

At the end of the row, if both input strings of length $q$ consist
of wildcards, the sink's two assembled strings are the two
candidate triples. Apply the row tests when the current row and
also the preceding row, if any, use only wildcards. On trials with
wildcards throughout, the answers are private functions of the
respective query histories by the preceding argument at each bit.
Thus \lref{lem:array} applies. Conversely, on a wildcard the
encoder sends its intended answer bit, computed from its own
query history. On a forced input it sends the specified bit.
The sink just records the received bits. It can retain the
previous row and the current partial strings with finite labels.
The target checks this bookkeeping against consecutive labels,
including query updates, regardless of whether the row tests
themselves are applied.

\parthead{Step 2. Interval tests for the inputs}
Use the fresh coordinate $a$ from \eqref{eq:raw} at each of the
two sources. On query ticks use the sign reading and ordinary
delayed sign test. On the other ticks read $a+\xi$ using the
thresholds $-1/2,1/2$, with the middle region denoting $*$.
These readings can be included together in the fixed sensor
alphabet. In addition to \eqref{eq:raw} use, with $m=4L$ and
$K'=100(m+1)$, the delays
\begin{equation}\label{eq:probe}
  b_1^+=K'a+a^2/64+w_1,\qquad
  b_{j+1}^+=b_j+w_{j+1}\ (j<m),\qquad
                       |b_j|\le4K'+10j .
\end{equation}
In the state after a bit tick require one for $b_1>3K'/4$
and zero for $b_1<-3K'/4$. At a row test require the relevant
triple conditions if all corresponding bit delays on both edges
satisfy $|b_j|<K'/4$. The complement of each trigger is a union
of closed intervals. The indices refer to the time elapsed since
each bit, with $j=1$ for the just completed tick. The bound $4L$
also covers the case of rows starting $2L$ ticks apart used below.

On the forced trials take $a=-1,0,1$ with zero delay and
measurement errors. All asserted implications then hold with
their intended triggers. For the converse allow radius $3/2$.
A reading other than $+$ implies $a\le0.6$, and one other than
$-$ implies $a\ge-0.6$. Hence an incorrectly triggered forced
bit is excluded with more than unit slack. For every nonwildcard
reading $|a|\ge0.4$, so its corresponding delay satisfies
\[
              |b_j|\ge0.4K'-1/4-1.5m>K'/4+1.
\]
Thus wherever a triple test could be active within the unit
cube, the encoders actually sent the desired bits. The delay
boxes have the necessary slack even on the first shift from
arbitrary initial values. A reset interrupts any phase and
erases all partial answer records. A finite phase counter checked
through \eqref{eq:labels} ensures that only post-reset delays are
used. This proves the lemma.
\end{proof}

\begin{proof}[Proof of \tref{thm:arch}\textup{(2)}, common receiver]
We use \lref{lem:anchors} on the specified pair. The other edges
carry the data, with a delay of one row so that we can check each
command before charging for it. We verify the resulting prefix and
window bounds and then account for the product tests.

\emph{Timing.} A checked phase field keeps the command at the first
source fixed throughout the row. Consecutive labels also record and
check the preceding logical command. We perform all checks requiring
a complete triple on the last tick of the row. A reset can interrupt
any phase and costs one bit on each edge.

Index the logical commands after a reset by $n=0,1,\ldots$.
On the remaining edges let $d_n$ be the vector of minimum demands
and $p_n$ the assignment in \eqref{eq:prefix}. During the $L$ ticks
of row zero the demand is $\one$. We pay $d_n$ on each of the $L$
ticks spent checking row $n+1$, with fresh data at every tick.
Consecutive labels enforce this delay. Thus a demand can decrease
only after the corresponding command has passed its check.

\emph{Prefixes.} We count the reset tick and row zero separately
at $\one$ per tick, even if row zero is interrupted. When row zero
ends, its command has been checked but no tick has yet paid $d_0$.
Starting with the \emph{next} tick, consider a prefix of $kL+j$
ticks before the next reset, where $0\le j<L$. Put
$S_k=\sum_{i<k}d_i$ and $P_k=\sum_{i<k}p_i$. The minimum cost
over just these ticks is
\[
 \begin{cases}
 L S_k, & j=0,\\
 L S_k+j d_k=(L-j)S_k+jS_{k+1}, &0<j<L .
 \end{cases}
\]
When $j=0$ we need no information about $d_k$. When $j>0$ row $k$
has already passed its check. The coefficients of the two prefix
sums are nonnegative, so $S_i\ge P_i$ from \eqref{eq:prefix}
gives the same lower bounds with $P$ in place of $S$. This amounts
to repeating each assignment for $L$ ticks. Extra alphabet capacity
can only increase the actual cost.

\emph{Windows and extraction.} The reset excess in
\eqref{eq:resets} is unchanged. In the limit of \crefsec{sec:reset},
each interval of $n$ logical payments occurs as $Ln$ aligned ticks
in a sufficiently long run. A physical window bound $N$ therefore
gives the logical bound $\ceil{N(k)/L}$ at precision $2^{-k}$.
Conversely, in a single run at minimum cost, a window contains at
most $2L$ ticks in partial payment blocks besides the fixed startup.
This bounded error preserves computable moduli.

In \crefsec{sec:separation} we count a row of a unary choice only
when its \emph{payment} is complete, even if the choice itself is
unfinished. Every completed choice in the limit occurs together
with all its payments in a longer original prefix. Thus the same
bound computable in $\halt$ applies.

\emph{Product tests.} The choice in \crefsec{sec:joint} stays
fixed throughout each row and until reset. Initialization, loading
and product tests in \lref{lem:machine} occur at row ends, with
positive scalar waiting updates between them. In particular, the
first test of a proposed period precedes its first payment. For
a proposal at distance $d(s)>0$ write $T=C(s,M)(m+1)^a$ for
\eqref{eq:reject}.
At most $LT$ ticks can pay for that period, even allowing a
partial last payment. In \pref{prop:fast} the $D$ full-cost
preparation outputs give $LD$ payment ticks before any such
charge. Their surplus relative to $b$ covers the deficit relative
to $s+d(s)\one$, since $LD(1-\beta)\ge LB(s,M)\ge Ld(s)T$.
For $d(s)=0$ there is no deficit.
Only a finite phase and one delayed command have been added to
the implementations in \tref{thm:range}.
\end{proof}

\subsection{Pricing every edge of the graph}\label{sec:allpriced}
We now use the same two incoming links for verification and data.
In the first half of a frame every edge operates at full load.
Only after verification can the alphabet size decrease. In
Figure~\ref{fig:price} the two edges entering $D_1$ carry the
queries, and $e_{ij}$ runs from $S_i$ to $D_j$. Each data slot
requires a fresh bit at every tick. A slot marked \emph{singleton}
requires no bit, though the calendar may provide extra capacity.

\begin{figure}
\centering
\begin{tikzpicture}[>=Stealth,thick,x=1cm,y=1cm,
 dot/.style={circle,draw,minimum size=7mm,inner sep=1pt},
 query/.style={->,draw=blue!72!black},every node/.style={font=\small}]
 \node[dot] (a) at (0,1.4) {$S_1$};
 \node[dot] (b) at (0,0) {$S_2$};
 \node[dot] (c) at (2.8,1.4) {$D_1$};
 \node[dot] (d) at (2.8,0) {$D_2$};
 \draw[->] (b) -- (d);
 \draw[->] (a) -- (d);
 \draw[query] (a) -- (c);
 \draw[query] (b) -- (c);
 \node at (6.1,2.18) {$L$ ticks};
 \node at (8.65,2.18) {$L$ ticks};
 \foreach \row/\edge/\kind/\out in {
     0/11/query/1,1/21/query/0,2/12/data/0,3/22/data/1} {
   \pgfmathsetmacro\yy{1.88-.58*\row}
   \node at (4.31,\yy-.29) {$e_{\edge}$};
   \ifnum\row<2
    \fill[blue!12] (4.85,\yy) rectangle (7.35,\yy-.58);
   \else
    \fill[black!5] (4.85,\yy) rectangle (7.35,\yy-.58);
   \fi
   \draw (4.85,\yy) rectangle (7.35,\yy-.58);
   \node at (6.10,\yy-.29) {\kind};
   \ifnum\out=1
    \fill[teal!18] (7.35,\yy) rectangle (9.95,\yy-.58);
    \node at (8.65,\yy-.29) {data};
   \else
    \node at (8.65,\yy-.29) {singleton};
   \fi
   \draw (7.35,\yy) rectangle (9.95,\yy-.58);
 }
\end{tikzpicture}
\caption{Minimum demands in a frame with $d_{11}=d_{22}=1$ and $d_{12}=d_{21}=0$.}
\label{fig:price}
\end{figure}

\begin{proof}[Proof of \tref{thm:arch}\textup{(3)}]
We first compute the cost of a frame, including any interrupted
frame. We then bound the deficit of an incorrect proposal and
transfer the window bounds and the closure to the new rates.

\parthead{Step 1. Complete and interrupted frames}
We allocate $2L$ ticks to each logical command. In the first $L$
ticks we perform the test of \lref{lem:anchors}, requiring an
independent fresh bit on every remaining edge at each tick.
During the next $L$ ticks a verified output $d_e=1$ requires a fresh
bit on edge $e$ at every tick. For $d_e=0$ the minimum alphabet
size is one. Our protocol uses precisely these minima on all edges,
including the two query edges. A reset requires one bit per edge
and may interrupt either half.

Consecutive labels as in \eqref{eq:labels} retain the command and
finite answers until the next query. The probes in \eqref{eq:probe}
retain the inputs for the wildcard test across the longer row
spacing. Even if the calendar allows extra letters during data
transmission, we can fix the entire past when applying the
forced-input argument at the next query bit.

Write $\Phi(x)=(\one+x)/2$. A complete frame costs at least
$2L\Phi(d)$, and the intended protocol attains this bound.
In an initial part of $j$ ticks the minimum coordinate cost is
\begin{equation}\label{eq:frame}
            \min(j,L)+(j-L)_+d_e\ \ge\ j\Phi(d_e)
                         \qquad(0\le j\le2L).
\end{equation}
With $S_k,P_k$ as in \crefsec{sec:merge}, the minimum cost of
$k$ complete frames after a reset is $L(k\one+S_k)$. Suppose
we see $j$ more ticks. If $0\le j<L$, we add $j\one$ without
using the unverified command. If $L\le j\le2L$, the command has
passed its check and \eqref{eq:frame} gives the lower bound
\[
 (2L-j)\frac{k\one+S_k}{2}
     + j\frac{(k+1)\one+S_{k+1}}{2}.
\]
By \eqref{eq:prefix} we may replace $S$ by $P$ in both lower
bounds. We have thus assigned $\Phi(p_i)$ per tick of each verified
frame and $\one$ per tick of a final unfinished checking half.
Each reset still costs $\one$. Relative to $\Phi(R)$ the excess
at the support \eqref{eq:normal} is half its previous value, hence
at least $(1-h)/2$ per reset. With no generator, no verified
command reduces any demand.

\parthead{Step 2. The cost of a rejected proposal}
The product updates of \lref{lem:machine} occur at the ends of the
checking halves, with positive scalar waiting updates between them.
The first test of a proposed period thus precedes its first data
half. If $d(s)>0$, at most $T$ frames can reach this payment phase,
where $T$ is the test bound \eqref{eq:reject}. Relative to $\Phi(b)$
the $D$ preceding full-cost frames of \pref{prop:fast} contribute
a surplus of at least $2LD(1-\beta)/2$ per edge. Relative to
$\Phi(s+d(s)\one)$ the deficit is at most $2LTd(s)/2$, by the
interpolation in Step~1 and the prefix bound for $W_s$. Since
$D(1-\beta)\ge d(s)T$, the surplus covers the deficit even if the
last frame is interrupted. For $d(s)=0$ the prefix bound alone
suffices.

\parthead{Step 3. Window bounds}
At a boundary we extract a limit of complete frames from arbitrarily
long runs. Each interval of $n$ logical commands occurs in the
original word as $2Ln$ ticks. An average cost of at most
$\Phi(R)+2^{-k-1}\one$ on these ticks bounds the average logical
demand by $R+2^{-k}\one$, since inverting $\Phi$ doubles the error.
Thus a physical modulus $N$ gives the logical modulus
$\ceil{N(k+1)/(2L)}$. Conversely, in a single verified execution
the two incomplete end frames cost at most $4L$ extra bits per edge.
The fixed scale and this computable error bound preserve all the
upper constructions, including type $\D$. For the upper inclusion
on the boundary we apply Sections~\ref{sec:reset} and
\ref{sec:separation} to the extracted logical runs, counting only
complete frames for the unary choices.

\parthead{Step 4. Closure}
Suppose $K_\tau\ne\varnothing$. By the physical prefix bounds, every
successful finite table at specification $\tau$ has mean in the
closed convex upper set $\Phi(K_\tau)$. Hence the ambient closure
is contained in this set by \eqref{eq:closure}. Conversely, the
strict periods of \crefsec{sec:joint}\textup{(1)} approximate each
transformed generator from above. If $K_\tau$ is empty, the full
load excludes the entire box. In either case
\[
 \Phi(I)\cap\cl\Reg_\tau^\X=\Phi(I\cap K_\tau).
\]
Without the product test, the finite delay chains still forget
their initial values in bounded time. We extend the weighted
norm estimate of \lref{lem:machine} to these chains by assigning
successively smaller positive weights to their coordinates.
\end{proof}

For the graph with two sources and two sinks in \eqref{eq:line}
we use the two edges entering the first sink for queries.
The four rates $\Phi(x(t))$ in \eqref{eq:featured} have row and
column sums $3/2$, with no auxiliary edge. The five reductions and
the non-Borel section of \crefsec{sec:hardness} are preserved by
\eqref{eq:featured}. This proves the rate assertions of
\tref{thm:levels}.

For \pref{prop:nonselection}, the source issuing the commands still
has no inputs. We test persistence on complete frames after a reset.
This condition is Borel, and by \eqref{eq:frame} we recover the same
limiting runs. In the forward direction each physical table entry
uses only a finite portion of the logical execution. The common
radius remains $3/2$. For the reserve row alone we still obtain
all the lower bounds with bounded plant memory, with a bound
depending on the finite code for a triple.

\section{A dichotomy for directed communication graphs}\label{sec:dichotomy}

The two-edge graph with one sender and two receivers presents a
problem left open by the count in \crefsec{sec:fanout}. At a rate
below peak, a spare transmission may tell one receiver what the
other was asked. Even a link of rate zero elsewhere in the graph
can carry such information infinitely often. We show that it
suffices to find arbitrarily long intervals on which no spare
transmission occurs. To use such an interval, a verification must
be able to start at \emph{any} position in it, after an arbitrary
earlier exchange of information.

\begin{mainthm}\label{thm:graph}
Fix a finite directed graph with at least one edge and at most one
edge per ordered pair. Loops and opposite edges are allowed.
Consider binary peaks, rational budgets and a disturbance reserve,
with the plant data of \crefsec{sec:model} as input.
\begin{enumerate}
\item If no two edges share an endpoint, the four regions agree
on rational vectors. The common membership problem is
$\sig{1}$-complete.
\item If two edges share an endpoint, membership for
$\A,\C,\D,\Sfin$ is respectively $\siga$-, $\sig{4}$-,
$\sig{3}$- and $\sig{1}$-complete. The lower bounds hold at
one fixed vector, equal to $3/4$ on two incident edges and zero
elsewhere.
\end{enumerate}
\end{mainthm}

Here sharing an endpoint includes one edge entering a vertex and
another leaving it. The distinction concerns what may occur as
the plant varies. On a particular plant a new link need never be
used. With no edges at all the successful first-tick test decides
feasibility by repetition, including the choice of a larger radius
by real quantifier elimination.

A test that starts far into an execution may have no access to
the original choices. We therefore encode the choices in a word
so that an unbounded integer choice would produce a persistent
bias of one sign on arbitrarily long subintervals.

\subsection{Encoding a path by uniform balance}\label{sec:balance}
A factor of a word on $\{-1,1\}$ is a contiguous subword.
Its discrepancy is the absolute value of its sum. We call an
infinite word \emph{uniformly balanced about zero} if the
supremum of the discrepancies of its length-$n$ factors is $o(n)$.
We use decidable prefix-closed trees $T$ of finite strings of
positive integers, containing the empty string.

\begin{lemma}\label{lem:basefive}
Uniformly from $T$ one can construct a decidable test on nonempty
finite sign words with these properties.
\begin{enumerate}
\item If all finite factors of a word uniformly balanced about zero
pass, then $T$ has an infinite path.
\item A path gives such a word. From a computable path one obtains
a computable word and a computable length bound for discrepancy
divided by length to be at most $2^{-k}$.
\item A node of length $n$ gives effectively a word $w^{(n)}$
of length $n$ all of whose nonempty factors pass. If these nodes
converge coordinatewise to a path, then for every $\epsilon>0$
there exist $n_0,l_0$ such that for every $n\ge n_0$ and every
interval $J\subseteq[0,n)$,
\[
       |J|\ge l_0\quad\Longrightarrow\quad
       \left|\sum_{t\in J}w^{(n)}_t\right|\le\epsilon |J|.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
We describe the test. At positions $t=0,1,\ldots$ read the digits
of $t$ in base five from least to most significant. Level $i$
consists of those positions whose first $i$ digits are $4$ and
whose next digit differs from $4$. In each group of $5^{i+1}$
successive positions starting at a multiple of $5^{i+1}$, there
are four level-$i$ positions. For digits $0,1,2,3$, their signs
in order are
\begin{equation}\label{eq:five}
                   \sigma,\quad\sigma,\quad+1,\quad-1 .
\end{equation}
The position with digit $4$ and the same $i$ lower digits is
reserved for higher levels. For a positive integer $m_i$, the
successive group signs $\sigma$ at level $i$ repeat $m_i$ pluses
followed by $m_i$ minuses. Each level can have its own phase.
For example, at level zero with $m_0=1$ and initial sign $+$,
the first two groups are $(+,+,+,-,\circ)$ and
$(-,-,+,-,\circ)$, where $\circ$ is filled at a higher level.

For a word of length $n$ we try every offset modulo $5^n$ for its
first position and assign consecutive integers to the rest. We
inspect only levels $0,\ldots,n-1$, leaving positions assigned to
higher levels free. At each inspected level we choose either
$m_i\in\{1,\ldots,n\}$ and a phase, or the symbol $*$. In the
latter case we allow at most one change of group sign among all
groups meeting the word at that level. In both cases we check the
prescribed signs at the positions present.

The string of integers preceding the first $*$ must belong to $T$.
If there is no $*$ we test all $n$ integers. The word passes if
some choice in this finite search succeeds.

\par\noindent\textup{(1)} For each successive prefix choose a
representation that passes the test. We show by induction on $i$
that eventually the first $i+1$ parameters are finite and uniformly
bounded. Assume the assertion for levels below $i$, with no
assumption needed at $i=0$.

If $*$ occurs infinitely often at level $i$, or if $m_i$ is
unbounded, we can find arbitrarily many consecutive whole groups
with the same sign at this level. Indeed, the number of whole
groups tends to infinity. Along a subsequence either there is at
most one change or successive changes are separated by
$m_i\to\infty$ groups.

On $a$ such groups the contribution of level $i$ is $\pm2a$,
and the deeper positions can cancel at most $a$. Each earlier
level $j$ contributes at most $2m_j+8$ in absolute value by
periodicity on whole groups and the two partial end groups.
By induction the total from these earlier levels is bounded
independently of $a$. The discrepancy on an interval of length
$a5^{i+1}$ is therefore at least $a-O(1)$, contradicting uniform
balance. We can now take a diagonal subsequence. The stabilized
integers form a path since each of their initial strings was tested.

\par\noindent\textup{(2)} We use the path entries $m_i$ in
\eqref{eq:five}, starting all phases at zero. For a factor of
length $n$, reducing the offset preserves the positions at every
inspected level and changes the phases only by whole groups. We can
replace each $m_i>n$ by $*$ since at most one change is visible.
Thus every factor passes. For every $H$ and factor of length $l$,
\begin{equation}\label{eq:discrep}
       \left|\sum_{t\text{ in the factor}}w_t\right|
          \le \sum_{i<H}(2m_i+8)+l5^{-H}+1 ,
\end{equation}
where $w_t$ denotes the sign at position $t$. The last two terms
bound the number of positions still free after level $H-1$.
We first choose $H$ to control the coefficient of $l$, then take
$l$ large enough to absorb the fixed sum and the final unit.
Both choices are effective for a computable path.

\par\noindent\textup{(3)} For a node of length $n$ we use its
entries through level $n-1$ and keep positions $0,\ldots,n-1$.
None is delegated to a higher level. The test on each factor
inspects only as many levels as the length of that factor, so the
same argument applies. For a chosen $H$, coordinatewise convergence
ensures that the finite sum in \eqref{eq:discrep} stabilizes for
all $n\ge n_0$ with $n_0$ sufficiently large. We can then choose
one length threshold $l_0$ for all these $n$.
\end{proof}

\subsection{Starting a test inside a transmission interval}\label{sec:inside}
Take two incident edges $e_1,e_2$ with distinct heads. Up to
interchange they have a common tail or form a directed walk of
length two. In either case one vertex can compare the two current
queries. At a common tail it has both raw inputs. At the middle of
a walk it has the first query as an action report and the second
as a raw input. This observation uses the plant at the vertex,
even though its sensor and its controller have separate memories.

\begin{construction}\label{con:inside}
Given the finite-word test in \lref{lem:basefive}, put
$R_{e_1}=R_{e_2}=3/4$ and all other budgets equal to zero.
Use the following requirements at the two heads.
\begin{enumerate}
\item At every tick they must report identical commands. A reset
is allowed at any tick and required initially. Between resets
commands form successive frames of four ticks, with a possible
incomplete last frame. A frame specifies a sign $w$ at its first
tick and retains it for all four ticks. The phase and sign are
checked by successive labels. On a reset both edges must report
a fresh bit. Within a frame the required bits are as follows.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Tick & 1 & 2 & 3 & 4\\
\midrule
$e_1$ & start & marker & if $w=+1$ & if $w=+1$\\
$e_2$ & start & marker & if $w=-1$ & if $w=-1$\\
\bottomrule
\end{tabular}
\end{center}
Every entry that calls for a bit uses the same fresh sign coordinate
for that edge as on a reset. Write $y_1,y_2$ for the two
measured signs. At a common tail there is one sensor. It reads
$(y_1,y_2)$ and may use the full history of both signs through
the present tick for every outgoing letter. It can reconstruct
all its past sends. For distinct tails on a walk $u\to v\to w$,
the sensor at $u$ reads $y_1$ and the sensor at $v$ reads $y_2$.
The report of $y_1$ is an action at $v$, unavailable to its
sensor. These rules apply also to loops and opposite edges.
All other sensors have constant readings.
\item A start bit of one asks its receiver to begin a new array.
When both start bits are one, enable the comparison with a new
row zero. When just one is one, disable comparison. When both are
zero retain the previous status. Reset disables comparison.
The marker bits are the streams used in \eqref{eq:marker}, starting
in the frame of the new row zero itself. While comparison is
enabled require the array tests of \crefsec{sec:array} at tick two.
A receiver uses its own most recent start since reset. Thus when
comparison is enabled the origins used by the two receivers agree.
\item The array program reads the signs $w$ starting in its own
row zero. The last cell of each row, including the first row,
records that row's sign at birth on a read-only track, retained
under the vertical updates. Work cells are initialized as before.
The head tests the prefixes of lengths $1,2,\ldots$ in order
by \lref{lem:basefive}. It moves at most every other row and so
can read the symbols it needs after they have been written.
It can wait for an extra cell before reading if necessary.
Rejection is a forbidden head state. Every failed test is thus
detected in finite time on an uninterrupted infinite array.
No command from a preceding computation is needed.
\end{enumerate}
\end{construction}

In the physical realization of Construction~\ref{con:inside} the
local updates compare the queries. We use \eqref{eq:raw} and
\eqref{eq:labels} to test signs and labels. One receiver starts with the dummy label.
At both heads the action labels retain the last completed answers
between reports and, when needed, the preceding row sign. We check
them against the preceding labels. A reset clears the records.
At tick two the comparison state includes the enabled and initial-row
flags and the marker automaton. Otherwise it records a pending
initialization or stays unchanged.

We implement the automaton at the common vertex by \eqref{eq:soft}.
A receiver knows the phase from its command. At a common tail
that is not a receiver, the controller gets a copy of the command
which must agree with both reports.

At the middle of a walk we use the exact bit reported by
the action and the raw coordinate for the other input. At a common
tail we use both raw coordinates. Simultaneous starts initialize the
state via the minimum of the two start indicators. A mismatch disables
comparison. Neither transition depends on the preceding state.
The Bernstein approximation and the bounds $0.035,0.965$
from \crefsec{sec:fanout} apply even to command-dependent transitions.
Without an input update we use only the state indicators. The target
tests the new state at threshold $1/2$. Thus active comparisons
are mandatory on forced sign trials. With honest reports at radius
$3/2$ no false comparison is active in the depth-one cube. All maps
and tests have the required rational descriptions.

Both receivers may have inputs, but they must agree on the
\emph{choice} of the frame sign $w$. We use this agreement below.

\begin{lemma}\label{lem:clean}
If the budgets in Construction~\ref{con:inside} are feasible even
at radius one, there is an infinite sign word uniformly balanced
about zero, all of whose finite factors pass the word test.
\end{lemma}

\begin{proof}
We first locate intervals where both receivers see only their own
required bits. We then start an array at an arbitrary frame of
such an interval.

\parthead{Step 1. Counting the extra transmissions}
We start with the dummy label, fresh signs $\pm1$, zero measurement
error and zero disturbances elsewhere. All sign sequences are
possible. Fix one such trial. The preceding phase determines the
bits required if the frame continues. A reset also requires those
bits. Varying one such bit cannot affect any other message to its
receiver, since sends are simultaneous and no ordered pair repeats.
Thus each mandatory edge needs two letters. Both are mandatory at
the first tick.

Every reset costs at least two across the graph. Only a reset in
place of tick three or four needs checking. At total cost one the
other receiver would have only singleton inputs. Varying its fresh
bit could change neither its reset decision nor its report, yet
the report must give that bit.

A nonreset tick is \emph{exact} if only the mandatory alphabets
are nonsingletons. Each prefix of $2,2,1,1$ has mean at least
$3/2$. In the first $n$ ticks let $a_n$ count resets and $b_n$
count inexact nonreset ticks. Summing over frame prefixes gives
\begin{equation}\label{eq:lost}
        \tfrac12 a_n+b_n\le
        \sum_{t<n}\sum_e c_e(t)-\tfrac32 n=o(n).
\end{equation}
The upper limit after division by $n$ is at most zero by the
budgets. There are arbitrarily long consecutive exact frames,
since otherwise a reset or an extra use would occur with bounded
gaps.

\parthead{Step 2. Independence within an interval}
We fix the entire history up to a string of exact frames, including
all earlier sends, and vary both streams of fresh signs within the
string. At a common tail the encoder still sees both streams. We
prove by induction that the commands stay fixed and each receiver's
transcript depends only on its own mandatory signs since the start
of the string.

Given the preceding commands, each currently mandatory bit must be
reported even if the receivers choose a reset. The calendar stays
fixed. A receiver with only singleton inputs acquires no new
dependence. At a receiver required to report a bit, fix its earlier
transcript. Both values of the new bit are possible. Only one
incoming edge has two letters, so there are just two possible
message tuples. The sets giving the two reports are nonempty and
disjoint. Each is therefore a singleton. Thus the earlier transcript
and the required sign determine the current tuple even as the other
stream varies.

The two receivers must report the same command for every pair of
independent streams. A function of one stream equal everywhere to
a function of the other is constant. Hence the command agrees with
the one on the fixed trial, completing the induction. A required
copy at a third vertex must agree as well.

\parthead{Step 3. Extracting the sign word}
Along a sequence of longer and longer strings we pass to a limit
in which every finite prefix of frame signs stabilizes. In any
one string we can set both start bits to one at a chosen frame,
use no further starts and vary the markers independently. By
Step~2 and \lref{lem:array}, every row that fits after this start
is correct. If a factor of the limiting word failed a test, the
failure would be detected within a fixed finite number of frames
from its first position. The entire segment occurs in a sufficiently
long string, a contradiction.

A consecutive sequence of $l$ complete exact frames with signs
$w_t$ costs $3l+\sum w_t$ and $3l-\sum w_t$ on the respective
edges. Each finite segment of the limit occurs as such a sequence.
The two uniform rate bounds on intervals of length $4l$ imply
$\left|\sum w_t\right|=o(l)$ uniformly in the segment. This gives
the required word.
\end{proof}

\subsection{Which trees have sufficiently effective witnesses?}\label{sec:witness}
The converse construction uses a path for arbitrary protocols
and for protocols with a computable modulus. For type $\C$
it uses finite approximations to a path. At the beginning of
each approximation a reset discards all unfinished tests.

\begin{proof}[Proof of \tref{thm:graph}]
\textup{(1)} This is \tref{thm:arch}\textup{(1)}.

\par\noindent\textup{(2)} The upper bounds are those in
\crefsec{sec:hardness}. Choose a weak component with at least two
edges. We distinguish two cases.

\parthead{Case 1. There are two incident edges with distinct heads}
By Construction~\ref{con:inside}, \lref{lem:clean} and
\lref{lem:basefive}\textup{(1)}, feasibility implies that $T$ has
a path, regardless of protocol type.

\emph{Arbitrary protocols.} Conversely, given a path, we prescribe
the frame signs of \lref{lem:basefive}\textup{(2)} with just one
initial reset. The sensors transmit their required bits. Each
receiver knows its own start and marker history and can compute
the row for its most recent start from the prescribed signs.
Whenever comparison is enabled, the two answers describe the same
computation. Every factor passes, so no failure is detected.
The bounds $0.035$ and $0.965$ in the physical realization of
Construction~\ref{con:inside} give a reserve. For the rates we use
the count in Step~3 of \lref{lem:clean}, allowing at most two
incomplete end frames. This proves $\siga$-hardness by the tree
representation in \crefsec{sec:descriptions}, with natural numbers
shifted up by one.

\emph{Computable window bounds.} For $\D$ we reduce a complete predicate
$\exists j\ \forall l\ \exists m\ P(n,j,l,m)$ with $P$ decidable.
A nonempty node records $j$ followed by a witness $m$ for each
successive $l$ starting at zero, again adding one to each entry.
If the predicate holds, a fixed correct $j$ gives a computable
path by successive searches. All maps in the construction are
computable on formal histories, with fixed default actions whenever
a history is inconsistent. Equation~\eqref{eq:discrep} gives a
computable modulus. Indeed, if $l$ whole frames are in a window
of length $p$, then $p-4l\le7$ including a possible initial reset.
The cost on either edge is at most $3l$ plus the bound in
\eqref{eq:discrep} and seven. One chooses $H$ and then $p$ large
enough for the excess divided by $p$ to be at most $2^{-k}$.

\emph{Computable protocols.} For $\C$ we use a complete predicate
\[
       \exists j\ \forall l\ \exists m\ \forall k\ P(n,j,l,m,k).
\]
In a node of length $a$ we check the recorded witnesses only
through $k\le a$. These conditions are prefix-closed, and a path
gives genuine witnesses. Given a correct $j$, for each $a\ge1$
and each required $l$ we take the least $m$ passing these finite
checks. This gives a computable sequence of nodes. At every fixed
coordinate the entries stabilize at the least true witness because
each smaller candidate fails a finite test.

We use the length-$a$ word of \lref{lem:basefive}\textup{(3)}
as a block of $a$ frames preceded by one reset. Every test completed
before the next reset concerns a factor of this block and therefore
passes. The devices compute the blocks independently from time.

To bound averages across resets we use the uniform estimate in
\lref{lem:basefive}\textup{(3)}. Given $\epsilon>0$, we choose
$H$ and discard finitely many blocks so that any $l$ consecutive
whole frames within a remaining block have discrepancy at most
$C_H+\epsilon l$, with $C_H$ fixed by \eqref{eq:discrep}.
Beyond block $a_0$ a window of $p$ ticks meets at most
$p/(4a_0)+2$ blocks. Its excess is at most
\[
       \epsilon p + (C_H+9)\big(p/(4a_0)+2\big)
\]
apart from a fixed initial cost. Let $p$, then $a_0$, tend to
infinity and finally decrease $\epsilon$ to zero. This proves the
$\sig{4}$ lower bound without requiring a computable stabilization
time for the entries.

\emph{Finite machines.} For $\Sfin$ we use the one-edge reduction
of \crefsec{sec:loop} on the first selected edge, ignoring all
other links. The
nonhalting trials still require a bit there at every tick. Indeed
every other incoming letter at its head originates at a different
sensor, which we give constant readings. The successful finite
protocol has rate zero. Thus the same fixed vector gives the
$\sig{1}$ lower bound.

\parthead{Case 2. All incident pairs in the component have the same head}
By connectivity all edges of the component enter one vertex.
Choose two, with the first from a different vertex. That first
source has no incoming edge. Use the construction for
\tref{thm:arch}\textup{(3)} on this pair. If the second edge
is a loop, its sensor reads only its own independent fresh
coordinates, and its controller receives the messages at the
common head. Hence the forced-input proof in \lref{lem:anchors}
still applies. The product of the sensor and controller coordinates
at the vertex implements the same updates. Give every further
source constant readings. Any additional incoming letters are
fixed functions of time and can be held fixed in the comparison.
No edge outside this pair is needed.

In the inverse coordinates take rational $1/2<h<\beta<1$,
$z=(1/2,1/2)$ and $K=\cyl z$. The tested budget is $\Phi(z)$.
For each complexity lower bound include $I\cap\intt K$ in all
four regions. Include $I\cap K$ in each larger type and leave
each smaller type at the interior. In the type under test add
$I\cap K$ exactly for positive instances. This choice satisfies
the range conditions effectively. For $\A$ use the analytic
predicate, for $\C$ add the offsets \eqref{eq:offset} to $z$,
for $\D$ use one copy of $z$ per first witness with $\pio{2}$
eligibility, and for $\Sfin$ enumerate $z$ on acceptance.
Thus the four reductions hold on this graph as well.
\end{proof}

\section{A sharp threshold for hard burst bounds}\label{sec:burst}

A long-window rate allows the cumulative excess to grow without
bound. For instance, suppose the cost is one at positive square
times and zero elsewhere. The rate is zero because an interval of
length $n$ contains at most $\sqrt n+1$ squares. Yet the total cost
is unbounded, and no finite interval starting at a square has mean
zero. Thus \eqref{eq:window} also differs from requiring a bounded
wait for a compensating prefix at every position
\cite[preprint, Section~4.1, p.~8]{CDRR}. We now impose on the
alphabet costs the affine constraint familiar from network calculus
\cite[Section~1.2]{LBT},
\begin{equation}\label{eq:bucket}
            \sum_{t\in J}c_e(t)\le |J|R_e+B
        \qquad(e\in E,\ J\text{ any nonempty finite interval}).
\end{equation}
Token bucket constraints have also been used in predictive control
\cite{JWA}. We distinguish a fixed $B\ge0$ from existence of a finite
common $B$. For a fixed bound we allow any rational linear
combination of logarithms of positive integers, specified by
that expression. This includes rational numbers and the threshold
itself. Comparisons of such expressions reduce to comparisons of
integer products by clearing denominators and exponentiating.
Use a common alphabet peak $P\ge2$, and set
\begin{equation}\label{eq:gap}
            g=\log_2 P-\log_2(P-1).
\end{equation}
This is the smallest positive difference of two alphabet costs.

\begin{mainthm}\label{thm:burst}
For the plant and information pattern of \crefsec{sec:model} with
\eqref{eq:bucket}, the following assertions hold.
\begin{enumerate}
\item For $0\le B<g$ and a fixed plant, each of the eight regions
is a finite union of closed upper orthants. Each base coordinate
is a rational linear combination of $B$ and logarithms of integers
at most $P$. Rational membership is decidable for each fixed
plant. At $B=0$ the bases can be found uniformly from the plant.
For each fixed $0<B<g$ no such uniform algorithm exists.
\item For every fixed $B\ge g$ the rational membership problems
have the complete levels in the first two rows below. The last two
rows hold when a finite $B$ may be chosen.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Specification & $\A$ & $\C=\D$ & $\Sfin$\\
\midrule
Fixed $B$, radius one & $\pio{1}$ & $\sig{3}$ & $\sig{2}$\\
Fixed $B$, with reserve & $\sig{2}$ & $\sig{3}$ & $\sig{1}$\\
Some finite $B$, radius one & $\sig{2}$ & $\sig{3}$ & $\sig{2}$\\
Some finite $B$, with reserve & $\sig{2}$ & $\sig{3}$ & $\sig{1}$\\
\bottomrule
\end{tabular}
\end{center}
For the two fixed-$B$ rows one plant per pair $(P,B)$ suffices,
varying just four rational budgets with constant row and column
sums. One fixed plant also suffices for the last two rows.
\item If the plant is input, the two fixed-$B$ rows hold for
every such $B>0$, even with binary alphabets. For $B=0$
there is a uniform decision procedure.
\end{enumerate}
\end{mainthm}

We first prove the finite-basis assertion. The obstruction to a
decreasing sequence of minimum rates is a missing arc on a circle.
At the threshold the arc disappears.

\subsection{Minimum rates of single words}\label{sec:wellorder}
For a finite or infinite word $w$ over a finite nonnegative cost
alphabet, its least allowed rate is
\begin{equation}\label{eq:rword}
         r(w)=\max\left(0,\sup_{J\subset w}
                       \frac{\sum_{t\in J}w_t-B}{|J|}\right).
\end{equation}
Only nonempty consecutive subwords are used. In the following proof
$g$ can be the minimum gap of any finite alphabet of at least two
different costs.

\begin{proof}[Proof of \tref{thm:burst}\textup{(1)}]
We first handle the zero bound. For $0<B<g$ we prove that the
possible scalar minima are well ordered and then pass to vectors.

\emph{Zero bound.} When $B=0$ only the maximum letter matters.
We enumerate the first-tick tables and test safety, quantifying
existentially over $r>1$ for a reserve. Since every successful
table can be repeated from all of $Q$, its cost vector is feasible
for all four types. Conversely, every feasible budget dominates one
such vector. We retain the minimal vectors.

\emph{Finite words.} Suppose $0<B<g$ and consider a strictly
decreasing sequence of positive values $r_n$. For each value choose
a maximizing interval of length $l_n$. Then $l_n\to\infty$, since
bounded lengths give only finitely many values. After we subtract
$r_n$ from each letter of this interval the whole sum is $B$.
Every prefix sum lies in $[0,B]$. Indeed, \eqref{eq:rword} bounds
both the prefix sum and the complementary suffix sum above by $B$.
Taking differences of consecutive prefix sums shows that each
original letter lies in $[r_n-B,r_n+B]$. This interval contains
at most two alphabet values since $B<g$.

We pass to a subsequence with the same set of letters. A single
letter $a$ gives $r_n=a-B/l_n$, which cannot decrease to $a$ from
below. For two letters $a>c$ put $G=a-c$ and $h_n=a-r_n$.
We have $0<h_n\le B<G$. Every prefix sum of length $j\le l_n$
is congruent to $jh_n$ modulo $G$. Since $h_n$ increases strictly
to a limit $h$, the closed arc $[0,B]$ on the circle contains
the limit for each fixed $j$. Thus
\begin{equation}\label{eq:arc}
                      jh\bmod G\in[0,B]\qquad(j\ge1).
\end{equation}
If $h/G$ is irrational its positive multiples are dense modulo
one. This follows, for example, by taking an arbitrarily small
nonzero step modulo one from two close fractional parts and
iterating that step in its given direction. If $h/G=p/q$,
then $qh_n$ approaches $pG$ strictly from below, so its residue
exceeds $B$ for large $n$. Both cases contradict the prefix bounds.

\emph{Infinite words.} The minimum rate of an infinite word is
the supremum of the rates of its finite prefixes. Given a strictly
decreasing sequence of such suprema, we could choose for each word
a prefix whose rate exceeds the next supremum. The resulting
finite-word rates would decrease strictly, which we just ruled out.

It remains to describe the possible values of a supremum that is
not attained. Choose prefix rates increasing strictly to it and
again take maximizing intervals of lengths $l_n\to\infty$ with a
common set of letters along a subsequence. For one letter the limit
is that letter. For two letters the prefix sums still lie in
$[0,B]$, so \eqref{eq:arc} again excludes irrational $h/G$. This
time $r_n$ increases, so $h_n=a-r_n$ approaches $h$ from above.
If $h/G=p/q$, the residues of $qh_n$ approach zero from above,
consistently with the arc. The limiting rate is $a-Gp/q$. In
lowest terms we even have $q\le G/(G-B)$, since \eqref{eq:arc}
contains the residue $G(1-1/q)$. For an attained supremum the
required form follows directly from \eqref{eq:rword}.

\emph{Rate vectors.} The scalar values are well ordered. By taking
minima of tails we can extract a nondecreasing subsequence in one
coordinate and repeat for each remaining coordinate. Hence there
is no infinite antichain. Also, every vector dominates a minimal
one, obtained by successively minimizing the coordinates among
vectors below it. Applying this argument to the vectors
\eqref{eq:rword} of all safe protocols of the specified kind gives
a finite set of minimal vectors. For $\D$ we may use $\C$, since
\eqref{eq:bucket} gives $N(k)=\max(1,\ceil{2^kB})$, computable
by the same exact comparisons. For alphabet costs we can compare
each base coordinate with a rational rate by clearing denominators
and comparing integer powers. This proves nonuniform decidability.
\end{proof}

\subsection{Upper bounds and resets}\label{sec:hardupper}
Unlike \eqref{eq:mod}, a fixed \eqref{eq:bucket} is already a test
on each finite prefix, with no modulus to choose.

\begin{proof}[Proof of the upper bounds in \tref{thm:burst}\textup{(2) and (3)}]
\emph{Arbitrary protocols.} At a fixed radius the tree of safe
finite tables satisfying \eqref{eq:bucket} is decidable and finitely
branching. It has an infinite branch exactly when every level is
nonempty, giving $\pio{1}$ for $\A$. For a reserve we first choose
a rational radius, and for an unspecified finite burst constant
we choose an integer. Either choice or both give $\sig{2}$.

\emph{Computable protocols.} For $\C$ we choose a program and check
totality and all finite tests as in \crefsec{sec:necessary}. The
bound $N(k)=\max(1,\ceil{2^k B})$ is computable even when we
hardwire an admissible integer $B$. Hence $\C$ and $\D$ coincide.

\emph{Finite clocks.} A period mean above $R$ in any coordinate
precludes a finite $B$. Otherwise we can shorten a violating
interval by deleting whole periods in the periodic part without
decreasing its excess. It suffices to test the transient and two
periods. The remaining safety tests are those of
\crefsec{sec:necessary}.

\emph{Zero bound.} When $B=0$ we have a per-tick cap. A successful
first table is necessary and sufficient by the argument in
\crefsec{sec:wellorder}.
\end{proof}

There is also a difference in the dependence on real budgets.
For $\A$ under \eqref{eq:bucket}, a Borel selection of protocols
always exists on the feasible set. At a fixed radius and burst
bound the joint relation between budgets and protocol codes
is closed, since any violation occurs on a finite interval.
The projection onto budgets is closed by compactness of the codes.
For a reserve or an unspecified burst constant take the first
successful choice in a countable list as in the upper bound.
Then choose a protocol entry by entry as in \pref{prop:choose}.
The obstruction of \pref{prop:nonselection} thus disappears even
when the finite burst constant is not supplied in advance.
In particular, on the interval $J$ of \pref{prop:nonselection},
uncountably many parameters admit no finite burst bound even at
radius one. Otherwise one could extend the Borel selection to
$J$ by choosing individually at the countably many exceptions.

For the lower bounds we need to prevent arbitrarily many restarts.
Use guard edges from the command source to distinct new sinks.
Low and high on a guard mean minimum alphabet sizes one and two,
respectively. By \eqref{eq:lower}, on every interval $J$,
\[
 \sum_{t\in J}c_e(t)\ \ge\ \sum_{t\in J}\log_2 m_e(\kappa_t).
\]
Thus \eqref{eq:bucket} must hold for the minimum costs.
For sufficiency we use exactly the requested sizes. If $B\ge1$, a single edge with rate zero is
high exactly at resets. There can be at most $\floor B$ resets.
This also gives finitely many resets for any finite $B$ in the
existential version.

If $0<B<1$, use two edges indexed by $k=1,2$, at rational rates
\begin{equation}\label{eq:guard}
 \max\{k/(k+1),\,1-B/k\}<R_k<1-B/(k+1).
\end{equation}
These intervals are nonempty. For the two-valued word of minimum
costs on guard $k$, condition \eqref{eq:bucket} is equivalent to
having at most $k$ consecutive highs. A longer run violates the
bound. Conversely, each allowed run contributes excess at most
$k(1-R_k)<B$, and a single low tick more than offsets this excess.

Both guards are high at a reset. Subsequent nonreset commands
alternate between a high on the second guard alone and a high on
the first alone, starting with the second. A reset immediately
after a high on the first guard would give two consecutive highs
there. A reset after a high on the second alone would have to be
followed by a nonreset command, giving three consecutive highs
on the second. Thus only the initial reset is possible. We can
check this rule on consecutive commands.

\subsection{Selecting an index by four rational rates}\label{sec:select}
How can four rational budgets specify an unbounded index when the
plant never receives the budgets as inputs? The controller chooses
an index. We arrange that only the prescribed index can meet all
four bounds.

Write $a=\log_2P$, $b=\log_2(P-1)$, so $g=a-b$.
Choose rational $T,\alpha$ and computable rational pairs
$(x_j,y_j)$ for $j\in\N$ satisfying
\begin{align}
 2b+5g/4&<T<2b+3g/2,\qquad 0<\alpha<g/16,\label{eq:T}\\
 \alpha 2^{-j-1}&<a-x_j<3\alpha 2^{-j-2},
                         \qquad y_j=T-x_j .\label{eq:xy}
\end{align}
All these open intervals can be searched by rational approximation.
Both coordinates are strictly between $b$ and $a$, and
$x_{j+1}-x_j>\alpha 2^{-j-3}$. Choose dyadics
$q_j^x,q_j^y\in(0,1)$ with
\begin{equation}\label{eq:dyadic}
                0<z_j-b-gq_j^z<\alpha 2^{-j-5}
                             \qquad(z=x,y).
\end{equation}
Let $e\in\N$ now denote the externally specified index of a
budget pair, and $j$ the index chosen by the program. The spacing
implies
\begin{equation}\label{eq:pin}
          (b+gq_j^x,b+gq_j^y)\le(x_e,y_e)
                      \quad\Longleftrightarrow\quad j=e .
\end{equation}
For $j>e$ use the gap to $x_{j-1}$, and for $j<e$ the gap
$y_j-y_{j+1}$. This choice avoids any exact storage of a logarithm.

Use four priced edges in the arrangement of \eqref{eq:line}, now
at diagonal rate $x_e$ and off-diagonal rate $y_e$.
On these four index edges the low and high demands are $P-1$
and $P$ letters, of cost $b$ and $a$. We again bound arbitrary
calendars below by the demands and attain equality in the construction.
After a reset, $j$ successive selection commands have high diagonal
and low off-diagonal demands. A stop ends the selection. The reset,
stop and every preparation command are low on all four edges.
For this selection add a read-only track to the array. The new
cell of row $n$, including row zero, records the current selection
or stop symbol at birth and retains it. This is a finite test at
the last position and at every subsequent vertical update.
The work tracks are still born blank away from zero. Thus the
unary input takes exactly $j$ high ticks, irrespective of how
long it takes the head to read it later.

Since $x_e<a$, selection cannot continue forever. After the stop
the machine computes \eqref{eq:dyadic} deterministically and prepares
a joint period with the specified diagonal and off-diagonal
frequencies, using the floor version of \eqref{eq:ceilword}.
Preparation terminates for every $j$. A bit $d$ in the period
requires minimum cost $b+gd$. The period runs throughout all
subsequent tests, including the time spent making choices. Comparing
its means with the budgets on the final reset-free run gives
\eqref{eq:pin}, hence $j=e$.

Conversely, take $j=e$ and use only the initial reset. Every
interval in the periodic part has excess at most $g$, and every
prefix has nonpositive excess. For $j>0$ the selection ticks
contribute diagonal excess at most $j(a-x_j)<\alpha$ and no positive
off-diagonal excess. An interval crossing into the periodic part
uses only a prefix of it, so its excess cannot exceed that of
its selection ticks. Thus \eqref{eq:bucket} holds even at $B=g$.
By \lref{lem:plant} these alphabet sizes are necessary and
attainable at each tick, including on the extra reset edges.

\subsection{The tests performed during the period}\label{sec:checks}
We give the individual tests so that the distinction between
arbitrary and computable paths, and the role of a reserve, are
explicit. In this construction rejection permits only a reset,
and \crefsec{sec:hardupper} guarantees a final reset.

\begin{proof}[Proof of the lower bounds in \tref{thm:burst}\textup{(2)}]
Use $j=6n+i$ for six alternatives $0\le i\le5$. The integer $n$
indexes an instance of a complete predicate of the indicated class.
In the table of \tref{thm:burst}\textup{(2)} the correspondence
is as follows.
\[
\begin{array}{ccl}
  i & \text{type} &\text{specification}\\
  0 & \A &\text{fixed }B,\ \text{radius one}\\
  1 & \A &\text{fixed }B,\ \text{reserve}\\
  2 & \A &\text{some finite }B,\ \text{both specifications}\\
  3 & \C,\D &\text{all four rows}\\
  4 & \Sfin &\text{radius one, either burst condition}\\
  5 & \Sfin &\text{reserve, either burst condition}
\end{array}
\]
The array program carries out all finite tests. Only $i=4$
activates the product test of \lref{lem:machine}. Outside the
unary choice for $i=1$, the independent coordinate
$s_{\rm ch}\in[-1,9]$ has update $s_{\rm ch}^+=4+w_{\rm ch}$.
The extra edge for $i=2$ requires just one letter outside its
own choice, including on resets.

\parthead{Arbitrary protocols, $i=0,1,2$}
For $i=0$ the computation rejects if machine $n$ halts. This
gives $\pio{1}$ hardness at a prescribed radius. For $i=1,2$ use
a complete $\sig{2}$ predicate $\exists l\ \forall u\ P(n,l,u)$
with decidable $P$. The program chooses $l$ in unary and checks
successive $u$, rejecting on failure.

For $i=1$ the command source uses
$s_{\rm ch}^+=1+s_{\rm ch}/2+w_{\rm ch}$ throughout the unary
choice, including any intervening calculation. If the choice
were endless at radius $r>1$, taking $w_{\rm ch}=-r$ would drive
$s_{\rm ch}$ towards $2(1-r)<0$, contrary to depth one. For any finite choice
the worst lower value at radius one is positive throughout
the choice, and the upper values are at most five. A sufficiently
small increase of the radius still works. This gives the fixed-$B$
lower bound with a reserve.

For $i=2$ we require two letters on the extra rate-zero edge
throughout the choice. A finite $B$ precludes an endless choice,
and any finite successful choice fits some sufficiently large
finite $B$. In both rows allowing some finite $B$, we also use
the rate-zero reset edge, so there can be only finitely many
resets. The two radius conditions give the same lower bound here.

\parthead{Computable protocols, $i=3$}
We use a decidable binary tree $T$ with nodes at every length
and no computable path. At length $l$ require the $k$th bit,
$1\le k\le l$, to differ from program $k$ on $k$ if that
program produces a bit within $l$ steps. The restrictions are
consistent, and a computable path would contradict its own
program index.

For a complete $\sig{3}$ predicate
$\exists m\ \forall k\ \exists s\ P(n,m,k,s)$ the program chooses
$m$, then $s$ for successive $k$. Each choice of a natural number
is made as the length of a binary string. Each new bit must keep
the string in $T$, with the finite membership test completed
before another choice. At a stop the indicated predicate is
checked when applicable. The empty string is allowed.
When extracting a word from a computable protocol, we may hardwire
the last reset time as a finite constant. The word cannot then
stay in one choice forever, since its successive bits would form
a computable path in $T$.

Conversely, for a correct $m$ we can search for the required $s$
and find a string of the chosen length by exhaustive search on
that finite level. This gives a computable protocol with a
computable modulus by \eqref{eq:bucket}. The argument works at
both radii and for a fixed or an existential burst bound.

\parthead{Finite machines, $i=4,5$}
For $i=4$ the program chooses the witness $l$ of the $\sig{2}$
test by a single string in $T$, as for $i=3$. An ultimately
periodic command word is computable, so this choice must end.
The array prepares the input to \lref{lem:machine} for a search
for a failing $u$. It then freezes except for rotation of the
prescribed period. By that lemma the test can continue forever
at radius one exactly when $l$ is correct. A finite control can
store the choice and loading sequence.

For $i=5$ the program waits for machine $n$ to halt and then
freezes. While waiting, it marks one command after each simulated
step, with an increasing number of ordinary work ticks between
marks. If $n$ never halts there are infinitely many marks with
unbounded gaps. A finite clock and the input-free controller
cannot produce such a sequence. If $n$ halts, only a finite
calculation precedes the frozen period, which works with a reserve.
This gives $\sig{1}$ hardness.

All alternatives use a single alphabet of commands and a single
finite array program. The unary track is constant after the stop
apart from a fixed blank extension, so the frozen case still
has finite-state answers. For both rows allowing some finite $B$,
one may take $P=2$. The successful runs use $B=1$ except when
a larger finite choice cost is needed. For fixed $B<1$ the guards in
\eqref{eq:guard} replace the rate-zero reset edge, and the unused
$i=2$ test is immaterial.
\end{proof}

\begin{proof}[Proof of the lower bounds in \tref{thm:burst}\textup{(3)}]
Here the instance is part of the plant. We compile the desired
alternative and its input directly into the program, omitting the
four index edges and the selection stage. The reset edges ensure
a last reset for every fixed positive $B$. Each query edge uses
at most one bit per tick at budget one. For the two fixed-$B$
rows we use $i=0,1$ for $\A$, $i=3$ for $\C,\D$ and $i=4,5$
for $\Sfin$, in the order of specifications in \crefsec{sec:checks}.
Binary peaks suffice throughout. In particular, for any fixed
$0<B<g$ there is no general algorithm computing the bases of
part~\textup{(1)} uniformly from the plant.
\end{proof}

\section{Realization with a single convex target}\label{sec:convex}

So far we have used separate boxes for different labels. Does the
difficulty of attaining a boundary rate depend on the resulting
disconnected target? To obtain a convex target we use a separate
coordinate for each possible value of a label. The initial states
can now include intermediate values of both current and delayed
labels. A reset must work from all these states.

\begin{mainthm}\label{thm:convex}
The following restrictions on $Q$ are possible.
\begin{enumerate}
\item All realization and hardness assertions of
Theorems~\ref{thm:levels}--\ref{thm:burst} hold with $Q$ a single
compact rational polytope of nonempty interior.
\item The realizations of \tref{thm:range}\textup{(1)}, also
on the graphs in \tref{thm:arch}\textup{(2), (3)}, can use
a single rational ellipsoid. The lower bounds for $\A,\C,\D$ in
\tref{thm:graph}\textup{(2)} also hold with one ellipsoid.
\item The entire dichotomy of \tref{thm:graph} holds for
ellipsoids, including the one-edge finite-state lower bound.
\item All the realizations of \tref{thm:range} and
\pref{prop:fast}, also on the graphs and with the pricing of
\tref{thm:arch}\textup{(2), (3)}, can use a single rational ellipsoid.
In particular one ellipsoid suffices for both rows of
\tref{thm:levels} on the four edges in \eqref{eq:featured}.
\item The lower bounds and fixed-plant assertions of
\tref{thm:burst} hold with ellipsoids.
\end{enumerate}
The ellipsoids are joint targets of unrestricted dimension.
Their defining positive definite quadratic forms need not be
block diagonal. For the auxiliary graph in \tref{thm:range} the
stated contraction and bounded-memory conclusions are retained.
The transfer to \tref{thm:arch}\textup{(2)} concerns the regions
and envelopes only. In \tref{thm:arch}\textup{(3)} the reserve
row retains bounded memory, and the construction for both rows
of \tref{thm:levels} retains contraction. The recurrent comparison
in \crefsec{sec:fanout} has no contraction hypothesis.
\end{mainthm}

The ellipsoid in part~\textup{(2)} needs to detect only failures
with a fixed positive gap. Part~\textup{(3)} adds a single terminal
comparison with arbitrarily small gap. In part~\textup{(4)} such
comparisons must continue indefinitely while the plant retains
the product used in the next test. Part~\textup{(5)} also limits
the cost of preparation.

\subsection{Turning finite implications into linear inequalities}
We first arrange that every check, once the relevant finite labels
are specified, is a conjunction of affine inequalities. The labels
will then be implemented with suitable slack.

\begin{proof}[Proof of \tref{thm:convex}\textup{(1)}]
We first express the report and wildcard tests by affine inequalities
for fixed labels. We then encode the labels so that a single
polytope enforces all these conditional tests.

\parthead{Step 1. Reports}
For a sign report, membership in $\mathcal S(b^+)$ following
\eqref{eq:raw} requires just one affine inequality,
$b^+\ge-8$ for $+$ or $b^+\le8$ for $-$. On a data edge of peak
$P>2$ we use one fresh coordinate $a^+=w_a$, $|a|\le4$, with
measurement error at most $1/(10P)$. For each required size
$m\le P$ we divide the real line at
\[
                   -1+2i/m,\qquad i=1,\ldots,m-1 .
\]
Read the interval of the perturbed coordinate for each $m$,
with any fixed tie rule. This is a finite joint reading.
Use $b^+=100P a+w_b$ in a box $|b|\le400P+10$. For a reported
interval require $b^+/(100P)$ to lie in its closure enlarged at
each finite end by $1/(4P)$. These are affine inequalities.
The $m$ midpoints $-1+(2i-1)/m$ for $1\le i\le m$ force the
respective reports with zero delay noise. At radius $3/2$, even
with a further unit perturbation of the updated state, the
discrepancy from the measured value is at most
\[
                  1/(10P)+(3/2+1)/(100P)<1/(4P).
\]
Thus all upper constructions still have strict slack on these
tests. This includes the variable-sized demands in
\crefsec{sec:select}.

\parthead{Step 2. Comparing a row of wildcard inputs}
We retain the affine tests in \lref{lem:anchors} for the two forced
answers. To replace the conditions on the absolute values of several
delays by a single comparison, we add the following chain at each
source, with $m=4L$ as in \eqref{eq:probe},
\[
 \begin{split}
      v_1^+&=Ga^2+w_1',\qquad v_{j+1}^+=v_j+w_{j+1}',\\
       G&=100(m+1)^3,\qquad |v_j|\le16G+10j
                         \quad(1\le j\le m).
 \end{split}
\]
Index the query edges by $e=1,2$. At the end of a checking row
the $q=L-1$ answer bits on each edge have delays $1,\ldots,q$,
with delay one for the last bit. The spacing between checking rows
is $s=L$ in \crefsec{sec:merge} and $s=2L$ in
\crefsec{sec:allpriced}. For the first row after reset we need only
$D=\{1,\ldots,q\}$. For every later row we also need the preceding
checking row, so $D=\{1,\ldots,q\}\cup\{s+1,\ldots,s+q\}$.
Whenever the labels violate a row test, we require
\[
 \sum_{(e,j)\in\mathcal D} v_{e,j}\ge G/10,\qquad
 \mathcal D=\{1,2\}\times D,\qquad |\mathcal D|\le4q\le m.
\]
On the all-wildcard trials
with $a=0$ at those ticks and zero delay noise, the sum is zero.
Thus every required test still applies. For honest answers a
failed row test requires at least one nonwildcard reading at
these positions. Then $|a|\ge 0.4$ there. Even throughout the
unit cube about the successor at radius $3/2$ the sum is at least
\[
                         0.16G-m(1.5m+1)>G/10 .
\]
All delayed terms used here originate after a reset. The boxes
also allow shifts from arbitrary initial points. The extra chain
has bounded memory, and its Lipschitz estimates are of the same
triangular form as in \lref{lem:machine}.

\parthead{Step 3. Storing and testing labels}
Replace \eqref{eq:labels}, at each vertex with finite label set $J$,
by the coordinates
\begin{equation}\label{eq:onehot}
    Z_j^+=H\mathbf 1_{\{u=j\}}+w_j,\qquad
    \widehat Z_j^+= Z_j+\widehat w_j\qquad (j\in J)
\end{equation}
in boxes $[-6,H+6]$ and $[-12,H+12]$, respectively.
Here $H$ will be a sufficiently large positive integer. At a
vertex reporting the common command include an additional flag $F$ and its delay with
the same bounds, updated by $F^+=H+w_F$ and
$\widehat F^+=F+w_{\widehat F}$. Require $\widehat F\ge H/2$
whenever the current command is a nonreset. The flag replaces
the dummy-label test.

We enumerate the tuples of current and, where necessary, previous
labels. For an illegal tuple we impose the impossible inequality
$1\le0$. For a legal tuple we impose each required affine inequality
$g(x)\le0$ separately. This includes the conditional tests in
\crefsec{sec:fanout}. If the tuple violates the test for state $t$,
we require $z_t-1/2\le0$ in the normalized coordinates. For the
flag test we take $g=1/2-\widehat F/H$.

Every antecedent includes a current label. In particular, tests on
previous records include the current command, and tests at reset
use only current labels and reports. We impose the numerical boxes
unconditionally, including the upper endpoint in \eqref{eq:discount}.

For such an implication write $X_1,\ldots,X_l$ for the indicator
coordinates of its specified labels, using the delay for a previous
label. Impose the single linear inequality
\begin{equation}\label{eq:gate}
                g(x)\le M\sum_{i=1}^l (1-X_i/H).
\end{equation}
Take $M>2+2\max|g|$ for all the tests on their boxes, using a
uniform bound for the normalized flag for $H\ge100$. The right
side vanishes on an exactly matching tuple without label noise.
With exact labels any mismatch gives at least $M$.

To bound the error in \eqref{eq:gate}, consider the entire depth-one
cube about an intended update. Each correctly written coordinate is
within $3$ of its new center, and a copy of a previously written
coordinate is within $5$ of its center. At the first update, even
an arbitrary old indicator has delayed value at most $H+9$ throughout
the cube.

On a match the corresponding $g$ has a strictly negative upper
bound by the sign estimates of \lref{lem:plant}, Steps~1 and 2,
the bounds for \eqref{eq:soft} and the estimate
$\widehat F/H\ge 1-5/H$ after initialization. Illegal tuples never
match. We choose a common rational slack $\sigma>0$ for the finitely
many bounds and take $H$ large enough that $10Ml/H<\min(1,\sigma)$
for every implication. On a match the negative error on the right
of \eqref{eq:gate} is then smaller in magnitude than $\sigma$.

On a mismatch the right side is at least $M-1$, strictly above $g$.
This holds even at the first update. Any test that uses a previous
record requires a current nonreset label, which necessarily
mismatches at that update.

For the lower bounds start with all indicator and flag coordinates
zero. Put all fresh inputs at their required trial values, with
the remaining numerical coordinates in the interiors of their
boxes. This gives interior initial states since every antecedent
includes a current label. Taking zero label and flag noise requires
an initial reset and then enforces the exact label tests. The other
disturbances used in the lower bounds are independent of these.
In particular the product score is unaffected. Conversely the
first reset just verified is safe from the entire polytope for
every intended implementation. The extra shifts preserve all
stated memory and contraction properties.
\end{proof}

\subsection{Selecting a violated inequality by a fresh disturbance}\label{sec:quad}
To test an individual affine inequality we add an unread coordinate
$\theta_i^+=w_i'$ for each inequality, with independent disturbances.
Once the readings and actions are fixed, we choose the disturbances
and test every point of the unit depth cube about the successor.
At radius one we may take $w_i'$ and its depth offset both equal to
$+1$ or both equal to $-1$. At the point tested this gives
$\theta_i=2$ or $-2$. Thus the multiplier $2+\theta_i$ can select
one inequality with weight four and suppress the others.

The initial state needs separate attention. An ellipsoid designed
to test the next update need not confine the old labels to their
former boxes at time zero.

\begin{proof}[Proof of \tref{thm:convex}\textup{(2)}]
We first separate the initial-state issue from the inequalities.
Then we construct the quadratic form. We include constants for
use with the product test in parts~\textup{(3)} and
\textup{(4)}.

\parthead{Step 1. What the reset has to clear}
Denote by $a$ the $q\ge1$ independent fresh inputs, updated
to fresh disturbances. In each application count all such inputs
in $q$, including any for the product or the comparison at a
common sender. All readings are functions of these
coordinates and measurement errors alone. Write $x$ for the
remaining coordinates, excluding new coordinates to be added
below. Let
\[
              g_i(x)\le0,\qquad g_i(x)=A_i x+c_i,
                         \qquad 1\le i\le b,
\]
be the tests \eqref{eq:gate} with the right side subtracted.
They involve updated labels, delays and comparison states.
No test uses the fresh coordinates of the \emph{successor}.
We omit the old box inequalities. Their bounds on the intended
updates will be obtained directly.

At every vertex we add a reset bit to the action and use finite
tests of current labels to require agreement with the command.
In the intended execution the devices know the resets by design.
On a local reset we clear the stored delays to zero plus noise,
including the delayed labels and flag. We write the new labels and
current flag as usual and initialize the comparison automaton to
its prescribed state plus noise.

The delay needed to check the sign at the reset itself is the
one exception. We fix $R_* =4(q+1)$ and replace \eqref{eq:raw}
throughout by
\begin{equation}\label{eq:largesign}
        b_{\rm sign}^+=20a_j+a_j^2/(100R_*^2)+w_b
\end{equation}
for an individual fresh sign. Its bound for $|a_j|\le R_*$
is $20R_*+10$, with the same sign implications and strict slack
as before. The probe chains of \eqref{eq:probe} and Step~2 of
part~\textup{(1)} are cleared on reset. They are used only on
inputs that arose after it. Choose the constants in
\eqref{eq:gate} with the updated bounds.

Consequently the first prescribed reset ignores all of $x(0)$,
and its sign tests work from $\|a(0)\|_\infty\le R_*$. All later
fresh inputs have magnitude at most $3/2$ at that disturbance
radius. By the earlier estimates we have computable rational
bounds $B_*,G_*$ such that, on the whole depth-one cube about
every intended successor through radius $3/2$,
\begin{equation}\label{eq:bounded}
              \|x\|_2\le B_*,\qquad -G_*\le g_i(x)\le0 .
\end{equation}
Indeed each shifted record is now either cleared or a copy of
a record written since initialization. For the soft automaton
its prescribed reset and the uniform approximation on its boxes
give the bounds at every later tick.

For necessity we start with $x(0)=0$ and the prescribed forced
inputs. The initial flag still requires a reset, since a nonreset
copies the zero flag. On the trials with exact label centers used
in the lower bounds, the failures have a common gap
\begin{equation}\label{eq:violate}
                         g_i(x)\ge\gamma>0
                      \quad\text{for some }i.
\end{equation}
Indeed, an illegal label tuple gives one and a missing initial
reset gives $1/2$. A false sign at $a_j=\pm1$ with zero delay
noise violates the sign inequality strictly by \eqref{eq:largesign}.
The probes at $-1,0,1$ have the strict separations of
\lref{lem:anchors} and Step~2 of part~\textup{(1)}. An invalid
active comparison in \eqref{eq:soft} gives at least $0.965-1/2$.
Thus we may take $\gamma=1/4$ for these particular trials. We use
no such estimate for arbitrary violations of affine inequalities.

\parthead{Step 2. An ellipsoid}
Place the $b$ unread selectors at one vertex.
Use positive rational coefficients $\epsilon,D,W$ and set
\begin{equation}\label{eq:quadratic}
 \begin{split}
 F(a,\theta,x)&=W\|a\|_2^2+D\|\theta\|_2^2+
       \epsilon\|x\|_2^2+\sum_{i=1}^b(2+\theta_i)g_i(x),\\
                 K_*&=4(qW+bD).
 \end{split}
\end{equation}
We first take $\epsilon B_*^2<\gamma/16$, leaving room to decrease
$\epsilon$ before fixing the remaining coefficients. We then take
$4D\epsilon>\sum_i\|A_i\|_2^2$. By Cauchy--Schwarz the quadratic
part in $(\theta,x)$ is positive definite, so we can compute the
rational minimum $-C_*$ of $F-W\|a\|_2^2$ by solving linear
equations. We choose $W$ large enough that
\[
                W>4bD+2\gamma+|C_*|.
\]
Then $F\le K_*+2\gamma$ implies $\|a\|_2^2\le4q+1$ and in
particular $\|a\|_\infty\le R_*$. Increase $W$ further if needed
so that $x=\theta=0$ and $\|a\|_\infty\le1$ give $F<K_*$.
This is possible since the coefficient of $W$ on the left
is at most $q$. All changes are effective.

Use the target $F\le K_*+\gamma$. At radius one, on a depth-one
cube, $|a_j|,|\theta_i|\le2$ after a tick. On intended updates
all terms $(2+\theta_i)g_i(x)$ are nonpositive. At radius
$1+\delta\le3/2$ the increase above $K_*+\epsilon B_*^2$ is
bounded by
\begin{equation}\label{eq:extra}
              (4\delta+\delta^2)(qW+bD)+b\delta G_* .
\end{equation}
Indeed each multiplier is at least $-\delta$. Thus one sufficiently
small rational $\delta>0$ works uniformly over all intended
executions. The new ellipsoid contains all the initial trials,
and the initial bound just proved permits the reset from every
point of the ellipsoid.

Conversely, at a tick witnessing \eqref{eq:violate} for index
$i$, take the fresh disturbances and their depth offsets at
matching endpoints. At the point tested we then have
\[
  |a_j|=2\quad(1\le j\le q),\qquad
  \theta_i=2,\qquad \theta_l=-2\quad(l\ne i).
\]
We keep $x$ at the violating successor, with zero depth offset
in that block. Neither the readings nor this value of $x$ depends
on the new fresh or selector disturbances.
We obtain $F\ge K_*+4\gamma$. Hence every forced trial used
in the earlier arguments still enforces its tests. The readout
of a soft comparison, when used, has exactly the same induction
from a reset. In particular all the sign-word arguments of
\crefsec{sec:inside} apply.

The reserve realizations in this part use no product test from
\lref{lem:machine}. Their upper constructions at radius $3/2$
therefore work at $1+\delta$ with the new target. Their lower
bounds already follow at radius one. The extra coordinates are
fresh at every tick, and clearing a shift can only shorten its
memory.
\end{proof}

\subsection{A terminal comparison with arbitrarily small slack}\label{sec:terminal}
For a finite accepting word the sign in \crefsec{sec:loop} can
be arbitrarily close to zero. No uniform slack is available for
rounding that test. Instead we arrange a known maximum for the
quadratic cost of all other coordinates on the very tick of the
comparison.

\begin{proof}[Proof of \tref{thm:convex}\textup{(3)}]
The upper bound in \tref{thm:arch}\textup{(1)} applies to arbitrary
targets of \crefsec{sec:model}. By part~\textup{(2)} it remains
to prove the finite-state lower bound on a single edge, possibly
a loop. On a larger graph only
that edge is needed, as in \crefsec{sec:witness}.

We modify the timing in \crefsec{sec:loop} to obtain a fixed label
at finish. We then compute the maximum contribution of the other
coordinates at this tick and compare the two possible signs.

\parthead{Step 1. The last report}
In \crefsec{sec:loop} the receiver reports a sign even at finish.
Here we insert a compulsory preparation tick immediately before
finish. Its command label is fixed, it requires a fresh sign report
and it uses $y^+=y/4+w_y-\one$. Only finish or reset may follow.
Every tick before finish, including every reset, requires a fresh
report. Finish and idle have fixed labels and require no sign.

At finish we apply the opposite row of \lref{lem:score} to the
current $y$ as in \crefsec{sec:loop}, write $y^+=w_y$ and replace
the sign delay by fresh noise. We store the command and sign report
separately and delay only the command. On a loop both fields belong
to one action. At unused vertices a reset field and a fixed nonreset
action suffice.

\parthead{Step 2. The other coordinates at finish}
Let $z$ be the score coordinate of \eqref{eq:discount}. It is
neither read nor used in the dynamics. We use \eqref{eq:quadratic}
for the other coordinates, including $y$ in $x$. At a finish
tick of radius one the $x$ coordinates throughout the depth cube
belong to a known rational box $D_f$. The current command, report
and flag coordinates have fixed centers and radii two, as do the
coordinates cleared to noise. The delayed command and flag are
copies from the preparation tick and have fixed centers and radii
three. We can attain every corner by choosing the hidden label and
flag noises on the preparation tick, the noises on the finish tick
and the depth offsets. These choices leave the current sensor
history and the value of $y$ used for the test unchanged.

Put $M_f=\max_{x\in D_f}\|x\|_2^2$, computable at the corners.
Choose $B_*$ large enough for this box as well. Use the ellipsoid
\begin{equation}\label{eq:terminal}
 F(a,\theta,x)+\gamma\psi(z)\le K_*+\gamma+\epsilon M_f,\qquad
                      \psi(z)=\left(\frac{16+z}{17}\right)^2 .
\end{equation}
The estimate for the initial fresh coordinates still holds.
Use $z=0$ at the forced initializations. An affine failure
\eqref{eq:violate} still violates the ellipsoid by the same
choice of selectors. At all nonfinish ticks $z^+=-4+w_z$,
so throughout the unit cube at radius $3/2$ one has
$\psi(z)\le(14.5/17)^2<3/4$. Thus \eqref{eq:bounded} and
\eqref{eq:extra} give slack for a small uniform increase of
the radius on these ticks.

\parthead{Step 3. The sign at finish}
If the machine never halts, any first finish has $z^+>0$ on
the extreme trials of \lref{lem:machine}. At the point tested we
choose a corner attaining $M_f$, all $\theta_i=-2$, all fresh
inputs of magnitude two and a positive unit offset on $z^+$.
Then $\psi(z^++1)>1$, contradicting \eqref{eq:terminal}. Choosing
when to finish from the received history cannot avoid this trial,
since only the fresh signs are read. A bit is thus compulsory at
every tick, ruling out the proposed rates zero and $3/4$.

If the machine halts, prescribe a finite accepting word and then
prepare, finish and idle. At finish one has $-16<z^+-1$ and
$z^++1<1$ for all radius-one disturbances. The first inequality
uses $\|y\|_\infty\le8$ and the norm of the row. The second is
the strict opposite score. Hence $\psi<1$ throughout the depth
cube. There $F\le K_*+\epsilon M_f$, because the affine tests
are satisfied. The strict inequality at finish persists under
some enlargement of the radius. Indeed the score calculation
is continuous on the compact noise box for the fixed finite
word, and the other estimates hold uniformly over the sign
readings. The finite protocol therefore has a reserve.
\end{proof}

\subsection{Keeping the sign through an infinite sequence of tests}\label{sec:infinite}
With both safety specifications on one plant, we may have to
test the product indefinitely while retaining it for the next
comparison. Here we use the opposite signs in the two halves of
the representation in \lref{lem:score} a second time. After a
common translation, the linear terms in the squared norm cancel.
We will bound the remaining quadratic error by a quantity smaller
than the magnitude of the negative score, even as that score
approaches zero.

\begin{proof}[Proof of \tref{thm:convex}\textup{(4)}]
We first give the details for the four auxiliary edges and
for either construction at a common receiver. We separate the
costs of the ordinary records, the scaled products and the choice
of radius. Finally we treat the extra comparison state at a
common sender.

\parthead{Step 1. A common maximum for the ordinary records}
We keep the raw sign coordinates, labels, flags and delays of
part~\textup{(2)}. Let $x_0$ collect the nonfresh coordinates
among them. We treat the product and score separately. At each
vertex we represent the finite action alphabet by an indicator
block as in \eqref{eq:onehot}. Exactly one center in the block is
$H$ and all others are zero. If we need several distinct fields,
we use a full block for each, of fixed size across phases.
We update the sign and probe delays at every nonreset tick, even
in the data phase, but impose only the tests for the current phase.

Let $m$ be the longest delay chain, taking at least one.
After at least $m+2$ consecutive nonreset ticks at radius one,
there is a common upper bound $M_0$ on $\|x_0\|_2^2$ throughout
the depth cube. Crucially, this bound can be attained on any
such command segment, regardless of the labels reported there.
Here are the individual contributions.
\begin{itemize}
\item A block of $J$ current indicators contributes at most
$(H+2)^2+4(J-1)$, and a delayed block at most
$(H+3)^2+9(J-1)$. The flag has the same formulas with $J=1$.
The largest value in every block is obtained with positive
unit noises and positive unit depth perturbations.
\item Each sign delay is bounded in absolute value by the
value in \eqref{eq:largesign} at $a_j=1$, with positive unit
noise and an additional unit perturbation. The probe and square
delays have the same property. Indeed their first entries are
of the form $K'a+a^2/64$ or $Ga^2$ before noise. At delay $j$
one adds at most $j$ for noise and one for the depth cube.
All these maxima occur together with the ordinary raw inputs
equal to $+1$ and positive noises.
\end{itemize}
We take $M_0$ to be the sum of these squared maxima, counting the
indicator blocks as above. The fresh inputs dedicated to
\eqref{eq:mix} are separate from the ordinary inputs and never
enter a report. They are outside $x_0$. Since no device reads
label or delay noise, we can change these noises to attain the
maximum without changing any command or report for the same raw
inputs. The command source has no inputs, so its word is also
independent of the ordinary inputs.

\parthead{Step 2. Controlling the error from storage}
Let $m_y$ denote the dimension of $y$ in \eqref{eq:discount}.
Use the physical variable $Y=16\one+y$, with the translated
updates, and put $x=(x_0,Y)$. When the test is unused or reset
take $y^+=w_y-\one$. Use $z^+=-4+w_z$ except at the test and
the radius check in Step~3. The tests $g_i$ of
\eqref{eq:quadratic} do not involve $Y$ or $z$.
Replace the terminal bound in \eqref{eq:terminal} by
\begin{equation}\label{eq:infinite}
       F(a,\theta,x)+\gamma\psi(z)
       \ \le\ K_*+\gamma+\epsilon\big(M_0+17^2m_y\big).
\end{equation}
We choose $B_*^2$ at least $M_0+17^2m_y$ and large enough for all
intended $x$, including initial resets. To use the bound from
Step~1, we require six full-cost logical outputs after each reset
before any product test or radius check. These give at least $m+2$
nonreset ticks. With auxiliary edges or a common sender $m=1$,
and at a common receiver $m=4L$ with $6L\ge m+2$. The six outputs
are ordinary preparation rows of the array, so we can fix their
number before choosing the triple code.

Write the letter matrices in \lref{lem:score} as
$A_b=\lambda B_b$ with the nonnegative integer block matrices
$B_b$ of its proof. For \eqref{eq:mix} with $k$
fresh inputs, the absolute weight sum on the new box
$[-R_*,R_*]^k$ is at most $R_*^k$. Take $\lambda>0$ rational
so small that $R_*^k\max_b\|A_b\|_\infty\le1/4$ and
\[
                    \lambda\max_b\|B_b\|_\infty^2\le1
\]
for the induced maximum norm. Let $p$ count the letters applied
since initialization, including loading letters, and let $t$ be
the product of the waiting factors $1/4$ so far.

At radius one, write $\bar y$ for the trajectory with $w_y=\one$
and the same mixture inputs. It dominates $y$ componentwise and
is a convex combination of vectors with opposite halves. Hence
$\sum_i\bar y_i=0$, and this remains true after the next update.
The score uses the current $y$, whereas the quadratic form charges
the next $Y^+$. At a test tick we have
\[
 z^+=hy+w_z-1,\qquad Y^+=16\one+A(a)y+w_y-\one
\]
by \eqref{eq:mix} and \eqref{eq:discount}. For a nonhalting entry,
\begin{equation}\label{eq:scale}
       h\bar y\le -c_0\lambda^p t,\qquad
       \|\bar y^+\|_2^2\le m_y\lambda^p t
\end{equation}
with fixed rational $c_0>0$. For the first inequality, observe that
before scaling, the integer score in \eqref{eq:integer} is at most
$-1$ for every choice of the suffix after loading. The initial and final normalizations contribute
the factor $c_0$. For the second inequality, the maximum norm before
the update is at most $t(\lambda\max_b\|B_b\|_\infty)^p$ and the
test update cannot increase it. We square this bound, use the choice
of $\lambda$ and $t\le1$, and sum over the $m_y$ coordinates.

Throughout the depth cube the physical coordinates of $Y$ are
positive on the intended trials, by the bounds in
\lref{lem:machine}. Their squared norm after this update is
at most
\[
    \|17\one+\bar y^+\|_2^2=17^2m_y+\|\bar y^+\|_2^2.
\]
The score coordinate after the update and perturbation is at most
$1+h\bar y$ and greater than $-16$. For $-1\le v\le0$ we have
$1-\psi(1+v)\ge -v/17$. Since $\|\bar y\|_\infty\le1$, choose
\[
                          \epsilon m_y<\gamma c_0/17 .
\]
By \eqref{eq:scale} the storage term in \eqref{eq:infinite}
is at most $\epsilon 17^2m_y+\epsilon m_y\lambda^p t$.
The decrease in $\gamma\psi$ is at least
$\gamma c_0\lambda^p t/17$, strictly more than the second term.
Since the
affine tests hold, every test of a nonhalting entry is safe.
On the other ordinary ticks, including loading and waiting,
$\psi\le(14.5/17)^2$ gives the necessary slack by the choice of
$\epsilon B_*^2$.

Conversely, for a halting entry we realize a witnessing suffix at
vertices of the mixture cube, taking $w_y=\one$ from initialization
onward. At the violating tick we choose the ordinary inputs, hidden
noises and depth offsets attaining $M_0$ in Step~1. We choose matching
noise and depth endpoints for the new fresh and selector coordinates
so that $|a_j|=2$ and $\theta_i=-2$ for \emph{all} $i$. All affine
terms vanish. With depth offset $\one$ on $Y^+$, the opposite halves
give
\[
     \|Y^++\one\|_2^2=17^2m_y+\|\bar y^+\|_2^2\ge17^2m_y.
\]
Taking $w_z=1$ and depth offset one gives $\psi(1+h\bar y)>1$,
contradicting \eqref{eq:infinite}. No device reads the mixture
history. Any earlier failure on this trial would already contradict
safety.

Each inserted wait multiplies the extremal product by $1/4$.
The first score is still tested before applying any suffix letter.
A certificate of length $l$ after loading is therefore detected
by test $l+1$, independently of the intervening waits. In
\pref{prop:fast}, \eqref{eq:reject} still bounds the number of
product tests.

\parthead{Step 3. Selecting the radius}
We remove the independent radius selector $s_{\rm rad}$ of
\crefsec{sec:joint}. The radius-one program now uses the score
coordinate $z$ for a single compulsory \emph{radius check}.
After the full-cost preparation of Step~2, but before allowing
any reduction in cost or initializing a product, the program
requires a full-cost tick with
\[
                 z^+=w_z-1,\qquad y^+=w_y-\one.
\]
Unless interrupted earlier, every such run must reach this tick.
At radius one, \eqref{eq:infinite} holds by Step~1 since
$\psi\le1$ and $\|Y\|_2^2\le17^2m_y$ throughout the depth cube.
To attain equality in \eqref{eq:infinite}, we take the ordinary
block at its Step~1 maximum. As in Step~2, we choose fresh and
selector endpoints including depth offsets so that $|a_j|=2$
and every $\theta_i=-2$. With $w_y=\one,w_z=1$ and positive unit
depth offsets we obtain
\[
 \|x_0\|_2^2=M_0,\qquad Y^++\one=17\one,\qquad
 z^++1=1,\qquad \psi(1)=1 .
\]
At any larger radius we may increase $w_z$ alone, violating the
inequality. Thus any attempt in that program interrupted before
the check pays only full costs. In the reserve program we omit
both this check and the product test. The strict estimate
\eqref{eq:extra} applies with $\psi\le(14.5/17)^2$.

\par\noindent\emph{Timing at a common receiver.}
With the one-row delay of \crefsec{sec:merge}, the radius check
and the product updates occur at row ends. The first payment for
a proposed period occupies the $L$ ticks immediately after its
first test. In \crefsec{sec:allpriced} the updates occur at the
end of the checking half, before the $L$ data ticks. Even a
partial checking half costs one per tick by \eqref{eq:frame}.

For a proposal at distance $d(s)>0$ let $T$ be as in
\eqref{eq:reject}. In either implementation the deficit is at most
$Ld(s)T$. The $D$ preparation outputs in \pref{prop:fast} cover
it in both cases, since in the frame construction the excess per
tick is halved over twice as many ticks. The prefix inequalities
and the extraction in \crefsec{sec:reset} are therefore preserved.

\par\noindent\emph{Transfer of \pref{prop:nonselection}.}
The command source still has no input. In the analytic alternative
the additional preparation has fixed length. We recover a persistent
run on complete frames by the Borel tests in
\crefsec{sec:selector}, including the choice of analytic test.
In the forward direction the added reset fields and delays use
only finite command prefixes, so the map remains Borel.
The estimate \eqref{eq:extra} gives a single $\delta>0$ for all
reserve witnesses. It also applies when we omit the product block
as in part~\textup{(2)}. Thus both assertions hold on the four
edges with an ellipsoid, with $r_*=1+\delta$ in each realization.

The quadratic part in \eqref{eq:infinite} is positive definite
by Step~2 of part~\textup{(2)} and the positive coefficient of
$z^2$. The unused initial coordinates may be zero since the reset
overwrites them. The estimates on $\|a\|_\infty$ are unchanged.
Translation of $y$, clearing shifts, and writing fresh selectors
preserve the contraction estimate of \lref{lem:machine} on
enclosing boxes, increasing the weight of the fresh coordinates
if necessary. The norm used to specify disturbances and safety
has not changed.

\parthead{Step 4. The comparison at a common sender}
The recurrent indicators in \crefsec{sec:fanout} must also
admit a simultaneous known maximum for their squared norm.
Add one unread fresh coordinate $a_*$ and put
$\alpha=(1+a_*)/2$. On nonreset ticks replace the normalized
pre-noise polynomial $f_t$ approximating \eqref{eq:soft} by
\[
                         \alpha f_t-2(1-\alpha).
\]
We compute the approximants on the normalized indicator boxes
$[-3,2]$ and the original raw sign boxes. At reset we use the
original initial unit vector. At radius one we have $0\le\alpha\le1$
on nonreset ticks and $-0.02\le f_t\le1.02$, so the normalized
values before noise lie in $[-2,1.02]$.

For the verification trials we take $a_*=1$ throughout. To attain
the maximum in Step~1 we take $a_*=-1$ at the comparison update
and negative noise and depth perturbation on each indicator.
The contribution to $M_0$ in physical coordinates is then exactly
$202^2$ per indicator, independently of its previous value. This
additional input is separate from the raw signs and product inputs.

For honest answers at radius $1+\delta$, $0\le\delta\le1/100$,
the same induction gives $f_t\le0.02$ on false states. The new
polynomial is then at most $0.02+3.02\delta/2$, still below $1/4$
after normalized noise and unit perturbation. All indicators stay
in their enlarged boxes. This gives \eqref{eq:bounded} with adjusted
constants on the range needed in \eqref{eq:extra}.

We use $a_*=1$ on forced query trials and $a_*=-1$ at the tested
update in Steps~2 and~3. In both cases we can still choose the
fresh successor endpoints.
\end{proof}

\subsection{Preserving a hard burst bound}
With the four auxiliary edges of \crefsec{sec:select} we must
respect the burst bound during preparation and still rule out
an infinite unary choice at any enlarged radius.

\begin{proof}[Proof of \tref{thm:convex}\textup{(5)}]
We use \eqref{eq:infinite} with the interval reports of
part~\textup{(1)} for larger alphabets.

\emph{Interval reports.} On reset the delayed value for a data
class is $100P a$ plus noise, with $|a|\le R_*$. We enlarge
its box bound to $100PR_*+10$. After preparation its maximum
absolute value at radius one, including depth, is $100P+2$,
attained at $a=1$ with positive noise and perturbation. We add
its square to $M_0$ for each such coordinate. Incorrect reports
at the prescribed midpoints have normalized gap at least $3/(4P)$,
so we take $\gamma=1/(4P)$ in the ellipsoid construction.

\emph{Preparation.} Between the stop and the period we insert
a fixed number of ticks to obtain the delay bounds in Step~1
of part~\textup{(4)}. All four index edges have low costs and
the reset guards continue their pattern. The estimate for intervals
crossing into the period still applies. With the instance compiled
into the plant, we need only maintain the guards and full-rate queries
during preparation. Alternative $i=4$ in \crefsec{sec:checks} uses
the sign comparison of part~\textup{(4)}.

\emph{Duration of a choice.} For $i=1$ we remove $s_{\rm ch}$
of \crefsec{sec:checks} and reuse the score coordinate $z$.
During the unary choice we set
\[
                         z^+=z/2+w_z-1 .
\]
Outside the choice we set $z^+=-4+w_z$. The product is unused.
At radius one the largest $z$ starts at $-3$ and approaches zero
strictly from below, while $z\ge-5$. For each finite choice,
\eqref{eq:infinite} thus holds strictly throughout the depth cube
and persists for a sufficiently small increase of the radius.

For an infinite choice at $r>1$ we take $w_z=r$ throughout the
choice. Since $z$ tends to $2(r-1)>0$, we obtain a violation by
attaining the other maxima at a late enough tick as in Step~3
of part~\textup{(4)}. The remaining alternatives use only the
affine tests and the slack of the unused comparison. All reductions
therefore hold, including those with an unspecified finite burst bound.
\end{proof}

\subsection{When the target separates over vertices}\label{sec:product}
The cross terms in \eqref{eq:quadratic} couple different vertices.
For a product target on the graph of \eqref{eq:featured}, the first
tick would suffice to decide feasibility. We examine the role of loops.

\begin{proposition}\label{prop:product}
Suppose $Q=\prod_i Q_i$. Write $(Q_i)_\eta$ for its local depth
sets.
\begin{enumerate}
\item If there are no loops, feasibility at radius $r$ for any
nonnegative budgets and any of the four types is equivalent to
\begin{equation}\label{eq:prod}
   \forall i\ \exists u_i\in U_i\qquad
   F_i(Q_i,u_i)+[-r,r]^{n_i}\subseteq (Q_i)_\eta .
\end{equation}
Zero communication then suffices, including under hard burst
bounds.
\item Suppose there is at most one loop at a vertex and no vertex
with a loop belongs to a directed cycle through another vertex.
For binary peaks and rational long-window budgets with a reserve,
the four tests coincide. They reduce to \eqref{eq:prod} at
nonlooped vertices for some $r>1$ and the individual one-loop
problems with a reserve at the looped vertices.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1)} At a vertex $i$ without a loop, fixing the initial
states and readings elsewhere fixes all incoming messages and
hence the first action at $i$. By the product assumption this
action must work on all of $Q_i$ for every allowed disturbance.
Conversely, we can repeat these actions jointly at every tick
since $Q_\eta=\prod_i(Q_i)_\eta$.

\par\noindent\textup{(2)} Fix a looped vertex $i$ and one entire
trial of its strict predecessors, the other vertices from which
$i$ is reachable. No path leads back from $i$ to them, so their
states and messages evolve independently of the trial at $i$.
A protocol of type $\A$ on the loop can replay their messages
\emph{to $i$} as fixed functions of time.

Every local trial is compatible with this predecessor trial.
Thus network feasibility gives a one-loop solution of type $\A$
and hence, by \tref{thm:arch}\textup{(1)}, a finite-state solution
with a reserve. At nonlooped vertices we apply part~\textup{(1)}.
Conversely, we combine the local protocols using the smallest
of their finitely many enlarged radii and singleton alphabets
off the loops.
\end{proof}

\section{Scope and remaining questions}\label{sec:conclusion}

Repeating safe finite tables gives the common closure in
\eqref{eq:closure}. In the construction of \crefsec{sec:reset}, however,
each reset incurs positive excess at the supporting vector
in \eqref{eq:normal}. There may be no period of zero excess.
Which boundary budgets are attainable then depends on how a
protocol can continue without such a period.

A disturbance reserve affects the safety test. Whenever a given
finite machine is safe with a reserve, it has a finite certificate,
although the search may run forever on a negative instance. Some
feasible budgets still require unbounded private memory.

A fixed burst bound lets us test the rate constraint on finite
prefixes. Even if the burst constant may depend on the budget,
there is a Borel selection on the feasible region. For a fixed
$B$, the sharp condition for a finite basis on \emph{every} plant
is $B<g$ in \tref{thm:burst}.

Three questions remain. At the prescribed disturbance radius,
\pref{prop:fast} covers fast approximation of distances, whereas
\tref{thm:slow} shows that \eqref{eq:S} alone can fail. For a
general closed region, which rejected trials can we allow without
enlarging the region? An exact criterion would complete this part
of \tref{thm:range}.

The dichotomy in \tref{thm:graph} concerns a fixed graph with
variable plant data. For a fixed plant with feedback, when is
the compression in \crefsec{sec:compression} still exact if a
sensor cannot reconstruct the action at its vertex?

Finally, the construction of \tref{thm:convex} couples the local
states by using additional dimensions and mixed quadratic terms.
Which realizations survive under a fixed bound on the state
dimension, or for product targets with feedback cycles through
looped vertices outside the hypotheses of \pref{prop:product}?

\section*{Reproducibility}
The supplement's index \texttt{verification/README.md} gives the
finite ranges for eight exact checks. They cover words, timing
and encodings (\texttt{timing.py}, \texttt{paths.py}),
observations and physical estimates (\texttt{signals.py},
\texttt{products.py}, \texttt{geometry.py}), envelopes and flows
(\texttt{envelopes.py}, \texttt{flows.py}), and critical intervals
(\texttt{burst.py}). The driver \texttt{verification/run.py}
compares the results with \texttt{expected.json}. The proofs do
not depend on these finite checks.

\section*{Declaration of AI use}
OpenAI GPT-6.3 Astra, accessed through Codex, was used to assist in
developing mathematical arguments, checking symbolic calculations,
drafting and revising the manuscript, and reviewing the proofs and
reproducibility materials. The author takes responsibility for the
mathematical conclusions and the final content of the manuscript.

\end{document}